\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hmargin=1.15in,vmargin=1.11in]{geometry}
\usepackage{etoolbox,afterpage}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{\PackageError{author}{The author block could not be set}{}}
\makeatother
\usepackage{refcount}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=3,linktocpage=true]{hyperref}
\hypersetup{pdftitle={Cells and chamber generation in Coxeter amalgams and graph products},pdfauthor={Yifeng Zhang}}
\allowdisplaybreaks[2]
\newcommand{\roomfor}[1]{\par
 \ifdim\pagetotal<\pagegoal
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\relax
    \newpage
  \fi
 \fi}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathcal H}

\newcommand{\ba}{\mathbf a}

\newcommand{\spc}{\operatorname{sp}}

\newcommand{\Frac}{\operatorname{Frac}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\title{Cells and chamber generation in Coxeter amalgams and graph products}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}
\subjclass[2020]{Primary 20C08; Secondary 20F55}
\keywords{Coxeter groups, Hecke algebras, Kazhdan--Lusztig cells, graph products, amalgamated products}
\begin{document}
\begin{abstract}
In a Coxeter graph product, different vertex groups either commute
or have no relations between them.
When weights specialize, an equality of values on two such groups
can change which syllable determines a one-sided cell.
For graph products of finite Coxeter groups, weighted antichains describe one-sided cells and characterize chamber generation at independent parameters.
We prove two-sided generation for finite visual trees of finite parabolics and their finite graph products, allowing shared parameters.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

Kazhdan and Lusztig defined cells by multiplication in a canonical
basis \cite{KL}. In Lusztig's unequal-parameter theory the simple
reflections carry weights constant on conjugacy classes
\cite{LusztigBook}. Bonnaf\'e asked when the cell partitions are
constant on the facets of a finite rational arrangement, and
whether the partitions at a wall are generated by the partitions
in the adjacent chambers \cite{BonSemi,BonBook}. In finite type
these questions involve the cell calculations of
\cite{BI,Gcompute,Giso}, the positive-parameter results in
\cite{TangP,TangDomino} and the integral filtrations in
\cite{ZS,ZFinite}. The recursive order and the number of
alternations between one-sided comparisons in a finite group
are studied in \cite[Theorems~1.1 and~6.2]{ZOrder}.
For infinite groups, Belolipetsky treated the cells of
right-angled polygon groups \cite[Theorem~5.3]{Belo}.
Xi and Xie developed the factor description for complete
graphs \cite{XiComplete,XieComplete}. Xie's right-angled
result \cite[Appendix~B]{XieComplete} and the rank-three
analysis of Gao and Xie \cite{GaoXie} give two classes where
the value of a word can be read from small parabolics.

Green's normal form \cite{GreenGraph} and Viennot's heaps
\cite{Heaps} describe which syllables can occur consecutively.
Tang's research notes \cite[round~16, free and graph products]{TangNotes}
give the maximum over weighted antichains for bounded factors
satisfying P1--P15 at positive integral weights. His argument
uses an earliest maximizing antichain and determines the
leading trace. The amalgam results in
\cite[round~17, finite and infinite intersections]{TangNotes}
treat positive integral weights when the intersection is finite
or when both distinguished sets are finite.
We use the parabolic induction of Geck \cite{GeckInd,GeckRelative}
and the normal forms for visual decompositions
\cite{MTvisual,SerreTrees}. The degree and specialization results
of \cite{SeriesII,SeriesIII,SeriesIV} and the amalgamation theorem
of \cite[Theorem~4.1]{SeriesV} allow us to compare ordered weights
and include zero parameters. Our question is which \emph{one-sided}
data a maximizing antichain must carry, and when the resulting
cells are generated by chambers. The two-dimensional case
\cite{SeriesVI} and the criteria in spherical rank three
\cite{SeriesVII,SeriesIX,SeriesX} give further classes of factors.

In a graph product, the vertex groups at adjacent vertices commute
and all exponents between nonadjacent vertex groups are infinite.
A chamber is an open region cut out by the parameter hyperplanes.
Generation means that the wall cell relation is the smallest
equivalence relation containing the incident chamber cell relations
and translations by the zero-weight generators on the indicated side. We use independent variables on the simple
conjugacy classes unless identifications are specified. By an
identification of variables we mean equality of the parameters
in specified blocks of simple classes, with independent variables
on the blocks. In this case chambers and incidences are taken
relative to the resulting parameter subspace. For a Coxeter system
$(W,S)$, a visual tree is a tree of standard parabolics whose generating sets cover
$S$. The vertices containing each generator form a connected
subtree, and every pair with finite exponent lies in some vertex.

\begin{theorem}\label{xi:overview}
Let a finite graph have nontrivial finite Coxeter vertex groups.
Two-sided generation holds at every weight, even with arbitrary
identifications of variables. The same conclusion holds for
finite visual trees of finite parabolics and their graph products.

For the one-sided assertions return to graph products of
finite Coxeter groups and take independent variables on
the simple conjugacy classes. Consider the vertices having
a distinct nonadjacent vertex. One-sided generation holds
at every strictly positive weight if and only if none of
their groups has an irreducible component of type $B_n$
with $n\ge5$. It holds on the full parameter space if and
only if none of these groups has an irreducible component
of type $F_4$ or of type $B_n$ with $n\ge4$.
In particular the exclusions apply to every
factor of a free product of at least two nontrivial finite
Coxeter groups.
\end{theorem}

Section~\ref{sec:pre} recalls the degree and cell results and the
normal forms. Section~\ref{sec:RA} treats diagrams whose spherical
components have type $A_1$ or $A_2$. Section~\ref{sec:visualapps}
describes joins of right cells across an amalgam. In
Section~\ref{sec:free} we determine the first maximizing
antichain of a graph product and the effect of adjoining a free
generator. Section~\ref{sec:strict} reduces generation to a test
on terminal syllables. Sections~\ref{sec:finitefree}
and~\ref{sec:trees} prove the classification in
Theorem~\ref{xi:overview}. Sections~\ref{sec:vtjoin}
and~\ref{sec:visfin} use vertex cosets and finite cell
characters to prove the assertion for trees.

\section*{Declaration of AI use}
\begingroup\small
\interlinepenalty=10000
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.
\par\endgroup

\section{Preliminary}\label{sec:pre}

\subsection{Weights, cells and their modules}\label{sub:weight}
Let $(W,S)$ be a Coxeter system, with $S$ finite unless a
reflection subgroup is under discussion. Write $m_{st}$ for
the order of $st$, $\ell$ for length, $\le$ for Bruhat order
and $W_K$ for the parabolic subgroup generated by $K\subset S$.
We call $K$ spherical if $W_K$ is finite and then
write $w_K$ for its longest element. The spherical rank
is the largest cardinality of a spherical subset of $S$.
A system has dimension at most two here if every spherical
subset has size at most two. The support of an element is
the set of letters of any reduced expression. Write $[s,t]_j$
for the alternating word of $j$ letters beginning in $s$.
A dot
between factors indicates addition of lengths. A prefix, suffix
or factor is understood in a reduced expression, so $u$ is a
factor of $w$ if $w=x\cdot u\cdot y$ for some $x,y$. Write
$\mathcal L(w),\mathcal R(w)$ for its left and right descent
sets, given by the simple reflections decreasing length on the
respective sides. Every finite subgroup is contained in a
conjugate of a finite standard parabolic
\cite[Proposition~29]{Cass}. We use the exchange condition, the word property, parabolic
factorization and the following facts
\cite[Chs.~1--2]{BjBr}, \cite[\S1]{BonDyer}. A descent set
generates a finite parabolic, and the longest word of any
subset of the left descents is a prefix. The element $u$ is
shortest in $W_Ku$ precisely if it has no left descent in
$K$. If $u$ has none but $uq$ does for $q\in S$, then
$uq=pu$ for some $p\in K$ and $\ell(uq)=\ell(u)+1$.
Ordering by prefixes gives the right weak order.
Each pair $x,y$ has a greatest common prefix, denoted
$x\wedge y$, by \cite[Theorem~3.2.1]{BjBr}. We will
use one more descent observation of Xi
\cite[Lemma~2.2]{XiComplete}. If the three exponents
among distinct $r,s,t$ are at least three, an element
with reduced prefix $rs$ cannot have $t$ as a left
descent. One may take its parabolic prefix on the three
letters before applying the result.

For two further prefix tests use the geometric representation
\cite[\S\S5.3--5.6]{Humphreys}, \cite[\S2.1 and
Proposition~2.1]{HL}. Write $\alpha_s$ for its simple roots
of norm one, with $(\alpha_s,\alpha_t)=-c_{st}$ for $s\ne t$,
where $c_{st}=\cos(\pi/m_{st})$ and $c_{st}=1$ for infinite
exponent. The action is $s(\beta)=\beta-2(\beta,\alpha_s)\alpha_s$.
For any reduced expression $s_1\cdots s_k$ of $x$ the roots
$s_1\cdots s_{j-1}(\alpha_{s_j})$ form its inversion set $\operatorname{Inv}(x)$,
the positive roots taken to negative roots by $x^{-1}$.
For a positive root $\beta$ with reflection $s_\beta$,
$\ell(s_\beta x)>\ell(x)$ exactly when $x^{-1}\beta$
is positive, by the inversion criterion
\cite[\S5.7]{Humphreys}. We also use the finiteness
criterion in \cite[\S6.4]{Humphreys}. The standard
form is positive definite exactly in finite type.
In a triangle with one exponent two and the others
$m,k$ this means $1/m+1/k>1/2$, by the determinant.
Two roots in one inversion set have inner product greater than $-1$.
Indeed if their inner product is at most $-1$, their
nonnegative span contains infinitely many positive roots of
their dihedral subsystem \cite[\S1.3 and Example~2.1]{HLR}.
All would be inversions. In particular a prefix $rs$
excludes descent $t$ if $c_{st}+2c_{rs}c_{rt}\ge1$, by
pairing $r(\alpha_s)$ with $\alpha_t$. This includes Xi's
observation.

In the geometric representation each reflection
determines a pair of opposite roots, and the roots
in the span of the simple roots for $K$ are precisely
the roots of the subsystem on $K$
\cite[\S5]{Humphreys}. We recall the double coset
factorization \cite[Proposition~2.7 and
Corollary~2.8]{BKPST}. If $d$ has no left or right
descent in $K$, it is shortest in $W_K d W_K$. Put
$P'=K\cap d K d^{-1}$ and $R'=d^{-1}P'd$.
Then
\[
 W_K\cap d W_Kd^{-1}=W_{P'},\qquad
 W_K\cap d^{-1} W_Kd=W_{R'}.
\]
Each element of the double coset is uniquely
$u\cdot d\cdot v$ with $u,v\in W_K$ and $v$ shortest
in $W_{R'}v$. In particular $dv$ is shortest on
the left for $K$. We use also the inverse form of
this rule.

For a system of reductions
in which each step decreases a nonnegative integer,
Newman's lemma \cite{Newman} gives a unique final
result if every two immediate reductions of one object
admit a common further reduction, allowing zero steps.

Let $\bar S$ be the set of $W$-conjugacy classes in $S$.
They are the components obtained by joining pairs with finite
odd exponent. Put $\Lambda=\Z[\bar S]$ as a free abelian
group, with basis elements $\bar s$. A weight $L$ is a
homomorphism from $\Lambda$ into a totally ordered abelian
group. Write $L(s)=L(\bar s)$ and extend to $W$ by adding
along a reduced word. Replace the target by the image
$\Gamma_L$ without changing the cells
\cite[Proposition~2.2]{BonSemi}. An integral weight takes
values in $\Z$. An identification of variables means that we
partition $\bar S$ into blocks and replace $\Lambda$ by the free
lattice on these blocks. The same convention applies in a
parabolic, where a single ambient class may split. Unless
otherwise specified we use the unrestricted lattice.
Positive and nonnegative refer to the values
on $S$, and the zero set is $\{s:L(s)=0\}$.

Put $A_L=\Z[\Gamma_L]$, now the group ring with monomials
$v^g$. The Hecke algebra $\HH_L$ has standard basis $T_w$,
length-additive products $T_xT_y=T_{xy}$, and
$T_s^2=1+(v^{L(s)}-v^{-L(s)})T_s$. The bar involution sends
$v^g$ to $v^{-g}$ and $T_w$ to $T_{w^{-1}}^{-1}$.
Use the bar-fixed basis
\[
       C_w=T_w+\sum_{y<w}p_{y,w}T_y,\qquad
       p_{y,w}\in\bigoplus_{g<0}\Z v^g,\qquad
       C_x C_y=\sum_z h_{x,y,z} C_z .
\]
This is the negative-power convention of
\cite[\S\S3--6]{LusztigBook}, \cite[\S1]{BonSemi}.
The $A_L$-linear anti-involution $*$ inverts indices of
either basis. The standard trace $\tau(T_w)=\delta_{w,1}$
satisfies $\tau(T_xT_y)=\delta_{x,y^{-1}}$.
Superscripts or subscripts specify the weight when necessary.
For a standard product $T_xT_y$, read a reduced expression of
$y$ from left to right. From an index $u$ a letter $s$ always
permits a \emph{crossing} to $us$. At a descent it also permits
a \emph{fold} at $u$ with coefficient $v^{L(s)}-v^{-L(s)}$.
For $L\ge0$ omit folds of weight zero. The fold vector is the
sum of the basis elements $\bar s$ at the folds. Every surviving
path has positive leading coefficient and degree equal to the
weight of its fold vector. Thus no cancellation is possible at
the largest such degree.

The left preorder $\leq_L$ is generated by $z\leq_L y$
if $h_{x,y,z}\ne0$ for some $x$. The subscript here denotes
the side. Use $\leq_R$ for right multiplication and
$\leq_{LR}$ for the preorder generated by both. One may
use simple generators, since they generate the algebra.
Mutual reachability defines the left, right and two-sided
cells. Write $\sim_\bullet^X$ for the equivalence at weight
$X$, with $\bullet=L,R,LR$. A lower set contains all
predecessors of its members. Its span is an ideal on the
chosen side. For a cell $E$ the module $V_E^X$ is the
quotient of its weak lower span by its strict lower span.
It has basis indexed by $E$. A two-sided section carries
two actions and an internal multiplication. Augmentation
$v^g\mapsto1$ gives the group ring $\Z W$ and the integral
module $\widehat V_E^X$. See \cite[\S8]{LusztigBook} and
\cite[\S2]{BonSemi}.

Leading words give $x\cdot y\le_R x$ and $x\cdot y\le_L y$.
Suppose $L$ is positive. We recall the right cover formula
\cite[(2.2)]{SeriesII}. For $ys<y<w<ws$ with
$\ell(w)=\ell(y)+1$, put $c=L(w)-L(y)$. Then
\begin{equation}\label{eq:covercoef}
 [C_y](C_w C_s)=
 \begin{cases}
  0& L(s)<c,\\
  1& L(s)=c,\\
  v^{L(s)-c}+v^{c-L(s)}& L(s)>c .
 \end{cases}
\end{equation}
The left version follows by inversion.
More generally, when
$sy>y$ and all weights are positive, the top term
in $C_sC_y$ is $C_{sy}$. The only other terms have
indices $z<y$ with $sz<z$. In descending Bruhat order
the coefficient $M^s_{z,y}$ is the unique bar-fixed
polynomial with the same nonnegative part as
\begin{equation}\label{eq:Msimple}
       v^{L(s)}p_{z,y}-
       \sum_{\substack{z<t<y\\st<t}} M^s_{t,y}p_{z,t}
\end{equation}
by \cite[Proposition~6.4]{LusztigBook}. Each constant term
is used once in completing the polynomial by bar.
The exponents of $M^s_{z,y}$ are strictly between
$-L(s)$ and $L(s)$, by this rule and descending
induction.

At positive weights the right descent set is constant on a left cell
\cite[\S8.6]{LusztigBook}. Changing signs on any set of
weight classes gives an isomorphism $T'_s\mapsto\epsilon_s T_s$,
where $\epsilon_s=-1$ on the changed classes and $1$ elsewhere.
It takes $C'_w$ to $\epsilon_w C_w$ for the resulting sign
character and commutes with $*$. Thus the preorders are
unchanged, and one twists each external action accordingly
\cite[Proposition~2.4 and Corollary~2.5]{BonSemi}.

\subsection{Arrangements and specialization}\label{sub:arr}
A finite rational arrangement is given by nonzero forms
$\lambda\in\Lambda$, up to proportionality, and is
\emph{complete} if it includes the coordinate forms.
A facet prescribes all their signs. A chamber has no zero
signs. A facet $F$ is incident to a facet $F'$ on its
boundary side, written $F\subseteq\overline{F'}$, if the
signs on $F$ are obtained from those on $F'$ by allowing
some signs to become zero. For a complete arrangement the set
$I_F=\{s\in S:X(s)=0\}$ is independent of $X\in F$.
Put $W_F=\langle I_F\rangle$. Write $\operatorname{tr}^{F}_\bullet$
for the translation equivalence of $W_F$ on the left, right
or both sides. The join $\vee$ of equivalences is the
equivalence generated by their union.

We use the ordered-weight form of Bonnaf\'e's conjectures
\cite[\S\S3.B--3.E, 4]{BonSemi}. Conjecture~A asks for a
finite complete arrangement satisfying the following for
each side.
\begin{enumerate}
\item[(a)] The partition is fixed on every facet $F$, defining
$\sim_\bullet^F$.
\item[(b)] With $C$ ranging over the incident chambers one has
\begin{equation}\label{eq:join}
          {\sim_\bullet^F}
          =\operatorname{tr}^{F}_\bullet\ \vee\
                 \bigvee_{F\subseteq\overline C}{\sim_\bullet^C}.
\end{equation}
\end{enumerate}
The inclusion from right to left in~\eqref{eq:join} is
called refinement here. The converse is generation.
When A holds, the smallest such arrangement is the essential
arrangement \cite[Proposition~3.11]{BonSemi}. Conjecture~B
uses this arrangement. Fix a cell $E$ on $F$ and a weight
in one incident chamber. The chamber cells in $E$ are to be
grouped in finitely many blocks with smaller cells placed in
the same or earlier blocks. The integral module of $E$ should
have a filtration whose sections are the direct sums of the
chamber modules in these blocks. A positive-domain statement
uses only strictly positive weights, so the translations in
\eqref{eq:join} are trivial.

\begin{lemma}[Finite sign tests {\cite[Lemma~2.1]{SeriesII}}]\label{lem:sign}
The signs of finitely many lattice elements at an ordered
weight are realized by an integral weight. At bounded
input lengths the canonical columns, the inverses of the
transition matrices, the products and all comparisons
between their exponents are determined by a finite list
of such tests.
\end{lemma}

The sign realization is also \cite[Lemma~2.2]{ZS}.
The extension to products follows by triangularity as
in \cite[Lemma~2.2]{ZFinite}.

A weak specialization $Y\to X$ is a homomorphism
$\psi:\Gamma_Y\to\Gamma_X$ preserving nonnegativity with
$\psi Y=X$. Extension along $v^g\mapsto v^{\psi g}$,
denoted by $\spc$, identifies the standard bases. One has
\begin{equation}\label{eq:trans}
       \spc(C_w^Y)=C_w^X+\sum_{z<w}n_{zw}C_z^X,\qquad
                              n_{zw}\in\Z .
\end{equation}
Indeed both triangular changes have nonpositive exponents,
and bar invariance of the resulting entries forces exponent
zero. See \cite[Lemma~5.1]{ZS}, \cite[Lemma~2.1]{ZFinite}
and \cite[(2.1)]{ZAffine} for this comparison, also in the
dagger convention. The lexicographic lift $(X,Y)$ has
$X$ as first coordinate and specializes weakly to $X$.
We will also use the description of orders in
\cite[Appendix~A, Proposition~A.6]{BonSemi}. On a
finite-rank lattice any weight is equivalent, after
identifying the image as an ordered group, to a finite
lexicographic list of real linear forms. Each successive
form is needed only on the common kernel of the preceding
ones and may be extended to the whole space. The length
of the list is at most the rank of the lattice.

\subsection{The leading ring and the integral hypothesis}\label{sub:properties}
For $p\in A_L$ let $\deg p$ be its largest exponent, with
$\deg0=-\infty$. Write $[v^g]p$ for its coefficient at $g$.
In finite rank Chen and Hu
\cite[Theorems~1.3--1.5]{CHbound} bound the number of folds in
a standard product independently of the inputs. In particular
integral weights give a finite degree bound, also at zero
coordinates. At positive integral weights Tang's bound
\cite[Theorem~1.1]{TangSharp} identifies the largest degree
with $\max_{K\ {\rm spherical}} L(w_K)$.
The negative triangular
changes of basis preserve a global upper bound. For integral
weights put
\[
 \ba_L(z)=\max_{x,y}\deg h_{x,y,z},\qquad
 \Delta_L(z)=-\deg\tau(C_z),\qquad
 \gamma_{x,y,z^{-1}}=[v^{\ba_L(z)}]h_{x,y,z}.
\]
Thus $\Delta$ may be infinite, and $\ba\ge0$ by $h_{1,z,z}=1$.
At ordered weights we use the same definition of $\ba$
when the maximum exists. An index $d$ is distinguished if
$\ba(d)=\Delta(d)$, and then
$n_d=[v^{-\ba(d)}]\tau(C_d)$.

By the \emph{integral hypothesis} on a zero set we mean that
every nonnegative integral weight with that zero set has the
following properties. We list the exact inputs so that the
statements for general systems are conditional only where
indicated.
\begin{enumerate}
\item[(H1)] One has $\ba\le\Delta$. The value weakly increases
on moving down the two-sided preorder. A comparison at equal
value on any side implies equivalence on that side.
\item[(H2)] The leading product
$t_xt_y=\sum_z\gamma_{x,y,z^{-1}}t_z$ on
$J=\bigoplus_w\Z t_w$ is associative, with $t_w^*=t_{w^{-1}}$.
A nonzero summand requires $x,y,z$ in one two-sided cell,
$z\sim_L y$, $z\sim_R x$ and $x\sim_L y^{-1}$.
\item[(H3)] Each left cell $D$ contains a unique distinguished
element $d$, with $d=d^{-1}$ and $n_d=\pm1$. The idempotent
$f_D=n_dt_d$ selects $D$ by right multiplication and $D^{-1}$
by left multiplication. The trace $\tau_J$ given by $n_d$ on
$t_d$ for distinguished $d$ and zero on other basis elements
satisfies $\tau_J(t_x^*t_y)=\delta_{xy}$.
\item[(H4)] On a level of $\ba$, every coefficient operator
of the left action commutes with every coefficient operator
of the right action. Here the actions are on the quotient
of the span of indices of value at least that level by the
span of those of strictly larger value.
\end{enumerate}
These are the usual consequences of Lusztig's P1--P15
\cite[\S\S14,18]{LusztigBook}. In particular (H3) uses
P2, P3, P5--P7 and P13, with no global unit required.
Under P4, (H4) is equivalent to P15 with independent
parameters \cite[\S14.2]{LusztigBook}, as in
\cite[\S2.3]{SeriesII}. Indeed, if the endpoints have
equal value, P4 forces each contributing intermediate index
to have that value. Taking coefficients in the two parameters
separately gives (H4), and summing gives P15. The
reformulation in \cite[\S14.15]{LusztigBook} assumes
P9 and P10 as well. Compare \cite[\S2]{Giso},
\cite[Proposition~2.3]{ZFinite} and \cite[\S2]{ZAffine}.
For the weaker hypotheses used below, P1 and P4 refer
just to the first two statements of (H1), and P7 to
cyclic symmetry of $\gamma$. Property P2 says that
$\gamma_{x,y,d}\ne0$ for distinguished $d$ requires
$x=y^{-1}$. We use these labels also at
zero or signed weights with the same formulas.
In the numbering of \cite[\S14.2]{LusztigBook}, P9
and P11 require that a comparison at equal value
give equivalence on the left and on both sides,
respectively. P13 requires a unique distinguished
$d$ in each left cell and $\gamma_{x^{-1},x,d}\ne0$
for every $x$ of that cell.
For completeness, P3 requires, for every $y$, a unique
distinguished $d$ with $\gamma_{y^{-1},y,d}\ne0$.
In that case P5 gives $\gamma_{y^{-1},y,d}=n_d=\pm1$.
Property P6 gives $d^2=1$. The three left cell
relations of P8 follow by cycling $x\sim_L y^{-1}$ for a
nonzero $\gamma_{x,y,z}$. P10 is the right version of P9.
P12 identifies the value on a standard parabolic with the
intrinsic value, and P14 gives $x\sim_{LR}x^{-1}$.

Write $J[e]$ for the span of the indices of value $e$.
Throughout, (T) means that the maxima exist, P1 and P4
hold and the leading coefficients have cyclic symmetry.
Under (T) the leading product is associative, with the
support in (H2) and the trace
$\tau_J(t_z)=[v^{-\ba(z)}]\tau(C_z)$ satisfying
\begin{equation}\label{eq:weakorth}
            \tau_J(t_x^*t_y)=\delta_{xy}.
\end{equation}
See \cite[\S4.1]{SeriesII}, following the quotient argument
of \cite[Lemmas~3.6--3.7]{XieComplete}. Under (T) and P15,
the connected components of the graphs of nonzero left
and right leading multiplication are the respective cells.
Equal-value comparisons give equivalences on each side.
Adding P2 gives (H1)--(H4)
\cite[Proposition~4.9 and Corollary~4.10]{SeriesII}.

In particular the positive integral hypothesis holds at
equal weights in finite rank. Indeed the positivity in
\cite{EW} and the degree bound in \cite{CHbound} give the
inputs of \cite[\S15]{LusztigBook}.

\subsection{Zero weights}\label{sub:zero}
Suppose $L$ vanishes exactly on $I$ and is positive elsewhere.
Let $G=W_I$,
$\widetilde S=\{gsg^{-1}:g\in G,\ s\in S\setminus I\}$ and
$\widetilde W=\langle\widetilde S\rangle$. By
\cite[Theorems~1.1, 1.8 and Corollaries~1.3--1.4]{BonDyer},
$(\widetilde W,\widetilde S)$ is a Coxeter system and
$W=\widetilde W\rtimes G$. Its weight at $gsg^{-1}$ is
$L(s)$. In this Coxeter system we can use the
positive roots of the original representation whose
reflections belong to $\widetilde W$. The simple
roots are $g\alpha_s$ for $g\in G$, $s\notin I$.
In particular positivity and inversions for these
roots can be read in the original representation
\cite[Theorems~1.1, 3.6 and Lemma~3.5]{BonDyer}.
For $w=xg$ with $x\in\widetilde W$ and $g\in G$, set
$\nu_I(w)=x$. This is a map of sets. The projection of a
second block in a product is conjugated by the group
component of the first,
\[
  \nu_I(w w')=\nu_I(w)\,g\nu_I(w')g^{-1}.
\]
For spherical $P$ let
$J_P=\{hsh^{-1}:s\in P\setminus I,\ h\in W_{P\cap I}\}$.
The same decomposition in $W_P$ gives
$\nu_I(w_P)=w_{J_P}$ in the positive system, since projection
takes reduced concatenations to length-additive ones with
the indicated conjugation. Indeed
$\widetilde\ell(x)$ counts the letters outside $I$ in any
reduced expression of $w$. We recall the matrix rule. For
$gsg^{-1},hth^{-1}$ use a shortest representative $v$ of
\[
  W_{I\cap s^\perp}g^{-1}h W_{I\cap t^\perp},\qquad
    s^\perp=\{q\in S:m_{qs}=2\}.
\]
For $s\ne t$ the exponent is $m_{st}$ if $v=1$ and $\infty$
otherwise. For $s=t$ the generators agree if $v=1$.
Otherwise the exponent is $m_{su}/2$ if $v=u\in I$ and
$\infty$ if $\ell(v)>1$, with $\infty/2=\infty$.

Bonnaf\'e \cite[Proposition~2.10 and Corollary~2.13]{BonSemi}
identifies the Hecke algebra with the corresponding crossed
product. For $x,y\in\widetilde W$ and $g,h\in G$ one has
\begin{equation}\label{eq:zero}
 C_{xg}=\widetilde C_x T_g,\qquad
 C_{xg} C_{yh}=\sum_z\widetilde h_{x,gyg^{-1},z} C_{zgh}.
\end{equation}
The left, right and two-sided cells are respectively
$G\widetilde D$, $\widetilde D G$ and $G\widetilde D G$,
taking a cell $\widetilde D$ on the corresponding side.

Here is the resulting transfer of the integral hypothesis,
as in \cite[\S2]{ZFinite}. If the positive system satisfies
(H1)--(H4), then $\ba(xg)=\widetilde{\ba}(x)$ by
\eqref{eq:zero}, and the trace vanishes off the identity
group component. Comparisons are comparisons in the positive
system up to the action of $G$. Thus (H1) follows. The leading
ring is $\widetilde J\rtimes G$, with trace supported on
$\widetilde J[1_G]$, where $[1_G]$ denotes the identity
component of this crossed product. The idempotent of
$G\widetilde D$ is the original idempotent of $\widetilde D$
in that component. This proves (H2)--(H3). In a triple product
with inputs $xg,yh,uk$, both orders in (H4) give the positive
comparison with inputs $x,gyg^{-1},(gh)u(gh)^{-1}$ and group
component $ghk$. Thus (H4) holds as well.

\subsection{Induction from a standard parabolic}\label{sub:parind}

Let $K\subseteq S$. Write $W^K$ for the shortest
representatives of the cosets $wW_K$, and $\HH_K$ for the
Hecke algebra of $W_K$ over the ambient coefficient ring.
The canonical basis restricts to $\HH_K$. We use Geck's parabolic
induction theorem \cite{GeckInd},
\cite[Proposition~3.2, Corollary~3.5 and
Theorem~3.6]{GeckRelative}. For a left cell $D$ in $W_K$
the induced module $\HH_L\otimes_{\HH_K}V_D^L$ is a
subquotient of the regular module with canonical basis
indexed by $xb$, $x\in W^K$, $b\in D$. In this quotient,
for $\bar C_b$ the class of $C_b$ in $V_D^L$, one has
\begin{equation}\label{eq:induce}
 T_x\otimes\bar C_b
 =\bar C_{xb}+\sum_{\substack{y\in W^K,\ \ell(y)<\ell(x)\\c\in D}}
            a_{yc}\bar C_{yc},\qquad \deg a_{yc}<0 .
\end{equation}

The zero-weight extension is
\cite[\S2.7, (2.8)]{SeriesII}. In particular the
parabolic equivalences lift by induction, the one-sided
partitions restrict by intersection, and the parabolic prefix map
$\pi_K(w)$, with $\pi_K(w)^{-1}w$ shortest modulo $W_K$
on the left, preserves the right preorder. Invert to
obtain the suffix map $\rho_K$ and the left preorder.
In this notation $\pi_I$ denotes a parabolic prefix in $W_I$,
independent of the set projection $\nu_I$ to $\widetilde W$.
For spherical $K$ at positive weights,
$C_{w_K}=\sum_{y\in W_K}v^{L(y)-L(w_K)}T_y$, and
$C_{w_K}\HH_L$ has canonical basis indexed by words
starting with $w_K$ \cite[\S\S8,12]{LusztigBook}.

\subsection{Finite parabolics and affine Weyl groups}\label{sub:affinput}

We use the finite classification \cite[Ch.~2]{Humphreys}.
In finite type we use
\cite[\S15]{LusztigBook}, \cite{EW},
\cite[Propositions~5.1--5.2]{Giso} and
\cite[Theorem~4.1]{TangP} for the positive integral hypothesis.
For rank at most three one can instead use
\cite[Theorem~9.1]{GaoXie}, including the finite
case $B_3$ discussed in \cite[\S25.1.A]{BonBook}.

Here is the dihedral formula used below
\cite[Table~1]{Guilhot}. At positive weights the identity and
longest element have values zero and $L(w_K)$, respectively.
For exponent at least three and equal weights all other values
are the common simple weight. For exponent $2k\ge4$ and
$L(t)>L(s)>0$ the element $s$ has value $L(s)$,
$[t,s]_{2k-1}$ has value $kL(t)-(k-1)L(s)$ and all the
remaining elements have value $L(t)$. The identity, the
longest element and the two exceptional elements in the
unequal case are singleton two-sided cells. Within the
remaining part the right cells are determined by the first
letter, the left cells by the last. For exponent two use a
direct product.

For an irreducible finite factor with two weight classes
write $a,b$ for the simple values. The positive essential
walls in $B_n$ are $b=ja$ for $1\le j<n$, with $b$ the
end parameter \cite[Theorem~4.9]{ZS}. In $F_4$ they are
$b=a$, $b=2a$ and $a=2b$ \cite[Theorem~5.4]{BonSemi}.
In $I_2(2k)$ only $b=a$ occurs
\cite[Proposition~5.1]{BonSemi}, in agreement with $B_2$.
A one-class factor has no positive wall. The full
arrangements include the coordinates and all sign images.

The finite partition and integral conclusions A and B are
assembled in \cite[Table~1 and Corollary~4.4]{ZFinite}.
Left cells restrict to left cells by nonempty intersection
with a standard parabolic
\cite{GeckInd,GeckRelative}, \cite[Remark~3.13]{BonSemi}.

We also recall the finite character formula. For a positive
integral weight write $s_\chi$ for the Schur element of a
generic simple character $\chi$, normalized by
$\tau=\sum_\chi s_\chi^{-1}\chi$ over a splitting field.
Identify characters by deformation at $v=1$. For any constituent
of a left cell module in our $C$ convention the cell value is
$\tfrac12\deg_v s_\chi$. In the convention obtained by
$T_s\mapsto-T_s^{-1}$ one uses the sign twist, or equivalently
minus half the least exponent. See
\cite[\S\S20.6, 20.10--20.11]{LusztigBook},
\cite[\S4]{TangP} and \cite[\S4.1]{TangAff}.
For $F_4$ these latter values are linear on the chambers
defined by the three walls above, by \cite[Table~1]{Giso}.
For $B_n$ use the product of Chlouveraki and Jacon
\cite[Theorem~3.2]{CJ} with $q=v^{2a}$ and parameters
$v^{2b},-1$. In a label consisting of two partitions of
total size $n$, the only mixed factors have degrees determined
by $ah\pm b$, where
\[
 h=\lambda_i-i+\mu'_j-j+1,\qquad (i,j)\in\lambda .
\]
Here $\lambda,\mu$ are the two partitions in either order
and $\mu'_j$ is the height of column $j$. In particular
$1-n\le h\le n-1$, by $i,j\ge1$, $j\le\lambda_i$ and
$\lambda_i+\mu'_j\le n$. Thus both extreme degrees are
linear on those same chambers.

For an irreducible affine Weyl group the positive integral
input is \cite[Theorem~1.1]{TangAff}. In affine root rank
two one can use \cite{GPG,GPC} in the unequal cases,
with \cite[Theorems~5.2 and~5.4]{Guilhot} for the partitions
and \cite[\S6]{ZAffine} for ordered and integral incidence.
These assertions concern the Coxeter group itself.

We spell out the connected-component formulation of
\cite[Conjecture~3.3 and Remark~5.6]{Guilhot}, including
its proposed extension to infinite Coxeter groups. At positive
integral weights let
\begin{equation}\label{eq:Gmax}
 m_L(w)=\max\{\ba_{L|_K}(d):d\in W_K,\ W_K\text{ finite},
                             \ d\text{ a factor of }w\}.
\end{equation}
The two-sided cells should be the connected components
of its fibres under left and right simple steps, and the
left cells the components under left steps alone. For
$\widetilde C_2$ and $\widetilde G_2$ this is
\cite[Theorems~5.1 and 5.3]{Guilhot}. With P12 and (H1)
it gives $\ba_L=m_L$. Indeed, an attaining factor $d$
has $m_L(d)=m_L(w)$ by inclusion of factors, and deleting
the parts around it stays in this fibre. Thus $w$ and $d$
are in one two-sided cell and P12 computes its value.
In particular the formula~\cite[(2.7)]{SeriesII} applies
to these two affine groups, by the dihedral calculation
\cite[Table~1]{Guilhot}. The value formula extends to
positive ordered weights by the finite tests of
\cite[Theorem~3.1 and the argument following Example~3.3]{SeriesII},
applied to the given word and its finite parabolic factors.

The integral hypothesis holds on every zero set in finite
and affine type. Apply the reduction in Section~\ref{sub:zero}
separately to each irreducible affine component. In such
a component a proper $I$ has $W_I$ finite, so
$\widetilde S$ is finite. Here is one way to see that
the new factors are finite or affine. In the geometric
representation with unit simple roots $\alpha_s$ and
pairings $-\cos(\pi/m_{st})$, with $\pi/\infty=0$,
take the roots $g\alpha_s$ of the new generators.
For two of them the pairing is $(\alpha_s,v\alpha_t)$
in the double coset notation of Section~\ref{sub:zero}.
When $v=1$ or $s=t,\ v\in I$ the matrix rule follows
directly from the reflection formula. For an infinite
exponent the images of the roots in the Euclidean quotient
are parallel. Indeed a rotation in the finite linear group
coming from two nonparallel reflecting hyperplanes would
have a fixed point and finite order. The pairing must be
$-1$. Indeed for $s\ne t$ it is nonpositive since
$v\alpha_t-\alpha_t$ is a nonnegative combination of roots
in $I$. For $s=t$ the same combination has a nonzero
coefficient at a node not commuting with $s$ when the
generators are distinct. To see this, apply the rightmost
letter of a shortest $v$ first. It does not commute with
$s$, and each subsequent step adds a nonnegative multiple
of the corresponding simple root by the root criterion for
length in $W_I$. Thus the pairing is strictly less than one.
The new Coxeter matrix of pairings is consequently positive
semidefinite, so the assertion follows from the classification
\cite[\S\S1.11--1.15]{LusztigBook}. For $I=S$ the positive
subgroup is trivial. For direct products the bases and
cell modules are tensor products, the functions $\ba$ add
and the preorders are componentwise, by multiplying structure
constants and using one factor at a time.

\subsection{Degree detection and specialization}\label{sub:prior}

Here are the results on degrees used below. A column
means a left cell, and a row a right cell. For a cell
or a level the coordinate projection in the canonical
basis is denoted by $p_E$. A weak or strict cut at $e$
means the indices with $\ba\ge e$ or $\ba>e$,
respectively. We use $M_X^{\ge e}$ and $M_X^{>e}$ for
their integral spans in canonical coordinates.

Under the integral hypothesis on the zero set of an
ordered weight $L$, (H1)--(H4) hold at $L$. There is
a unique $z=d_L(w)$ with
$[v^0](h^L_{w^{-1},w,z}\tau(C_z^L))\ne0$. The coefficient
is one, the value is $\deg h^L_{w^{-1},w,z}$ and the
fibres of $d_L$ are the left cells
\cite[Theorem~3.1]{SeriesII}. Use $d_L(w^{-1})$ for
right cells. We distinguish the hypothesis on an entire
zero set from a hypothesis at a single weight.

For a weak specialization $Y\to X$ with group map
$\psi$, reverse the order of $\ker\psi$ while keeping
the quotient order to obtain $Y'$. Write
$b_w=\spc(C_w^Y)$ in $X$-coordinates. If (T) holds at
$Y,Y'$, it holds at $X$ and
\begin{equation}\label{eq:height}
 \ba_X(w)=\psi(\ba_Y(w)),\qquad
 M_X^{\ge e}=\bigoplus_{\psi(\ba_Y(w))\ge e}\Z b_w
\end{equation}
by \cite[Theorem~4.5]{SeriesII}. The strict version holds
as well. If P1 and P4 hold on a dense set of positive
integral directions, these assertions apply to every
weak specialization and values restrict to every
standard parabolic \cite[Theorem~4.7]{SeriesII}.
At a single weight satisfying (T), a nonzero trace
summand for $w^{-1},w$ with $w\in W_K$ has index in $W_K$.
Cycling the leading coefficient realizes $\ba(w)$ inside
$W_K$, giving the same restriction as in the proof of that
theorem.

The integral hypothesis on the relevant zero sets gives
refinement for each weak specialization
\cite[Theorem~4.3]{SeriesIII}. In finite rank we use the
following consequences.
\begin{enumerate}
\item The hypothesis on \emph{every} zero set gives a
finite arrangement by the finite parabolic Schur element
comparisons of \cite[Corollary~5.7]{SeriesIII}. The
conclusion on all nonnegative weights uses (H4) at all
nonnegative integral weights. Equivalently, given a finite
list of forms supplying all values at positive integral
weights, one may use the comparisons of the list and all
coordinate signs by \cite[Corollary~5.6]{SeriesIII}.
Add all sign images for the signed domain.
\item On the positive domain alone use
\cite[Theorem~5.1 and the value formula of Corollary~5.7]{SeriesIII}
with the positive integral hypothesis. The list of values
is finite in the sense that a finite set of linear forms
suffices. The arrangement need only control facets in
that domain.
\item On each relatively open rational cone with fixed
coordinate signs, constancy of the two-sided partition,
linearity of every $\ba(w)$ and constancy of all three
partitions are equivalent under the integral hypothesis
on that zero set \cite[Theorem~6.1]{SeriesIII}.
The smallest complete arrangement for A{\rm(a)} retains,
besides coordinates, the hyperplanes across which some
value changes linear form \cite[Corollary~6.7]{SeriesIII}.
For the positive version apply the same argument inside
the positive orthant. A change across a relatively open
wall forces its hyperplane. On merging adjacent chambers
across omitted walls the linear forms agree, and they
extend to the faces by~\eqref{eq:height} applied to the
lifts $(X,Y)$. Hence the cone result applies on each new
facet without using (H4) on the coordinate boundary.
\end{enumerate}
Under the corresponding integral hypotheses, for an
incidence $X\in\overline F$, $Y\in F$ with constant
partitions on $F$, the integral filtration of an $X$-cell
$E$ has sections
\[
    \bigoplus_{\substack{D\subseteq E,\ D\text{ a }Y\text{-cell}\\
                           \ba_Y(D)=b}}\widehat V_D^Y
\]
in decreasing order of $b$, on each of the three sides
\cite[Theorem~6.3]{SeriesIV}. Only finitely many sections
are nonzero. In particular A implies B under these
hypotheses \cite[Corollary~6.4]{SeriesIV}.

We also record two comparisons used with arbitrary
finite-rank factors. At the largest value
$M(X)=\max_{w\in W}\ba_X(w)$ for $X>0$, each right
$X$-cell $D$ on that level has a form $\lambda_D$.
For its distinguished involution $d$, take the fold
vector of the unique path of degree $M(X)$ ending at
$d$ in $T_d T_d$. Then in every refinement $Y$ with
the same zero set,
\[
       \min_{w\in D}\ba_Y(w)=\ba_Y(d)=Y(\lambda_D)
\]
by \cite[Theorem~3.13]{SeriesX}. Secondly, for
$X\ge0$ write $X_\pm=(X,\pm\theta)$ and change signs
on negative simple weights to read the values. If the
secondary values have finite ranges, no partition of
one primary level into two nonempty unions of two-sided
$X$-cells can place the first union strictly above the
second in both lifts \cite[Theorem~3.8]{SeriesX}.
Here we assume the integral hypotheses on the zero sets
in use. Reversing the second coordinate for $X_-$
explains the opposite signs in \cite[(3.3)]{SeriesX}.

\smallskip
\noindent\emph{Spherical rank at most three.}
For Section~\ref{sub:threerankone} we give the precise
finite tests of \cite[\S5]{SeriesX}. Use the arrangement
of \cite[Corollary~8.31]{SeriesVII} comparing the linear
pieces of the finite parabolic values, including coordinates
and sign images. Let $X\ge0$ and write $\mathcal E_X$ for
the right join of \emph{all} incident chambers and the
right zero translations. A regular direction $\theta$
gives a lift $Y=(X,\theta)$ in an incident chamber. Put
$\lambda_\theta(w)$ equal to the second coordinate of
$\ba_{|Y|}(w)$, where $|Y|$ takes absolute values on the
simple letters. Its first coordinate is $\ba_X(w)$.
Every right $X$-cell $D$ has a segment
$S_D=[P_D-Q_D,P_D+Q_D]$ in $\Lambda\otimes_{\Z}\mathbb R$
with $P_D,Q_D\in\Lambda$ and
\[
 X(P_D)=\ba_X(D),\qquad X(Q_D)=0,\qquad
 \mu_D(\theta):=\min_{w\in D}\lambda_\theta(w)
        =\theta(P_D)-|\theta(Q_D)|.
\]
This is \cite[Theorem~5.4]{SeriesX}. A point is allowed. Every ambient minimum function
comes from a row in a spherical parabolic.
The minimum is unchanged on passing from a parabolic
row to its containing ambient row \cite[(5.9)]{SeriesX}.
A single member realizes the minima for all directions
at once. For a nontrivial segment it can be chosen with
all proper prefixes of strictly smaller primary value
\cite[Proposition~5.10]{SeriesX}.

For a nonempty family $\mathcal C$ of incident chambers the
two tests of \cite[Proposition~5.16]{SeriesX} are as follows.
\begin{enumerate}
\item In each spherical parabolic the restricted chambers
and its right zero translations generate the intrinsic
right partition at $X$.
\item For every ordered pair of right $X$-cells $D,R$
in spherical parabolics with the same positive primary
value, some $C\in\mathcal C$ gives
$\mu_R(\theta_C)\le\mu_D(\theta_C)$, with one regular
direction per chamber.
\end{enumerate}
Together these suffice for generation. The first is
necessary. For the full incident family the first always
holds, and the second fails exactly for pairs with $S_D$
nontrivial and $S_R$ in its relative interior
\cite[Corollaries~5.17 and~5.20]{SeriesX}. In this case
they are collinear with common midpoint. Write
$\mathcal H_X$ for the hyperplanes $L(Q_D)=0$ of such
pairs. For a finite row segment $T$, let $\mathcal T(T)$
consist of the words of its primary value realizing its
minimum formula in every regular direction, with a
spherical suffix $\rho_K(w)$ of the same primary value
whose intrinsic right cell has segment $T$. Impose also
the proper-prefix condition above for $\mathcal T_0(T)$.
Write $d_X^R(w)=d_X(w^{-1})$. These are the tests of
\cite[Theorem~5.14 and (5.6)]{SeriesX}. We will give
short witnesses for them under an extra diagram hypothesis.

\subsection{The type \texorpdfstring{$B$}{B} inputs for a positive wall}
\label{sub:dom}

We specify the type $B$ conventions used in
Section~\ref{sec:strict}. The group $W(B_n)$ consists of
signed permutations. In one-line notation right multiplication
by $s_0$ changes the first sign and $s_i$ interchanges
positions $i,i+1$ for $1\le i<n$. The weights are
$b=L(s_0)$ and $a=L(s_i)$ for $i>0$.

At $ra<b<(r+1)a$ with $a>0$, the right cells are the fibres
of the insertion tableau of rank $r$ and the left cells
those of the recording tableau
\cite[Theorem~1.1]{TangDomino}, \cite[\S\S2.3--2.6]{ZS}.
In domino insertion the initial diagram is the staircase
$\delta_r=(r,r-1,\ldots,1)$. Each step adds a horizontal
or vertical pair of edge-adjacent boxes. A letter starts
with the row insertion of a horizontal domino if positive
and the column insertion of a vertical domino if negative,
with labels ordered by absolute value. The recording tableau
labels the two new boxes by the step. We use the following
special cases of the bumping rule
\cite{vanLeeuwen,Taskin}. A positive decreasing run from
the start adds a horizontal domino to each of the successive
rows. Transposition gives the column rule for an initial
negative run with decreasing absolute values. A new
largest positive letter appends to the first
row and a new largest absolute letter with negative sign
appends to the first column. Two successive new positive
letters larger than all the preceding ones and in decreasing
order add a horizontal domino to each of the first two rows.
Indeed in a full overlap the displaced horizontal domino
goes to the end of the next row.

For a shape $\lambda$ use $l\ge\ell(\lambda)$ rows padded
by zeros, $l\equiv r+1\bmod 2$. Separate the numbers
$\lambda_j+l-j$ according to parity and replace each by
its integer half rounded down. From each decreasing list
of length $d$ subtract $(d-1,d-2,\ldots,0)$. This is the
two-quotient $(\alpha,\beta)$, even runner first. The
character in the $C$ convention has label
$(\beta',\alpha')$, where prime means transpose
\cite[\S4.1]{TangP}, \cite[\S2.4]{ZS}. We will use
the following version of the Schur formula for that
character label $(\lambda,\mu)$. Write $n(\nu)=
\sum_j(j-1)\nu_j$ and sort the combined rows as $\nu$.
With $h_{ij}^{\lambda,\mu}=\lambda_i-i+\mu'_j-j+1$
and $x_+=\max(x,0)$, its value is
\begin{align}
 -a n(\nu)&+a\sum_{\rho=\lambda,\mu}
               \sum_{(i,j)\in\rho}(h_{ij}^{\rho,\rho}-1)
       +\sum_{(i,j)\in\lambda}(a h_{ij}^{\lambda,\mu}+b)_+
       \notag\\[-2pt]
      &\hspace{30mm}
       +\sum_{(i,j)\in\mu}(a h_{ij}^{\mu,\lambda}-b)_+ .
       \label{eq:schur}
\end{align}
The two diagonal sums count both components even if equal.
This is half the highest degree in \cite[Theorem~3.2]{CJ}
with the parameters of Section~\ref{sub:affinput}.

For the numerical comparisons in Section~\ref{sec:finitefree}
put $t=b/a$ for positive real weights. Divide~\eqref{eq:schur}
by $a$ and denote the result by $F_{\lambda,\mu}(t)$.
Write $c_j=\binom j2$ and put
$g(\lambda)=2n(\lambda')-n(\lambda)$. In the asymptotic
range $t>n-1$ we have
\begin{equation}\label{eq:asymB}
       F_{\lambda,\mu}(t)=|\lambda|t+g(\lambda)+n(\mu'),
       \qquad n(\mu')=\sum_i c_{\mu_i}.
\end{equation}
This is the formula of Geck and Iancu
\cite[Example~3.6]{GIa} after the change of label
to $(\mu',\lambda')$. It follows also from~\eqref{eq:schur}.
Indeed $n(\nu)-n(\lambda)-n(\mu)$ counts
$\sum_j\lambda'_j\mu'_j$. This cancels the mixed term
in the sum of the $\lambda$-hooks. The expression
in~\eqref{eq:asymB} therefore holds whenever all the
$\lambda$-terms and none of the $\mu$-terms in the two
positive-part sums are active.

For a positive critical ratio $t=k$, use one-sided
derivatives of $F_{\lambda,\mu}$. For $|\epsilon|<a$
and $ka+\epsilon>0$, each mixed hook in~\eqref{eq:schur}
keeps a fixed sign on either side. Hence for $\epsilon\ne0$
\begin{equation}\label{eq:bslopes}
 aF_{\lambda,\mu}(k+\epsilon/a)
 =aF_{\lambda,\mu}(k)+\epsilon F_{\lambda,\mu}'(k^\pm),
                   \qquad \pm\epsilon>0 .
\end{equation}
The same formula with $+$ applies at $k=0$, using the right
limit at zero. The coefficients are integers. Once written
in this form the comparison also makes sense for ordered
weights.

At $b=(r+1)a$ the right cell is a union of insertion
fibres of rank $r$, related by moving through noncore open
cycles \cite[Proposition~3.1]{TangDomino},
\cite[\S\S2.5--2.6]{ZS}. We need only the following
criterion. A variable square has row plus column congruent
to $r$ modulo two. A noncore open cycle changes the shape
by removing a variable corner outside $\delta_{r+1}$ and
adding another variable square. In particular if there
is no removable variable corner, the fibre alone is the
wall cell. For the variable squares and the
two ends of an open cycle see \cite[\S2]{PietrahoConstruct}
and \cite[\S2.5]{ZS}. The wall partition is also the
join of the two adjacent partitions by the combinatorial
equivalence of \cite[Theorem~3.6]{PietrahoEquiv} together
with \cite[Proposition~3.1]{TangDomino}. The augmented
one-sided cell character on this positive wall is
multiplicity-free, meaning that each irreducible occurs
at most once \cite[(4.3)]{ZS}. The sign twist between
the two conventions does not affect multiplicities.
Both the finite
properties and the domino results used here rely on the
preprints \cite{TangP,TangDomino}.

\subsection{Finite cell characters on a wall}\label{sub:syminput}

We recall the character data used to classify free products
of finite factors. In this subsection use the dagger labels
of Section~\ref{sub:affinput}, twisting both the cell modules
and their constituents by sign. This has no effect on the
partitions or on any value assigned to an index.
For a finite wall cell the character is the sum of the
characters of the cells it contains from one incident chamber,
by the finite filtration already cited. Thus the set of
chamber values occurring on this wall cell is the set of
chamber values of its constituents. Each constituent occurs
in a unique two-sided cell. One can recover that partition
by chains of one-sided cells sharing constituents
\cite[\S\S20--21,23]{LusztigBook},
\cite[Corollary~2]{Gerr},
\cite[Corollary~1.8]{BonGeck}. For ordered weights, including zeros,
two left cells $D,E$ share a constituent precisely when
$D\cap E^{-1}\ne\varnothing$ by
\cite[Proposition~6.1]{ZOrder}. Thus the right cell $E^{-1}$
connects the left cells it meets through $E$. Indeed,
by {\rm(H1)} a path within a two-sided cell has constant
value, so each step is a one-sided equivalence. Thus the
join of the two one-sided relations gives the two-sided
partition. In particular a two-sided cell
need not give pairwise intersections of all constituent lists.

In type $B_n$ the character of a bipartition $(\lambda,\mu)$
has dimension $\binom{n}{|\lambda|}f^\lambda f^\mu$,
where $f^\lambda$ counts standard Young tableaux of shape
$\lambda$ \cite[Ch.~5]{GP}, \cite[\S2.4]{ZS}. Take
$b=ka$, $a>0$, with $k$ a nonnegative
integer. For a dagger label $(\alpha,\beta)$ and $N$ large,
put
\begin{equation}\label{eq:rows}
  P=\{\alpha_j+N+k-j:1\le j\le N+k\},\qquad
  Q=\{\beta_j+N-j:1\le j\le N\}.
\end{equation}
A single is an entry occurring in exactly one row, a
double one in both. There are $k+2d$ singles, where
$d=N-|P\cap Q|$. Use the following two facts.
\begin{enumerate}
\item In the two rows of numbers $aP+\epsilon$ and $aQ$
take the sum of the minima over all unordered pairs of
positions. Subtract the same expression for the empty
bipartition. This gives the value for $b=ka+\epsilon$
when $0\le\epsilon<a$
\cite[\S22.10 and Proposition~22.14]{LusztigBook}.
For $-a<\epsilon<0$ and $k>0$ the same formula works.
Indeed use $k-1,N+1$ and remainder $a+\epsilon$.
Both rows are then shifted by $a$ and the second has
one extra zero, so the changes cancel in the difference.
At $k=0$ the limiting formula at zero follows also by
specialization from $\epsilon>0$ for the incident labels.
\item For $k>0$ an ordinary one-sided wall cell character
in the dagger convention has the following set of labels.
Keep the multiset of the two rows. Pair the singles by
successive removal of adjacent pairs in the remaining
ordered set, leaving $k$ unpaired. Put the unpaired
singles in $P$ and one member of each pair in each row,
with all $2^d$ choices. All the indicated pairings occur.
This is the constructible-character description of
\cite[\S\S22.19--22.24]{LusztigBook},
\cite[Proposition~6.3]{Gconstruct}, \cite{Gerr}, using
\cite[Theorem~4.1]{TangP}.
\end{enumerate}
The same list rule for $k=0$ follows from the description
for the even signed permutation subgroup $W(D_n)$
\cite[\S22.26]{LusztigBook},
\cite[Proposition~6.7]{Gconstruct}. In fact this is
the positive subgroup at $b=0$. By~\eqref{eq:zero}
a one-sided cell character is induced from that subgroup
\cite[\S4]{ZS}. If there are singles, the two row exchanges
of a label restrict to the same irreducible and induction
includes both. With no singles, either of the two split
constituents induces to the single equal-row label.
At $a=0<b$ the wall right cells are indexed by the set of
absolute values of the negative letters, and the two-sided
cells by its size. In each such right cell the asymptotic
chamber contains all the shape labels with those component
sizes, by the ordinary bitableau correspondence on the
positive and negative subwords
\cite{BI}, \cite[\S4.3]{ZS}.

In type $F_4$ we number the simple reflections along
the chain with exponents $3,4,3$, giving weights $a$
to $1,2$ and $b$ to $3,4$. Here $a,b>0$.
We use Geck's numbering
of characters. For $b>2a>0$ all three partitions are
constant \cite[Corollary~4.8]{Gcompute},
\cite[Theorem~5.4]{BonSemi}. By \cite[Proposition~5.2
and Tables~1--2]{Giso}, the two-sided cells with value
forms $3b-3a$ and $3b$ have the single labels $2_1$
and $8_1$, respectively. Each form occurs just once
as a linear form in the table. The former cell covers
the latter in the two-sided order. Their left cells
have sizes two and eight, respectively, since the
leading Schur coefficients are one and the multiplicity
identity below applies. We use these labels for the
value table, independently of the convention for
twisting the cell character by sign. The one-sided characters
are the constructible characters of
\cite[\S22.27]{LusztigBook},
\cite[\S7.4 and Table~1]{Gconstruct}, \cite{Gerr}.
For $b=2a$ the two families of four characters have
dimensions $1,2,8,9$. The cell characters in each are
the pairs of dimensions $(1,8),(2,9),(8,9)$
\cite[Table~2 and Remark~4.10]{Gcompute}.
In the five-character family all degrees are $3b+a$
on both sides near $b=2a$. At equal parameters the family of
value $4a$ has five distinct column supports. All contain
$12_1$ and $16_1$. A computer calculation taking the supports of the constructible
characters in \cite[\S7.4 and Table~1]{Gconstruct}, with
\cite{Gerr}, gives the following description after removing
those two common labels. For $i=2,3$ the first two supports are
$\{1_i,4_{i+1},6_2,9_i\}$ and the last two are
$\{4_{i+1},6_1,9_i\}$ in that order. The middle support is
$\{4_1,6_2,9_2,9_3\}$. Multiplicities do not affect the
extrema.
The two other nonsingleton families have labels
$\{2_1,2_3,4_2\}$ and $\{2_2,2_4,4_5\}$.
In each use the two columns pairing the four-dimensional
label with either two-dimensional label. Equivalently, the
trace identity $\sum_\chi m_\chi/f_\chi=1$ for the cell
multiplicities and the leading Schur coefficients
\cite[Lemma~4.6]{Gconstruct} and the two-column lists
give the same degree extrema.

\subsection{Normal forms for two overlapping parabolics}\label{sub:visualpre}

Call a subset $D\subseteq S$ \emph{2-spherical} if every
pair in $D$ has finite exponent. The presentation diagram
has an edge for each such pair, including the commuting
pairs. A spherical subset is one with $W_D$ finite.
Fix a decomposition
\begin{equation}\label{eq:visual}
 S=A\cup B,\qquad I=A\cap B,\qquad
 m_{st}=\infty\quad(s\in A\setminus I,\ t\in B\setminus I).
\end{equation}
We take both $A,B$ proper. The presentation gives
the visual amalgam $W=W_A*_{W_I}W_B$ of
\cite[p.~174 and Lemma~4]{MTvisual}. For the split
obtained by omitting opposite ends of an infinite
pair see also \cite[\S1.1]{Caprace}. Condition
{\rm(FC)} of Charney and Davis \cite[\S4]{CD} means
that every 2-spherical subset is spherical. In
\eqref{eq:visual}, $I$
may be empty, or $W_I$ may be infinite. The normal form
theorem for amalgamated products
\cite[Chapter~I, \S1, Theorem~1]{SerreTrees}, using
inversion if necessary, gives a unique expression
\begin{equation}\label{eq:vnormal}
 w=x_1\cdots x_m c,\qquad
 x_i\in (W_{D_i}\cap W^I)\setminus\{1\},\quad
 c\in W_I,\quad D_i\in\{A,B\},\quad D_i\ne D_{i+1}.
\end{equation}
Here the $x_i$ are the syllables in this normal form.
Lengths add since moving a final $W_I$-factor to the
next group, combining adjacent factors and removing
trivial representatives never increase total length.
Start with a reduced expression to see equality.

For later use, the $i$th syllable together with the
largest possible adjacent parts in $W_I$ is
\begin{equation}\label{eq:vblock}
 \begin{gathered}
 p_i=x_1\cdots x_{i-1},\quad y_i=x_{i+1}\cdots x_m c,
 \qquad k_i=x_i\pi_I(y_i),\\
 w=p_i\cdot k_i\cdot q_i,\qquad
 q_i=\pi_I(y_i)^{-1}y_i,\qquad p_i,q_i^{-1}\in W^{D_i}.
 \end{gathered}
\end{equation}
Indeed a nonempty product of successive representatives
ending on the other side is shortest on the right for
$D_i$. Multiplication by any element of $W_{D_i}$
then adds lengths by~\eqref{eq:vnormal}. For the suffix
use inversion, or normalize $y_i$ from the opposite
end. Equivalently factor out the initial $W_I$-part
of $y_i$ and observe that the remaining first block,
if present, is on the other side and has no initial
letter in $I$. Conversely, if $p,q^{-1}\in W^D$
and $k\in W_D\setminus W_I$ for $D=A$ or $B$, then
$p k q$ adds lengths and gives just such a block.
To see this, a normal form starting on the side
opposite $D$ with trivial $I$-prefix can be appended
to $k=x h$ with $x\in W_D\cap W^I$, $h\in W_I$.
Moving $h$ through the new form adds lengths by
minimality and leaves the nontrivial syllables on
the same respective sides. The assertion on $p$
follows from its right minimality. This description
also shows that inversion reverses the list of
$k_i$ and inverts its entries.

Here are the value and cell rules from
\cite[Theorem~4.1 and Lemma~4.3]{SeriesV}.
For $D=I,A,B$, let $\ba_{D,L}$ denote the intrinsic
value at the restricted weight. Begin the block list
with $p_0=1$, $D_0=I$, $k_0=\pi_I(w)$. Put
\[
 f_L(w)=\max_{0\le i\le m}\ba_{D_i,L}(k_i).
\]
Assume (H1)--(H4) in both factors at a nonnegative
integral weight. They then hold in $W$, and $\ba_L=f_L$.
At the \emph{first} index attaining the maximum, the triple
$(p_i,D_i,[k_i]_{R,D_i})$ classifies the right cell, where
the last entry is the intrinsic right cell of $k_i$.
The distinguished involution is $p_i d p_i^{-1}$ for
the distinguished involution $d$ of that row, with its
sign. For $p\in W^D$, $D=A,B$, $h\in W_D$,
\[
   f_L(p h)=\max\{\ba_{D,L}(h),f_L(p\pi_I(h))\}.
\]
Both terms are constant on a right cell of $h$.
At a nonnegative ordered weight the same value and
cell rules hold if any finite sign conditions realized
there admit a common nonnegative integral realization
satisfying the two factor hypotheses.

For the collection $\mathcal M$ of maximal 2-spherical
sets the same hypotheses on the restrictions to all
its members suffice \cite[Theorem~4.8]{SeriesV}.
Then $\ba_L(w)$ is the maximum of the intrinsic values
of factors of $w$ in the $W_D$, $D\in\mathcal M$.
The right relation is generated by simple right steps at
constant value and the changes $p h\leftrightarrow p h'$
for $p\in W^D$ and $h,h'$ in a single right cell of $W_D$.
These assertions allow infinite intersections. For the
earlier positive integral results under finiteness of the
common parabolic or of both distinguished sets see
\cite[round~17, finite overlap, opening and \S\S7, 10,
and infinite overlap, \S\S9--15]{TangNotes}. The local
idempotents in \cite[round~18, \texttt{main\_progress.md},
finite local sources for known parabolics]{TangNotes}
concern the induced action from a parabolic on a fixed
level. For the full block rule we use
\cite[Theorem~4.1]{SeriesV}.

A useful special case of the parabolic coset rule
is that $\pi_D(w s)$ equals $\pi_D(w)$ or
$\pi_D(w)r$ for a simple $r\in D$ conjugate to $s$.
Indeed if $w=h\cdot q$ with $h=\pi_D(w)$, either
$q s$ is again left minimal or $q s=r q$. Also
$\pi_I\pi_D=\pi_I$ when $I\subseteq D$.

\subsection{Trees of parabolics}\label{sub:vtpre}

Use the following version of a visual decomposition
\cite[p.~177, Lemma~4 and Corollaries~5--6]{MTvisual}.
Let $T$ be a finite tree. Its vertices $v$ carry sets
$D_v\subseteq S$ covering $S$. Every pair of distinct
generators of finite exponent belongs to some $D_v$.
For each generator the vertices carrying it form a
connected subtree. An edge $e=uv$ carries
$I_e=D_u\cap D_v$. We may contract an edge when one
of its endpoint sets contains the other, keeping the
larger set. Henceforth assume no such edge remains.
Cutting any edge gives~\eqref{eq:visual}, with $A,B$
the unions of the sets on the two sides and $I=I_e$.
Conversely, an iterated splitting by~\eqref{eq:visual}
with spherical intersections gives such a tree with
spherical $I_e$. Indeed each spherical intersection
lies in some vertex on either side, since every
$2$-spherical subset is contained in a vertex set
\cite[Corollary~6]{MTvisual}. Join two such vertices.

The Bass--Serre tree $\mathscr T$ has vertices
$(v,gW_{D_v})$ and edges $(e,gW_{I_e})$, each joining
the two indicated vertex cosets. This description
uses the inclusions as edge maps
\cite[p.~177 and Lemma~4]{MTvisual}. We retain the
vertex and edge types even when writing just the
cosets. For each $w\in W$ the vertices containing
$w$ form a copy of $T$, with the same assertion for
the edges. A pair $w,ws$ lies in one vertex coset.
Consequently, whenever we use moves each lying in
a vertex coset, a path of moves crossing an edge
of $\mathscr T$ must visit its edge coset. Indeed
one may connect successive choices of vertices
through the subtree containing the intermediate
element. The same argument allows a specified
vertex at either endpoint.

\subsection{Graph products and the order of syllables}\label{sub:graphpre}

Let $\mathcal G$ be a simple graph with vertex set $\mathcal I$
and let $(W_i,S_i)$ be nontrivial Coxeter systems with disjoint
simple sets. Their \emph{graph product} $W$ retains the internal
Coxeter matrices. For distinct vertices $i,j$, every exponent
between $S_i$ and $S_j$ is two if they are adjacent and infinite
otherwise. Thus edges of $\mathcal G$ indicate commutation.
A clique is a set of pairwise adjacent vertices. The link
$\operatorname{lk}(i)$ consists of the neighbours of $i$, and
$\operatorname{st}(i)=\{i\}\cup\operatorname{lk}(i)$.
The weights on different vertex groups can be chosen
independently. We write $L_i$ for the restriction of $L$ to
$W_i$. A graph with no edges gives a free product, and a
complete graph gives a direct product. In a direct product the
Hecke algebras and canonical bases are tensor products, the
preorders and cells are products, and the $\ba$-values add
whenever the maxima exist. These facts follow by multiplying
the tensors. In particular {\rm(H1)--(H4)} pass to a finite
direct product.

A syllable is a nonidentity element $b\in W_i$, of vertex
$i$. Call a sequence of syllables normal if two successive
occurrences of the same vertex $i$ always have a syllable
between them at a distinct vertex outside
$\operatorname{lk}(i)$. Green's normal form theorem
\cite[Theorem~3.9]{GreenGraph} gives such a sequence for
every element, unique up to interchanging consecutive
syllables at adjacent vertices. Coxeter lengths add.
Indeed forming a normal sequence by interchanging,
combining and deleting syllables never increases the
sum of lengths. The heap of a normal sequence is the
partial order on its occurrences generated by placing
an earlier occurrence below a later one if their vertices
agree or are nonadjacent
\cite{Heaps,ChaoMacauley}. Its linear extensions are
exactly the possible normal sequences. A prefix closed
downwards in this order can be placed first. An antichain
is a set of pairwise incomparable occurrences. Its vertices
form a clique, and one can place the antichain consecutively
between its strict predecessors and its strict successors,
assigning any remaining occurrences to one side in a
compatible order. We include the empty antichain.

For a finite poset the antichains of largest cardinality,
ordered by inclusion of their downward closures, form
Dilworth's lattice \cite{Dilworth}. In particular, for two
such antichains the minimal and maximal elements of their
union again give antichains of largest cardinality, their
meet and join. We will use the corresponding statement
for positive weights in an ordered group.

\subsection{Finite parabolic character matrices}\label{sub:spchar}

Let $\mathcal F$ be the set of maximal spherical subsets
of $S$, including $\varnothing$ if $S$ is empty. Fix
a positive integer $m$ divisible by every finite $m_{sr}$
and take $k=\Q(\zeta_m)$, with $\zeta_m$ a primitive
$m$th root of unity. This field contains all
$\cos(2\pi/m_{sr})$ for finite $m_{sr}$, so splits every
finite standard parabolic by \cite[Theorem~6.3.8]{GP}.
Use the Laurent ring $R=k[\Lambda]$, writing its
monomials as $z^\lambda$. In $W_J$ use the parameters
$z^{[s]}$ for the ambient conjugacy classes $[s]\in\bar S$.

For each $J\in\mathcal F$ there is an algebra map from the
Hecke algebra over $R$ to $R[W_J]$, equal to the identity
at $z=1$ and an isomorphism over $\Frac R$. This is
\cite[Theorem~2.12 and Corollary~5.5]{Giso}, which allows
any weight function with group ring a domain. Composing
with the ordinary irreducible matrix representations over
$k$ gives matrices with entries in $R$. Denote their
characters by $\chi$ and their dimensions by $d_\chi$.
The determinant of the algebra map evaluates to one at
$z=1$. Thus after imposing any relations
$z^\lambda=v^{L(\lambda)}$ for integral $L$, the matrices
still give a split system over $k(v)$, including when some
weights vanish or some parameters become equal.

For each such character use the Schur element
\begin{equation}\label{eq:spcharacter}
 s_{J,\chi}=\frac1{d_\chi}\sum_{u\in W_J}
    \chi(T_u)\chi(T_{u^{-1}}),\qquad
 \tau_J^{\rm std}=\sum_\chi s_{J,\chi}^{-1}\chi .
\end{equation}
Here $\tau_J^{\rm std}$ is the coefficient of $T_1$ in
the finite Hecke algebra. These are the orthogonality
relations in \cite[\S3]{Giso} for the dual bases
$T_u,T_{u^{-1}}$. In particular $s_{J,\chi}\in R$ and
$s_{J,\chi}(1)=|W_J|/d_\chi$.
All matrices and Laurent polynomials in this construction
are defined over the ring of integers of $k$ with finitely
many rational primes inverted.

We also use the scalar of the full twist. For $W_J$
finite with longest element $w_0$ and positive integral
weight $Y$, write $s_{Y,\chi}$ for the specialized Schur
element. Write $\gamma_\chi$ for the scalar of $T_{w_0}^2$
on $\chi$. Then
\[
          s_{Y,\chi}=\gamma_\chi s_{Y,\chi\otimes\mathrm{sgn}}.
\]
Indeed P1--P15 hold by Section~\ref{sub:affinput}.
In the notation of \cite[\S1.5(a), Lemmas~1.4, 1.6
and the proof of Lemma~1.8, p.~388]{LusLongest}, we have
$f_{E_v}=s_{Y,\chi}$ and $\gamma_\chi=v^{2n_E}$.
The formula is the identity for $f_{E_v}$ in that proof.

For the simultaneous averages below we use Sion's
minimax theorem \cite[Theorem~3.4]{Sion}. If $f$ is
continuous on a product of two compact convex sets,
its superlevel sets in the first variable and its
sublevel sets in the second being convex, then
$\max_x\min_y f(x,y)=\min_y\max_x f(x,y)$.

\section{Finite parabolic factors of types \texorpdfstring{$A_1$ and $A_2$}{A1 and A2}}\label{sec:RA}

We now allow commuting pairs with common finite neighbours
and finite standard parabolics of unbounded rank as the
diagram varies. Assume
\begin{equation}\label{eq:smallpar}
 \begin{gathered}
 m_{st}\in\{2,3,\infty\}\quad(s\ne t),\\
 m_{rs}=m_{st}=3,\ r\ne t
             \quad\Longrightarrow\quad m_{rt}\ne2 .
 \end{gathered}
\end{equation}
Equivalently, every irreducible component of every finite
standard parabolic has type $A_1$ or $A_2$. Indeed, two
incident bonds of order three in a finite parabolic would
give $A_3$ or the infinite triangle with all exponents three.
Right-angled systems are included. We use the standard
product in the original algebra to control all the
successive quotients. For a nonnegative weight $L$ put
\begin{equation}\label{eq:smallf}
       f(x)=\max\{L(w_J):J\text{ spherical},\
                                  w_J\text{ a factor of }x\}.
\end{equation}
This includes the empty factor. For comparison,
\cite[\S9 and Appendix~B]{XieComplete} gives the induction
and the right-angled case. The second condition of
\eqref{eq:smallpar} permits triangles with all three
exponents equal to three, including triangles attached
to different commuting subsets.

\begin{theorem}\label{th:RA}
Assume~\eqref{eq:smallpar}. For every positive integral
weight Lusztig's P1--P15 hold. At all nonnegative ordered
weights one has $\ba_L=f$, and the right cells are the
connected components of the steps by simple right
multiplication at constant $f$. Every
right cell has a unique shortest member $y$ and consists
of the elements of its level with prefix $y$. Use
inversion for left cells.

The integral hypothesis holds on every zero set, and
Bonnaf\'e's Conjectures~A and B hold. One may use all
comparisons of the spherical longest weights, together
with coordinates and sign images, for A. For any
incident chamber the filtration is in decreasing order
of the chamber values, with the integral sections
in~\cite[(6.4)]{SeriesIV}.
\end{theorem}

\subsection{Reductions across a finite parabolic}\label{sub:threebraid}

First take $L>0$. We need two consequences of
\eqref{eq:smallpar}. They extend the length arguments
of \cite[Lemmas~5.2--5.3]{SeriesVI} by
allowing commuting letters on both sides.

\begin{lemma}\label{lem:threepair}
If a reduced word ends in $st$ with $m_{st}=3$,
each right descent outside this pair commutes with both.
If $xy$ does not add lengths and
$\mathcal R(x)\cap\mathcal L(y)=\varnothing$,
there are letters $r,s$ of exponent three such that
$x$ ends in $rs$ and $y$ begins in $rs$.
\end{lemma}
\begin{proof}
A further descent $u$ has finite exponent with $t$.
On removing $t$ it remains a descent, so it also
has finite exponent with $s$. The all-three triangle
is excluded for this descent by Xi's prefix test in
Section~\ref{sub:weight}, applied after inversion. The only remaining option is
commutation with both.

For the second assertion read a reduced expression of
$y$ after $x$ with the first decrease as early as
possible. Call the letter causing it $s$ and the
preceding letter $r$. These two letters form a finite
pair of descents just before the decrease. They cannot
commute, by minimality, so the word just before
appending $r$ ends in $rs$, by stripping $r$ from
the longest suffix. If a letter of $y$ immediately
precedes this $r$ in the given expression, it is
either $s$ or commutes with $r,s$ by the first assertion.
In the former case change $srs$ to $rsr$ to obtain an
earlier decrease. In the latter move this commuting
letter past $rs$. The suffix $rs$ before the append
persists on stripping the commuting letter, again giving
an earlier decrease. Thus the first decrease occurs at
the second letter of $y$.
\end{proof}

For a spherical $K$, write $H$ for a product of words
on its distinct irreducible components, each having
full support there. Thus on a singleton we take its
letter, and on a pair we take either an alternating
word of length two or the longest word. All the
products over components are length-additive.

\begin{lemma}[A product with prescribed middle word]\label{lem:threemiddle}
Suppose
\begin{equation}\label{eq:threeprotect}
 \begin{gathered}
 x,y^{-1}\in W^K,\qquad \mathcal R(xw_K)=K,\\
 q\in\mathcal R(x),\quad q\notin K,\quad
 \{i\}\text{ a component of }K,\quad m_{qi}=3,\quad
 q\text{ commutes with }K\setminus\{i\}\\
            \Longrightarrow\quad y\text{ does not begin in }qi .
 \end{gathered}
\end{equation}
Then
\begin{equation}\label{eq:threebound}
                \deg(T_x T_H T_y)\le L(w_K)-L(H).
\end{equation}
In particular $xw_Ky$ adds lengths. The hypotheses
hold whenever $w_K y$ adds lengths,
$\mathcal L(w_K y)=K$ and $x=y^{-1}$.
\end{lemma}
\begin{proof}
The last statement follows since $y$ beginning in $qi$
would give descent $q$ at $w_K y$ by the braid $iqi=qiq$.
We prove the bound by induction on
$\ell(x)+\ell(H)+\ell(y)$. When the right side is zero,
any decrease while reading the word would permit a
positive fold followed by crossings, proving the stated
length assertion.

First $\mathcal R(xH)\subseteq K$. An outside descent
$q$ commutes with every pair component by
Lemma~\ref{lem:threepair}, applied with that component
last. It has finite exponents with all the singleton
components and can fail to commute with at most one,
by~\eqref{eq:smallpar}. Strip the parts with which it
commutes, retaining the descent. Reinserting the longest
words there instead would give descent $q$ in $xw_K$,
which is impossible.

If $xHy$ is reduced the bound follows. Otherwise apply
Lemma~\ref{lem:threepair} to $xH,y$. We obtain a suffix
$rs$ and prefix $rs$ with $s\in K$, $r\notin K$.
The letter $s$ is a right descent of $H$ by parabolic
factorization. Write the component ending in $s$ last.
If it is a singleton, $r$ is a descent after stripping
$s$ and hence makes finite exponents with all the
remaining component endings. It commutes with each pair
component by Lemma~\ref{lem:threepair} and with every
other singleton by~\eqref{eq:smallpar}. Thus $r$ is a
descent of $x$, contrary to~\eqref{eq:threeprotect}.
If the component is a longest word on a pair, the
two remaining letters after stripping $s$ would force
$r$ to commute with $s$, also impossible.

We are left with $H=H_0\,ts$ on
$K=K_0\sqcup\{t,s\}$. The descent $r$ after stripping
$s$ makes a finite exponent with $t$. It must be
three by~\eqref{eq:smallpar}. As before $r$ commutes
with $K_0$, and is a descent of $xt$. The two descents $r,t$ of $xt$ give its longest
suffix $trt$. Since $y$ has no initial $s$, its initial
$\,\{r,s\}$-factor $rs$ cannot extend to $rsr$. Thus
\[
     x=x_0\cdot tr,\qquad y=rs\cdot y_0 ,
\]
where $x_0$ has neither $t$ nor $r$ as right descent,
and $y_0$ has neither $r$ nor $s$ as left descent.
With $\xi_r=v^{L(r)}-v^{-L(r)}$ and $x'=x_0 r t$,
the quadratic relation gives
\begin{equation}\label{eq:threeturn}
 T_x T_H T_y
     =\xi_r T_{x'}T_{H_0\,srs}T_{y_0}
                +T_{x'}T_{H_0\,sr}T_{y_0}.
\end{equation}
Indeed $xt=x_0 rtr$ and $sy=srs y_0$. Replace $srs$ by
$rsr$ and expand the adjacent $T_r^2$.
Both new concatenations are shorter. For
$K'=K_0\sqcup\{r,s\}$ the two right sides of
\eqref{eq:threebound} have respectively lost $L(r)$
and stayed unchanged. It suffices to check
\eqref{eq:threeprotect} for $x',y_0,K'$.

The required minimality on $K_0$ follows by
commutation, and that for $y_0$ on $r,s$ was just
proved. The suffix $rt$ of $x'$ excludes descent
$s$, and $r$ is excluded by the parabolic suffix
$rt$. If an outside descent $q$ existed at $x'w_{K'}$,
it would commute with $r,s$ since $K'\cup\{q\}$
would be spherical. In particular $q\ne t$. It would
remain a descent at $x'w_{K_0}$, which ends in $rt$,
so $q$ would commute with $t$ as well. Moving between
$x_0rt$ and $x_0tr$ and appending the old longest
word on $t,s$ would then give a descent $q$ at
$xw_K$. Finally any offending $q$ in the second
line of~\eqref{eq:threeprotect} for the new data
would commute with $r,s$ and also with $t$, by the
suffix $rt$ of $x'$. The singleton $i$ would be in
$K_0$. Hence $q$ would remain a descent at $x$ and
$qi$ could move across $rs$ in $y=rs y_0$, giving the
same obstruction before the change. This concludes
the induction.
\end{proof}

\begin{example}\label{ex:threeturn}
Let $r,s,t$ have all three exponents equal to three,
give them common weight $a$ and take $K=\{r,s\}$,
$H=rs$, $y=trsr$, $x=y^{-1}$. We have
$\mathcal L(w_Ky)=K$. In this case
\[
     T_x T_H T_y=T_{rstrstrs}+
                        (v^a-v^{-a})T_{rsrtrstrs}.
\]
Indeed the concatenation is $rsrtrstrsr$.
Replace the final $rsr$ by $srs$, then $rtr$ by
$trt$ in the first five positions and the next
$sts$ by $tst$. Apply the quadratic relation at $tt$. The two reduced
outputs can equally be read in~\eqref{eq:threeturn}. The bound in
\eqref{eq:threebound} is attained despite $H\ne w_K$.
\end{example}

\subsection{From a standard square to all levels}\label{sub:threesquare}

Write $\langle A,B\rangle=\tau(A^*B)$, so the standard
basis is orthonormal and the pairing is bilinear.
For the moment allow any diagram and any nonnegative
ordered weight. Degrees in the standard basis are
maxima over all output indices. Set
\[
          g_L(x)=\deg(T_{x^{-1}}T_x).
\]
Here and below the degree of a zero coefficient is
$-\infty$.

\begin{lemma}\label{lem:squarenorm}
In arbitrary type $g_L(x)=g_L(x^{-1})$, and $g_L$
cannot decrease on passing from a factor to a word.
One has
\begin{equation}\label{eq:squareineq}
       f(x)\le g_L(x),\qquad
       2\deg(T_xT_z)\le g_L(x)+g_L(z).
\end{equation}
Under {\rm(T)} one also has $\ba_L(x)\le g_L(x)$.
If $\ba_L(x)=g_L(x)=e=\ba_L(z)=g_L(z)$, the degree
$e$ standard coefficients of $T_xT_z$ at outputs
of value $e$ are the corresponding leading canonical
coefficients. In particular those entries are nonnegative.
\end{lemma}
\begin{proof}
The degree of $\langle A,A\rangle$ is twice the
degree of $A$, since the top coefficient is a sum
of squares. Cyclicity of the trace gives
\begin{equation}\label{eq:squarepair}
 \langle T_xT_z,T_xT_z\rangle
          =\langle T_{x^{-1}}T_x,T_z T_{z^{-1}}\rangle .
\end{equation}
Apply cyclicity also to the norm squares of
$T_{x^{-1}}T_x$ and $T_xT_{x^{-1}}$, which coincide.
This gives the inversion assertion and the product bound.

For $x=b\cdot u\cdot c$ in the square take the identity
term in $T_{b^{-1}}T_b$, a path of degree $g_L(u)$
in $T_{u^{-1}}T_u$ and only crossings in the remaining
multiplications. Every allowed standard path has
positive highest coefficient, so the degree cannot
decrease. For $u=w_J$ one can fold every positive
letter and cross the zero letters as in
\cite[Proposition~5.1]{SeriesII}, proving the first bound.

Under {\rm(T)}, write $e=\ba_L(x)$. By
\eqref{eq:weakorth} there is a nonzero leading
coefficient in $C_{x^{-1}}C_x$ at some output of
value $e$. Replacing the inputs by standard elements
cannot affect this coefficient since at this canonical
output all canonical products have degree at most $e$
and the corrections have negative degree. Rewriting
a standard product in the canonical basis cannot raise
its degree, proving $\ba_L(x)\le g_L(x)$. The same
input argument for $x,z$ in the last assertion,
followed by the bound on the standard product and
strict negativity in the change of output, proves
the assertion.
\end{proof}

Return to~\eqref{eq:smallpar}. We use both the
maximal parabolic at the beginning of a word and all
the factors in its interior.
\begin{theorem}[The standard square]\label{th:threesquare}
Under~\eqref{eq:smallpar}, at every positive ordered weight
\begin{equation}\label{eq:threesquare}
  \deg(T_{x^{-1}}T_x)=f(x),\qquad
         2\deg(T_x T_z)\le f(x)+f(z).
\end{equation}
If $f(y)=N$ and no proper prefix of $y$ has this
value, put $P=\mathcal R(y)$ and $w=w_P$. Then
$y=p\cdot w$, $L(w)=N$ and
\begin{equation}\label{eq:threesqtop}
             [v^N]T_{y^{-1}}T_y=T_w .
\end{equation}
For $f(z)\le N$, the coefficient at $v^N$ in $T_yT_z$
is zero unless $z=w\cdot q$, when it equals $T_{y q}$
and $yq=y\cdot q$.
\end{theorem}

\begin{proof}
In the assertion on prefixes, any attaining factor has
to be a suffix. Its support is contained in $P$, so
positivity and~\eqref{eq:smallf} force it to be $w_P$.
We prove the square bound and the assertion on its top
coefficient simultaneously by induction on length.
The identity causes no difficulty.

For $x\ne 1$ take $K=\mathcal L(x)$ and write
$x=w_K\cdot u$. Then
\[
 T_{x^{-1}}T_x
   =\sum_{H\in W_K} [T_H](T_{w_K}^2)\ T_{u^{-1}}T_H T_u .
\]
The degree of the scalar is $L(H)$, with coefficient
one, by the finite calculation of
\cite[Lemma~6.1]{TangSharp}, also \cite[(2.11)]{SeriesII}.
The ordered statement follows from the same argument.
Indeed the trace rotates it to the coefficient of the
longest element in the product by $T_H$ at that
element, where the full fold is unique. We use only
this finite calculation. All sums of standard paths
are positive at their highest degree.

If $H$ has full support in $K$, the summand has
degree at most $L(w_K)$ by Lemma~\ref{lem:threemiddle}.
If $H$ has support $J\subsetneq K$, the very same
middle product with a scalar of the same degree
occurs in the square for $w_J u$, a proper suffix of
$x$. Its degree is therefore at most
$f(w_J u)\le f(x)$ by induction. This proves the
upper bound.

Now take $x=y$ as in~\eqref{eq:threesqtop}. A full
support term at degree $N$ requires $L(w_K)=N$,
so $y=w_K$ by the prefix condition. In this case
only $H=w_K$ works. In a proper support term attaining
$N$, the suffix $w_J u$ has value $N$ and also has
no proper prefix of that value. Indeed such a prefix
could be extended on the left to a proper prefix of
$y$ of value $N$. Its attaining suffix is still $w_P$,
since its right descents are right descents of $y$.
By induction only $T_w$ can occur at this degree.
Its coefficient is one by
\[
        [T_w]T_{y^{-1}}T_y=[T_y]T_yT_w
\]
and the unique full fold.

Lemma~\ref{lem:squarenorm} gives the reverse bound,
and now also the product bound. For $x=y$ and $f(z)\le N$ the coefficient at
$2N$ on the right of~\eqref{eq:squarepair} is
$[v^N T_w]T_z T_{z^{-1}}$ by~\eqref{eq:threesqtop}.
Cyclicity gives $[v^N T_z]T_w T_z$, which is one for
$z=w\cdot q$ and zero otherwise. In the former case
folding $w$ and crossing $p$ already contributes
$T_{yq}$ at degree $N$ in $T_y T_z$. A decrease
in crossing $p$ would give a further fold, contradicting
the bound. The sum of squares excludes every additional
term at degree $N$.
\end{proof}

\begin{example}\label{ex:threesqorder}
In type $A_2$ with common weight $a$, take $x=rs$
and $z=rsr$. Then $f(x)=a$ and $f(z)=3a$.
Writing $\xi=v^a-v^{-a}$ gives
\[
   T_{x^{-1}}T_x=1+\xi T_s+\xi T_{rsr},
   \qquad
   T_x T_z=T_s+\xi(T_{rs}+T_{sr})+\xi^2 T_{rsr}.
\]
Thus the second bound is sharp even for different
values. The square can have its top coefficient
on several indices if the prefix condition is dropped.
\end{example}

\begin{proof}[Proof of Theorem~\ref{th:RA} for positive weights]
We proceed down the entire finite list of values of $f$
as in \cite[Theorem~5.32]{SeriesII}. Here
Theorem~\ref{th:threesquare} supplies both estimates
used in that induction. We specify the details of this
substitution, since there is no fixed highest face
in this application.

For a value $N>0$, the canonical span of $\{f>N\}$
is already a two-sided ideal by induction. In the
quotient, both changes between the surviving standard
and canonical bases are unitriangular with strictly
negative lower degrees. The images of the removed
standard elements have strictly negative degree,
by solving for them from the removed canonical elements.
For surviving inputs~\eqref{eq:threesquare} bounds the
standard products before taking the quotient by $N$,
strictly if one input has value less than $N$.
Consequently at degree $N$ both bases give the
restriction of the original standard table to surviving
triples. Cyclic symmetry forces all three values to
be $N$. The product at this degree is associative.

For $y=p\cdot w$ as in~\eqref{eq:threesqtop},
left multiplication at degree $N$ sends $wq$ to $yq$
when the output survives, and kills the other inputs.
The output always survives if $wq$ does. Indeed
$t_{y^{-1}}t_y=t_w$ by~\eqref{eq:threesqtop},
and $t_w t_{wq}=t_{wq}$. Hence the product cannot
vanish. This gives the whole level by taking a shortest
prefix of value $N$ in each element. In particular the
canonical degree at that element is $N$.

For clarity, write dots for images in the quotient.
As in the proof of \cite[(5.34)]{SeriesII}, use the
parabolic ideal of Section~\ref{sub:parind} to write
$C_y=E_p C_w$, $C_{wq}=C_w F_q$. Since
$C_w^2=H_P C_w$ with $H_P$ bar invariant and monic of
degree $N$, we get
\[
 \dot C_y\dot C_{wq}
   =H_P\dot E_p\dot C_w\dot F_q=H_P\dot C_{yq}
                  \qquad(f(wq)=N).
\]
Indeed division by $H_P$ leaves Laurent polynomials
of nonpositive degree by the quotient bound. They are
bar invariant and hence integral constants read off from
the degree-$N$ product. More generally, for $r\in W^P$
with $f(rw)=f(wq)=N$, the same division gives
\[
 \dot C_{rw}\dot C_{wq}
   =H_P\sum_{f(z)=N} \big([t_z]\, t_{rw}t_{wq}\big)\dot C_z .
\]
Indeed $C_{rw}$ belongs to the same parabolic left
ideal as $C_y$, so the division and the degree bound
apply without the minimality of the prefix.
The surviving $wq$ form one
right cell. The step from $w$ follows by length and
the return follows from $[t_w]t_{wq}t_{(wq)^{-1}}=1$
by cyclicity. Left multiplication by $\dot E_p$ now
identifies this based right ideal with the row
\[
              \{y\cdot q:f(yq)=N\}.
\]
Conversely an extension $yq$ of value $N$ has $f(wq)=N$
by the factor bound. Thus each displayed row is right
lower in the quotient and is a single right cell. In
particular two intersecting rows coincide and have the
same unique shortest prefix. Inversion gives the left
statement. Thus the level is two-sided lower
there, proving the ideal assertion for the next step.
The trace and tensor product arguments following
\cite[(5.34)]{SeriesII} give $\ba\le\Delta$, the unique
distinguished element $p w p^{-1}$ of sign one in the
displayed row, and {\rm(H2)--(H4)}. At zero only
the identity survives, with scalar actions. Since
$f$ is weakly increasing on adding a letter in a
reduced word, each row is connected by the stated
steps. Conversely such steps preserve the cell
by {\rm(H1)}.

For clarity, P1 and P4 are the trace and order
bounds. The selectors and the orthonormal trace
give P2, P3, P5, P6 and P13. Cyclic symmetry gives
P7, the support and comparison statements give
P8--P11, and the distinguished involution connects
any index to its inverse on the two-sided level,
giving P14. Formula~\eqref{eq:smallf} restricts to
every standard parabolic by the word property,
giving P12 since~\eqref{eq:smallpar} is inherited.
The commutation is P15.
\end{proof}

\subsection{A diagram test at a specified weight}\label{sub:smallzero}

Allow any finite-rank system again. Fix a union $I$ of
simple classes and write $S_+=S\setminus I$. For a
spherical $P$ put
\[
 d_{P,I}=w_P w_{P\cap I},\qquad
 f_I(x)=\max\{L(w_P):P\text{ spherical},\
                         d_{P,I}\text{ a factor of }x\}.
\]
We first use a nonnegative ordered $L$ with zero set
exactly $I$. In particular $f_\varnothing=f$.
Consider the following three requirements.
\begin{equation}\label{eq:smallI}
 \begin{gathered}
 S_+\text{ satisfies \eqref{eq:smallpar}},\\
 m_{is}\in\{2,4,6,\infty\}\quad(i\in I,\ s\in S_+),\\
 \text{there is no }i\in I,\ s,r\in S_+
 \text{ with }m_{is}=4,\ m_{sr}=3,\ m_{ir}=2 .
 \end{gathered}
\end{equation}

\begin{theorem}[Characterization by standard squares]\label{th:sqdiag}
The following are equivalent.
\begin{enumerate}
\item The diagram satisfies~\eqref{eq:smallI}.
\item The positive system of Section~\ref{sub:zero}
satisfies~\eqref{eq:smallpar}.
\item $g_L(x)=f_I(x)$ for every $x\in W$.
\end{enumerate}
When these conditions hold, {\rm(H1)--(H4)} hold,
$\ba_L=g_L=f_I$ and each right cell consists of all
extensions of its unique shortest member at constant
value. Equivalently the right cells are the components
under simple right steps at constant value.
The stronger identity $g_L=f$ on $W$ holds precisely
when~\eqref{eq:smallI} holds and every finite exponent
between $I$ and $S_+$ is two.
\end{theorem}

\begin{proof}
First we record the obstruction at positive weights.
If~\eqref{eq:smallpar} fails, there is a standard
parabolic of type $A_3$ or $I_2(m)$, $4\le m<\infty$.
Let $w$ be its longest element, choose a simple letter
$s$ of least weight in it and set $x=ws$. Then
\begin{equation}\label{eq:sqmiss}
           g_L(x)=L(w)-2L(s)>f(x).
\end{equation}
Indeed, of the letters of this parabolic only
$s'=wsw$ is missing from $\mathcal R(x^{-1})$.
It occurs in $x$, since the length of $x$ exceeds
every proper parabolic length in this diagram.
Starting at $x^{-1}$, fold up to its first occurrence,
cross there to $w$ and fold the rest. At least one
crossing is necessary, proving equality. In type $A_3$
with weight $a$ the two sides of the strict inequality
are $4a$ and at most $3a$. In the dihedral case
$f(x)$ is the larger simple weight, and $L(w)$ is at
least twice the sum of the two weights. The word
property ensures that the comparison with $f$ is
unchanged in the ambient group. Thus at positive
weights the identity in (3) already characterizes
\eqref{eq:smallpar} by Theorem~\ref{th:threesquare}.
This argument applies to systems of arbitrary rank
by restriction to finite sets of letters.

Use $\nu_I,\widetilde W,G,J_P$ of
Section~\ref{sub:zero}. Our $\nu_I$ is the map denoted
by $\pi_I$ in \cite[Theorem~5.14]{SeriesII}. We have
\begin{equation}\label{eq:squarelift}
 f_I(x)\ \le\ \widetilde f(\nu_I(x))\
       \le\ \widetilde g_L(\nu_I(x))=g_L(x)
\end{equation}
where the tildes use the positive system. Indeed a
factor $d_{P,I}$ projects, up to $G$-conjugation,
to the longest element on $J_P$ and the positive
lengths add. The last equality follows from
\eqref{eq:zero} for standard elements, since the
two outer group elements act by conjugation.
As $\nu_I$ is onto, (3) implies (2). The original
positive letters are among the new ones. A pair
$i,s$ of finite exponent greater than two gives
$s,isi$ of exponent $m_{is}/2$. In the prohibited
triple in~\eqref{eq:smallI}, these two letters commute
and both have exponent three with $r$. This proves
(2) implies (1).

Suppose now that (1) holds. Every spherical subset
of $\widetilde S$ lies in a $G$-conjugate of some
$J_P$, by the double coset argument in the proof
of \cite[Theorem~5.14]{SeriesII}. Only the last step of
that argument, passing from containment to equality,
used maximality. We claim that each $J_P$ satisfies
\eqref{eq:smallpar} and that \emph{every} subset
of $J_P$ is $G$-conjugate to some $J_Q$, $Q\subseteq P$.

It suffices to look at one irreducible component
of $P$. Components in $I$ make no contribution and
ones in $S_+$ are immediate. By the classification
of finite systems \cite[Ch.~2]{Humphreys} a mixed
component must be dihedral of exponent four or six,
of type $B_n$ with $n\ge3$ or of type $F_4$.
In the dihedral case $J_P$ has two letters, interchanged
by the zero letter, of exponent two or three. The
last line of~\eqref{eq:smallI} rules out $F_4$ in
either orientation and $B_n$ with just the exceptional
end in $I$. In the remaining $B_n$ case the subgroup
on the zero letters permutes the $n$ coordinates
and $J_P$ consists of the individual sign changes,
by the signed permutation model of
\cite[\S8.1]{BjBr}. Any $k$ of these are conjugate
under this subgroup to the set arising from the
first $k$ nodes starting at the exceptional end.
This proves the claim and (2).

The deletion argument of \cite[Theorem~5.16]{SeriesII}
now applies to each attaining longest factor in $\nu_I(x)$.
Indeed, for a factor $g w_{J_Q}g^{-1}$ with preceding
part $u\in\widetilde W$, write $x=(u g)d_{Q,I}q$.
The lengths in the positive system add, so deletion
cannot remove a letter outside $I$. The surviving
subword of $d_{Q,I}$ has weight $L(w_Q)$, hence
belongs to $w_Q W_{Q\cap I}$. Minimality in this coset
forces the entire $d_{Q,I}$ to survive. This proves equality
on the left of~\eqref{eq:squarelift}. The positive
case gives equality throughout, and the cell and
degree assertions in the positive system pass to
the union by \cite[Proposition~3.4]{SeriesII}. The prefix
description there persists since a finite set of
prefixes and a path witnessing equivalence lie in
a single finite-rank parabolic. By~\eqref{eq:zero}
we obtain {\rm(H1)--(H4)} and $\ba_L=f_I$.

To prove the ambient prefix assertion, let
$\widetilde D$ be a positive right cell of shortest
member $h$ and let $a$ be shortest in $hG$. If its
value is zero take $a=1$. Otherwise an attaining
factor $d_{P,I}$ in $a$ ends the word. In fact the
prefix through it already projects to a prefix of
$h$ of the same value, which must be $h$. Hence
the remaining letters have weight zero, and $a$
has no right descent in $I$.

For $z\in\widetilde D G$ the product $a(a^{-1}z)$
adds positive lengths. Upon deletion no positive
letter can be lost. The surviving part of $a$ still ends in
$d_{P,I}$ by the same argument in the coset
$w_P W_{P\cap I}$. It projects to a prefix of $\nu_I(z)$
of the value and length of $h$, hence to $h$.
Shortestness in $hG$ now precludes deletion from $a$,
so $a$ is a prefix of $z$. Conversely every extension
at this value projects to an extension of $h$ at that
value. At value zero the row is $G$. Monotonicity
and {\rm(H1)} give precisely the stated simple steps.

Finally, $f\le f_I$ since $d_{P,I}$ is a prefix
of $w_P$. If all finite mixed exponents equal two
one has $d_{P,I}=w_{P\setminus I}$, so $f_I=f$.
If $m_{is}=2k\ge4$ is finite with $i\in I$ and
$s\in S_+$, take $x=w_{\{i,s\}}i$. This proper
alternating word has $f(x)=L(s)$ but
$f_I(x)\ge k L(s)$. Together with
\eqref{eq:squarelift} this proves the last assertion.
\end{proof}

\begin{corollary}\label{cor:sqa}
At the equal weight one, provided P1 and P4 hold,
$\ba=g_L$ on $W$ if and only if~\eqref{eq:smallpar}
holds.
\end{corollary}
\begin{proof}
Sufficiency was proved above. In type $I_2(m)$
the alternating word in~\eqref{eq:sqmiss} is right
equivalent to its first letter. Each new letter
before reaching the longest word removes the preceding
right descent, so use~\eqref{eq:covercoef}.
In type $A_3$ with path $r,s,t$ use
$x=rsrts$, obtained by deleting the final $r$ of
$w=rsrtsr$. Appending $t$ and then $s$ to $rsr$
removes the right descents $s$ and $r$, respectively.
Indeed the three permutations in one-line notation are
$3214,3241,3421$, with right descent sets
$\{r,s\},\{r,t\},\{s,t\}$. By~\eqref{eq:covercoef},
$x\sim_R rsr$. All these comparisons hold in
the ambient system. By P4 and P1 the value at $x$
is bounded by the length of the indicated parabolic
longest prefix, strictly less than~\eqref{eq:sqmiss}.
\end{proof}

\begin{example}\label{ex:smallB}
In $B_n$ with only the exceptional end of positive
weight $b$, the value of a signed permutation is
$b$ times its number of negative entries. Indeed,
the projection $\nu_I$ records their absolute
values and the
positive system is $A_1^n$. At the other axis for
$n\ge3$ the first three nodes already give the
prohibited triple in~\eqref{eq:smallI}. The degree
of a standard square need no longer give the
value there. The two lifts of the neighbour of the
exceptional end and the next node give the $A_3$
word of Corollary~\ref{cor:sqa} in the positive
system.
\end{example}

\subsection{Generation on a coordinate subspace}\label{sub:smalljoin}

\begin{proof}[Completion of the proof of Theorem~\ref{th:RA}]
Under~\eqref{eq:smallpar} the diagram test holds on
every face, with all finite mixed exponents equal to
two. Thus Theorem~\ref{th:sqdiag} gives the remaining
degree and prefix assertions. \cite[Corollary~5.6]{SeriesIII}
gives constancy and refinement for the stated arrangement.
The argument works also if some classes are required to
have the same weight, with each block varying independently.
Restrict the arrangement to this subspace, omitting forms
that vanish identically there. In fact each relative facet
is contained in one original facet, and a relative
incidence gives an original incidence.

Reduce to nonnegative $X$. On the right it remains to
generate the equal-value steps of Theorem~\ref{th:sqdiag}.
Suppose $x=x_0\cdot s$ and $f_X(x)=f_X(x_0)$.
Use induction on $\ell(x)$. The case $X(s)=0$
is a translation. A zero-weight right descent $t$
of $x$ commutes with $s$ if $X(s)>0$, since their
exponent is finite and cannot be three. Then
$x_0t$ is shorter than $x_0$, and $x t=(x_0t)\cdot s$
gives a shorter equal-value step between the two
translated elements.

Otherwise every letter of $K=\mathcal R(x)$ has
positive weight at $X$. If any incident positive
chamber joins $x$ to a proper prefix $p$, then
$p$ and $x_0$ are in the same right $X$-cell. By
Theorem~\ref{th:sqdiag} both can be shortened to
the shortest member of this cell by equal-value
steps between shorter words. Thus the assertion
follows by induction.

If no such chamber exists, $x$ is a shortest member
at every incident positive chamber, by the prefix
description. Hence $f_Y(x)=Y(w_K)$ in every such
chamber by Theorem~\ref{th:threesquare}. Use
lexicographic lifts after $X$, so $f_X(x)=X(w_K)$.
Take an attaining factor $w_P$ of $x_0$ at $X$.
There is a lift with $Y(w_P)\ge Y(w_K)$. Indeed
on blocks of weight zero the difference has
nonnegative coefficients since $K$ has only
positive weights. On the other blocks the perturbation
is unrestricted and can be made positive on any
specified nonzero form. Break all remaining ties
generically. Then $f_Y(x_0)=f_Y(x)$, a contradiction.
Inversion and the join of the two relations give
the other sides. \cite[Corollary~6.4]{SeriesIV} gives B for
the original system.
\end{proof}

For a fixed union $I$ of classes, chambers in the
coordinate subspace $L(I)=0$ now mean chambers
relative to this subspace. At a point of it the
translations still use \emph{all} the letters then
of weight zero, including $I$.

\begin{theorem}\leavevmode\label{th:relativeI}
If~\eqref{eq:smallI} holds, constancy, refinement,
generation and the integral filtrations hold throughout
the subspace $L(I)=0$, including all further zero
coordinates. For a nonnegative weight there,
\begin{equation}\label{eq:relativeI}
                \ba_L(x)=g_L(x)=f_I(x)
\end{equation}
with the original $I$ in the last formula. One may
use the spherical longest comparisons on the subspace,
completed by the remaining coordinates and sign images.
\end{theorem}

\begin{proof}
Condition~\eqref{eq:smallI} persists when more classes
are set to zero. In fact among the old positive letters
a finite exponent between different classes can only
be two. Thus Theorem~\ref{th:sqdiag} gives the
integral hypothesis on every zero set in question.

Work in $\widetilde W$ for the \emph{original} $I$.
For the crossed product with only a subset of the zero
classes removed, see also \cite[(2.12) and the following
paragraph]{ZAffine} in the dagger convention.
Projection of standard products as in
\eqref{eq:squarelift} still works when further letters
have weight zero. The same is true for canonical
products. Indeed the projected canonical elements
times the group component are bar invariant and
congruent to the standard elements modulo strictly
negative coefficients, which gives uniqueness by
bar triangularity. Alternatively, the crossed
product on standard elements for $I$ can first be
formed with independent remaining parameters and
then specialized. It intertwines bar since it does
so on the original generators. The action by $G$
permutes the canonical basis of the system on
$\widetilde S$. Consequently the description of
cells by~\eqref{eq:zero} still applies. Theorem~\ref{th:RA}
on finite-rank parabolics and \cite[Proposition~3.4]{SeriesII}
give the longest factor formula and the square identity
in this system. The factor correspondence with the
$d_{P,I}$ is independent of these weights, since
deletion there uses the count of letters outside $I$.
This proves~\eqref{eq:relativeI}. Only the stated
finite list of comparisons is needed, since every
spherical longest element of $\widetilde W$ is a $G$-conjugate
of $w_{J_P}$.

For generation take a right equivalence at the given
weight and project it by $\nu_I$. It is witnessed
in a finite-rank standard parabolic of $\widetilde W$.
Apply the preceding proof with the simple classes
there identified according to their labels in $S$.
Each incident relative chamber used there can be
realized by an incident chamber of the stated
arrangement for $W$. Extend the secondary
perturbation to unused classes and avoid the
remaining finitely many hyperplanes. Lift the
equivalences by~\eqref{eq:zero}. Translations by
a zero letter $gsg^{-1}$ in $\widetilde W$ are translations
by an element of the full zero group in $W$,
and the group components are reached by $G$.
This proves generation. The finite tests in $\widetilde W$
and~\eqref{eq:zero} give constancy as well.
Refinement and the filtrations follow from
\cite[Theorem~4.3]{SeriesIII} and
\cite[Theorems~3.3 and~5.1]{SeriesIV}, using a lexicographic lift
into the specified incident chamber and the finite
list in~\eqref{eq:relativeI}. The other sides and
signs follow as before.
\end{proof}

\begin{example}\label{ex:relvabs}
Take $m_{rs}=3$, $m_{si}=6$, $m_{ri}=\infty$.
On $L(i)=0$ the last line of~\eqref{eq:smallI}
is vacuous. Thus Theorem~\ref{th:relativeI} applies
throughout that line. At $L(i)=0<L(r)=L(s)$ the
one-sided generation assertion using chambers
of the full parameter space fails by
\cite[Theorem~3.1]{SeriesIX}. This distinguishes the two
incidence questions even when the relative
arrangement has only one positive chamber.
\end{example}

\begin{example}\label{ex:smallthree}
Let $r,s,t$ have all exponents three. Add $u$ commuting
with $r,s$ and $v$ commuting with $s,t$, taking all
remaining exponents infinite. In particular $u$ does
not commute with $t$, and $v$ does not commute with
$r$. In a graph product presentation the three
letters $r,s,t$ must occur in the same vertex. Both
$u,v$ must then belong to it as well. This example
cannot be reduced by splitting the diagram as a
graph product. It has a commuting pair with a common
finite neighbour.
\[
(m_{ij})_{i,j\in(r,s,t,u,v)}=
\begin{pmatrix}
 1&3&3&2&\infty\\
 3&1&3&2&2\\
 3&3&1&\infty&2\\
 2&2&\infty&1&\infty\\
 \infty&2&2&\infty&1
\end{pmatrix}.
\]
Here $a=L(s)$, $b=L(u)$ and $c=L(v)$ are nonnegative.
The three maximal spherical subsets are $P=\{r,s,u\}$,
$Q=\{s,t,v\}$ and $\{r,t\}$. Their longest elements
have weights $3a+b,3a+c,3a$, respectively. The element
$w=w_P s w_Q$ has reduced prefix $w_P$ and reduced
suffix $w_Q$. Indeed $w_Ps$ has no right descent
in $Q$, and the other side is symmetric. Thus
\[
 f(w)=3a+\max(b,c),\qquad
 w_P\sim_R w\ \Longleftrightarrow\ b\ge c,\qquad
 w_Q\sim_L w\ \Longleftrightarrow\ c\ge b .
\]
The equivalences use equal-value steps and the
constancy of the value on a cell. They include
$a=0$.
\end{example}

\subsection{The right-angled case}\label{sub:antichain}

In the right-angled case all spherical subsets are
cliques, including the empty set. For a nonnegative
weight $X$ write $X(A)=\sum_{s\in A}X(s)$. We obtain
\begin{equation}\label{eq:width}
           \ba_X(w)=\max\{X(A):w_A\text{ is a factor of }w\}.
\end{equation}
At positive integral weights this is the right-angled
formula of \cite[Appendix~B]{XieComplete}.
Recall the heap of a reduced word in a right-angled system
\cite{Heaps,ChaoMacauley}. Order its occurrences by the
transitive closure of the earlier-later pairs whose letters
are equal or do not commute. The linear extensions are
precisely the reduced expressions, by the word property.
An antichain gives a clique and can be made consecutive in a
linear extension by placing all its strict predecessors first.
Conversely a clique factor gives an antichain. Thus
\eqref{eq:width} is a maximum over the weights of
antichains. A clique occurring in this way will also be
called a support of the word.

\begin{example}\label{ex:zeroRA}
Let $s,t$ commute and let $r$ commute with neither. Take
$X(s)=X(r)=1$, $X(t)=0$. For $w_0=sr t$ and $w=sr t s$,
the set $\{s\}$ is a maximum support in $w_0$.
The larger support $\{s,t\}$ is realized in $w$ by
$t$ and the \emph{last} occurrence of $s$. The right translation by $t$ reduces the step to
$sr\longrightarrow srs$. Those two words have the same
value at all positive weights. Here the zero descent gives the
shortening in the proof of Theorem~\ref{th:RA}.
\end{example}

\subsection{Which clique comparisons are necessary?}\label{sub:essentialRA}

A clique $A$ is still a set of pairwise commuting letters.
Write $L(A)=\sum_{s\in A}L(s)$ and let $w_A$ be their
product. For paths and connectivity we use the complementary
graph, with edges $m_{st}=\infty$. Its connected components
are the irreducible factors of $W$.

\begin{lemma}\label{lem:tie}
Let $A,B$ be nonempty disjoint cliques in a connected component.
There is a reduced word beginning with $w_A$ and ending with
$w_B$, and a strictly positive real weight at which the only
supports of maximum-weight antichains in this word are $A,B$,
of equal weight.
\end{lemma}

\begin{proof}
Call the vertices of $A\cup B$ terminals. On the terminals
form a connected graph by joining two if they are joined by
a path with no internal terminal. Start with an edge joining
opposite sides. A simple path realizing it is a reduced word
whose occurrence order is a chain. Give the two endpoints
weight one and all other letters smaller positive weights.
Add terminals successively along edges from the set already
reached. Only reached terminals and nonterminals are used in
the current word.

Write $P,Q$ for the cliques reached on the two sides and
write the current reduced word as
\[
                         w_P\,U\,w_Q .
\]
Suppose its maximum supports are exactly $P,Q$, of weight
$M$. We give the step adding $a$ to $P$. The other step
follows by reversing the word. Take a simple path
\[
                         a,u_1,\ldots,u_k,v
\]
to a reached terminal $v$, with nonterminal interior. Put
$H=u_1\cdots u_k$. Insert $aH$ immediately after $w_P$.
If $v\in P$, append one further copy of $v$ immediately
after $H$, so the new word before any adjustment is
\begin{equation}\label{eq:insert}
 \begin{cases}
    w_P\,aH v\,U\,w_Q,&v\in P,\\
    w_P\,aH\,U\,w_Q,&v\in Q .
 \end{cases}
\end{equation}
In the first line $k>0$ since $a$ commutes with $P$.

We detail the reducedness issue. A right-angled word is
reduced exactly when no two occurrences of the same label
are separated only by commuting letters. Each inserted
$u_i$ is separated from a later old copy by its successor
on the path, except possibly $u_k$ in the second line.
The extra $v$ in the first line is separated from the initial
$v$ by $u_k$ and from any later $v$ by reducedness of the
old word. In the exceptional case, if a later old $u_k$ can
be commuted back to the inserted $u_k$, simply omit the
inserted copy. The old copy then serves as the end of the
path. No $u_{k-1}$ can intervene before this old copy,
since it does not commute with $u_k$. Thus the resulting word
is reduced and the path to the first $v$ in the second line
is still a chain. This also covers $k=1$. For $k=0$ there
are no internal letters.

Remove the new letter $a$ and the inserted nonterminals
from an antichain of the new word. In the first line map
the extra $v$, if selected, to the initial $v$. The result
is an antichain of the old word. Indeed the old comparisons
persist, and every old successor of the initial $v$ is
also above its extra copy, since the rest of $P$ commutes
with $v$ and the old suffix follows the insertion. Both
copies cannot be selected. In addition, $a$ and each
inserted nonterminal are below a member of every old
antichain of support $Q$. For $v\in Q$ this follows from
the chain to the first $v$. For $v\in P$ such an antichain
must contain a successor of the initial $v$, or adding that
$v$ would exceed $M$. The chain ends at the extra copy of
$v$, which precedes this successor.

Give $a$ weight $\epsilon>0$ and increase the weight of one
letter of $Q$ by $\epsilon$. Choose $\epsilon$ less than
one fourth of the gap from $M$ to the largest smaller
antichain weight in the old word. If necessary decrease
the positive weights of the internal path labels so that
their total is less than $\epsilon/2$. This does not
affect $P,Q$ and can only decrease the old smaller weights.
An antichain mapping to an old smaller one has weight
strictly below $M+\epsilon$. One mapping to $Q$ cannot
use $a$ or any inserted path letter. One mapping to $P$
can reach $M+\epsilon$ only by using $a$, which is
comparable with all the inserted path letters. The new
prefix and the unchanged suffix attain $M+\epsilon$.
This proves the induction.
\end{proof}

\begin{theorem}[Essential hyperplanes in the right-angled case]\label{th:RAessential}
The essential arrangement consists of the coordinate
hyperplanes and all independent sign changes of
\begin{equation}\label{eq:cliques}
             L(A)=L(B),
\end{equation}
where $A,B$ are nonempty disjoint cliques in a common
irreducible factor. Every such hyperplane is necessary
already for the one-sided partitions.
\end{theorem}
\begin{proof}
In a single component all possible clique comparisons reduce
to these by cancelling common labels, or to coordinate tests
if one side becomes empty. Thus sufficiency follows from
Theorem~\ref{th:RA}. For different components use the product
of the factor partitions, since the Hecke algebra and its
canonical basis are tensor products and the cell preorders
are products. Incident chambers for the union of the factor
arrangements can be chosen independently.

For necessity take the word $w$ of Lemma~\ref{lem:tie}.
In a real neighbourhood of its weight only $A$ and $B$
can attain the maximum. The prefix comparison then gives
\[
          w_A\sim_R^L w\quad\Longleftrightarrow\quad
                           L(A)\ge L(B).
\]
If a finite arrangement omitted the hyperplane, choose a
point in this relatively open part of it avoiding all
hyperplanes of the arrangement. The right equivalence would
change within a chamber. Inversion and sign change give
the other assertions.
\end{proof}

\begin{example}\label{ex:bridge}
Let the noncommuting pairs be the edges of the path
$a,b,u,c,d$ in that order. Take $A=\{a,d\}$, $B=\{b,c\}$
and use the word $adbucb$. The initial $b$ excludes $a$
from an antichain. With weights $L(a)=3$, $L(d)=1$,
$L(b)=1$, $L(c)=3$ and $L(u)=1$, the only maximum supports
are $A$ and $B$. In particular the wall $L(a)+L(d)=L(b)+L(c)$
is necessary although the graph induced by the four terminal
letters is disconnected.
\end{example}

\section{Arrangements and paths for visual amalgams}\label{sec:visualapps}

Recall the collection $\mathcal M$ of maximal 2-spherical
subsets in \cite[\S~4.5]{SeriesV}. We now apply
\cite[Theorem~4.8]{SeriesV} to arrangements and to the
equivalences generated by incident chambers.
 
\begin{corollary}\label{cor:varr}
Suppose (H1)--(H4) hold at the restrictions of every
nonnegative ambient integral weight to the members of
$\mathcal M$. Then A{\rm(a)} holds for $W$, with
refinement and the filtrations of \cite[Theorem~6.3]{SeriesIV}
on all three sides. An arrangement can be constructed
in the ambient parameter space as follows.
\begin{enumerate}
\item Take the union of the arrangements of
\cite[Corollary~5.7]{SeriesIII} for $W_D$, $D\in\mathcal M$,
identifying coordinates conjugate in $W$.
\item On each resulting positive chamber take the union
of the value forms of those groups, including zero.
Add the pairwise comparisons of forms in this union
and their sign images, omitting zero differences.
\end{enumerate}
For a conclusion restricted to strictly positive
weights the hypotheses there suffice.

In particular these conclusions hold if every irreducible
component of every member of $\mathcal M$ is finite,
affine, two-dimensional, or has only one class
of simple reflections. They apply to every system of
type {\rm(FC)}.
\end{corollary}
\begin{proof}
By \cite[Theorem~4.8]{SeriesV} the integral hypothesis
holds on every zero set of $W$. Section~\ref{sub:prior}
therefore supplies A{\rm(a)}, refinement and the
filtrations, independently of generation. For the construction,
perform the finite character computations after identifying
coordinates on the ambient lattice. Equivalently one
can restrict the full comparisons, since collecting
monomials only shrinks the image of a support. The
proof of \cite[Corollary~5.7]{SeriesIII} works on this subspace,
where every finite system of realized sign tests has
an integral realization. On an open chamber of the
resulting refinement,~\cite[(4.13)]{SeriesV} is then linear
at every $w$, since a fixed member of the list attains
the maximum. The cone argument of Section~\ref{sub:prior} gives
the assertion, applied on positive facets for the positive
version and on every facet for the full version. This
uses the same ambient integral realization for all the
parabolics. No hypothesis is imposed at other weights
of a factor in which an ambient class splits.
Alternatively~\cite[(4.14)]{SeriesV} allows the sum of the
parabolic bounds in~\cite[(5.3)]{SeriesIII} with just one
copy of zero.

For the specified diagrams use the inputs of
Sections~\ref{sub:properties} and~\ref{sub:affinput}, and \cite[Theorem~4.1]{SeriesVI}.
For a one-class component use equal-parameter
positivity and boundedness as in Section~\ref{sub:properties}.
At zero the group algebra has one cell. Use direct products for the components.
\end{proof}

\begin{example}\label{ex:vchain}
Let $s_1,\ldots,s_n$ be the usual simple reflections
of $A_n$, of weight $a>0$. Add $t$ of weight $b>0$
commuting with $s_2,\ldots,s_n$ and having infinite
exponent with $s_1$. The maximal 2-spherical groups
are $W(A_n)$ and $\langle t\rangle\times W(A_{n-1})$.
The list of values is exactly the union of the
type $A_n$ list and $b$ plus the type $A_{n-1}$ list.
This works on \emph{every} ray. For $n=3$ the lists
in units of $a$ are
\[
      \{0,1,2,3,6\},\qquad
          b/a+\{0,1,3\}.
\]
Indeed the type $A$ values come from
$\sum_i(i-1)\lambda_i$ for the partitions of four
and three \cite[\S\S20,22]{LusztigBook}. All cells can be read by the two
parabolic computations in~\cite[(4.2)]{SeriesV}.
\end{example}

\subsection{Finite factors and paths in cells}\label{sub:vconnect}

Following \cite[\S\S2.6--2.7]{Guilhot}, write {\rm(C1)} for the identity $\ba_L=m_L$ and {\rm(C2)} for connectedness of left cells by simple left steps. We use these assertions
also at nonnegative ordered weights. In {\rm(C1)} we use
the intrinsic values on finite standard parabolics.

\begin{corollary}\label{cor:vconnected}
Under the value and cell hypotheses of
\cite[Theorem~4.8]{SeriesV}, each of {\rm(C1)} and {\rm(C2)}
holds in $W$ if and only if it holds in all $W_D$,
$D\in\mathcal M$. More generally fix nonnegative
integers $b,j$. Consider the property that each pair
in one right cell can be joined inside that cell by
simple right steps and at most $j$ extra steps, each
of right word distance at most $b$. This too holds
if and only if it holds in those parabolics.

In type {\rm(FC)}, {\rm(C1)} always holds under the
finite-type inputs. In particular the two-sided cell
of $w$ is the minimum of the cells of its spherical
factors. At equal positive weights {\rm(C2)} holds
there as well, using the finite connectedness results.
\end{corollary}
\begin{proof}
For {\rm(C1)} apply the finite-factor formula inside
an attaining factor in~\cite[(4.13)]{SeriesV}. In the other
direction, all factors of an element of $W_D$ belong
to $W_D$ by the word property. A spherical factor
may be taken in the finite parabolic on its support
by restriction. This also proves the assertion on
the minimum, with the order convention of
Section~\ref{sub:weight}. Compare the greatest lower
bound in \cite[Conjecture~4.3]{ShiCounter}. A
2-spherical group need not be spherical, so this
argument does not assert {\rm(C1)} for an arbitrary
2-spherical group.

Use right cells for the path assertion. Projection by
$\pi_D$ takes a right cell into a right cell and a simple
right step to a simple right step or a repetition. Thus
it cannot increase $d(x,y)=\ell(x^{-1}y)$, giving
necessity. For sufficiency use induction at a split.
Delete the two suffixes as in the proof of
\cite[Theorem~4.8]{SeriesV}. Only one pair $h,h'$ in one
smaller parabolic remains. Lift its path by $p$,
which preserves right equivalence and distance.
This uses the allowance of $j$ steps just once.
Setting $j=0$ proves the assertion about {\rm(C2)}
by inversion. In equal-parameter finite type use
\cite[Example~7.3]{GeckHalls} and the finite Weyl
group result of \cite{TangConn}. For $I_2(m)$ the
nontrivial nonsingleton cells are the alternating strings
with a fixed last letter, so are connected. Take products.
\end{proof}

\subsection{A normal form for joins over a common parabolic}\label{sub:vjoin}

In~\eqref{eq:visual} let $\mathcal Y$ be a nonempty
finite list of weights at which we have
\cite[Theorem~4.1]{SeriesV}. Use absolute values for
signed weights. Take $T\subseteq S$ saturated under
conjugacy of simple reflections, that is, a union
of simple classes. Write $E=E(\mathcal Y,T)$ for the
join of the right cell relations at these weights
and the steps $w\leftrightarrow w s$, $s\in T$.
Let $E_D$ be the analogous join in $W_D$ with the
restricted list and $T\cap D$, for $D=A,B,I$.
The list can include several weights on a single
facet. Even a generic ambient weight may impose
equalities among different classes in a parabolic.

By Section~\ref{sub:parind} and the last observation
in Section~\ref{sub:visualpre}, the prefix projection
$\pi_D$ takes $E$ into $E_D$. Conversely $E_D$ lifts
to each coset $pW_D$ by $h\mapsto p h$, $p\in W^D$,
as in \cite[\S~4.1]{SeriesV}. Thus the restriction
of $E$ to $W_D$ is precisely $E_D$. These statements
hold for other standard parabolics as well.

For a block $i>0$ write $p=p_i$, $D=D_i$ and let
$R$ be the $E_D$-class of $k_i$. Say that the block
is \emph{retained} for $E$ if
\begin{equation}\label{eq:vretained}
             f_Y(p\pi_I(h))<\ba_{D,Y}(h)
          \qquad (h\in R,\ Y\in\mathcal Y).
\end{equation}
This depends on the element $p$ and on the class,
and implies $R\cap W_I=\varnothing$ by~\cite[(4.3)]{SeriesV}.
The initial $I$-term will be used only when no such
block exists.

\begin{theorem}[Joins in a visual amalgam]\label{th:vjoin}
The following data classify the $E$-classes.
\begin{enumerate}
\item If some block is retained, take the \emph{last}
such block and record $(p_i,D_i,[k_i]_{E_{D_i}})$.
\item Otherwise record $(1,I,[\pi_I(w)]_{E_I})$.
\end{enumerate}
In the first case the least syllable count of an
element of the class is $i$, and in the second case
it is zero. The corresponding statements on the left
use inversion.
\end{theorem}
\begin{proof}
First fix a retained triple $(p,D,R)$. The set
\begin{equation}\label{eq:vcone}
             \{p h q:h\in R,\ q^{-1}\in W^D\}
\end{equation}
is an $E$-saturated set. Its words have the specified
block by~\eqref{eq:vblock}. For each $Y$ the first
attainment at that weight must be at this block or
later, by~\eqref{eq:vretained}. If at this block, a
right cell move keeps $p,D$ and the right $Y$-cell
of $h$ there. If later, the whole prefix up to that
later block is fixed. Going back one block at a
time, the rule $k_j=x_j\pi_I(k_{j+1})$ and the two
comparison maps in \cite[\S~4.1]{SeriesV} preserve
the right $Y$-cell at each earlier block, in particular
membership of $h$ in $R$. At a translated word
$p h q s$, $s\in T$, apply $\pi_D$ to $h q s$.
The result still belongs to $R$ by conjugacy
saturation. Since it is outside $W_I$, factoring
off this prefix again gives a word in~\eqref{eq:vcone}.
This proves the assertion.

Thus the list of retained triples, ordered by the
syllable count of $p$, is invariant. The $E_I$-class
of $\pi_I(w)$ is invariant as well. Conversely, if
the last block $k$ is not retained, write $w=p k$,
$k\in W_D\setminus W_I$. There exist $h\,E_D\,k$
and $Y$ for which
\[
                f_Y(p\pi_I(h))\ge\ba_{D,Y}(h).
\]
Lift the change to $p h$. Formula~\cite[(4.3)]{SeriesV}
and the prefix comparison give
\[
               p k\ E\ p h\ \sim_R^Y\ p\pi_I(h)
                                      \ E\ p\pi_I(k).
\]
The last step uses projection from $D$ to $I$ followed
by lifting. The new word has one fewer syllable.
Repeat until the last block is retained or the word
lies in $W_I$. In the first case one reaches a word
$p h$ with precisely the recorded $p$ and $h$ in the
recorded class. In the second case one reaches the
indicated $I$-class. Within either set the remaining
changes lift from the parabolic. This proves the rule,
and the invariant sets~\eqref{eq:vcone} give the
assertion about the least count.
\end{proof}

\begin{corollary}\label{cor:vinclusion}
Let $F=E(\mathcal X,U)$ be another such right join.
Then $F\subseteq E$ if and only if $F_D\subseteq E_D$
for $D=A,B$ and every possible last block of a word
which is retained for $E$ is retained for $F$.
\end{corollary}
\begin{proof}
Necessity for the factor tests follows by projection.
If a last block is retained only for $E$, the reduction
$p k\ F\ p\pi_I(k)$ shortens the least count for $E$,
a contradiction. Conversely the factor inclusions
give the one on $I$ by projection. The proof of
Theorem~\ref{th:vjoin} expresses every equivalence
for $F$ by lifted parabolic moves and shortenings
$p k\leftrightarrow p\pi_I(k)$ at nonretained last
blocks. Each is available for $E$.
\end{proof}

We give the resulting generation test. Suppose a
finite arrangement gives A{\rm(a)} and refinement,
as in Corollary~\ref{cor:varr}. Take $X$ on a facet,
$T$ its zero set and one $Y$ for each incident chamber,
using a common refinement fixing all value comparisons
if needed. Equivalent choices are the lexicographic
lifts $(X,Y)$. These lie in the same incident
chambers. The following test uses the two factors
only through their values and one-sided partitions.

\begin{corollary}\label{cor:vwall}
The right generation equality at $X$ holds exactly
when the following two conditions hold.
\begin{enumerate}
\item For $D=A,B$ the join $E_D$ is the right
$X$-partition in $W_D$, using the restricted incident list.
\item For $D=A,B$, $p\in W^D$ and
$k\in W_D\setminus W_I$ with
$f_X(p\pi_I(k))=\ba_{D,X}(k)$ there are an incident
$Y$ and $h\sim_R^{W_D,X}k$ such that
\begin{equation}\label{eq:vwall}
                 f_Y(p\pi_I(h))\ge\ba_{D,Y}(h).
\end{equation}
\end{enumerate}
The left test is the inverse one.
\end{corollary}
\begin{proof}
By refinement compare $F=E(\{X\},\varnothing)$
with $E$ in Corollary~\ref{cor:vinclusion}.
For $F$ the two terms of~\eqref{eq:vretained}
are constant in the factor right cell by
\cite[Lemma~4.3]{SeriesV}. If the left side is
strictly larger at $X$, choose $h=k$ and use the
lexicographic lift and specialization of the values.
Only equality remains, giving~\eqref{eq:vwall}.
\end{proof}

\begin{example}\label{ex:vterminal}
Use the diagram of \cite[Example~4.2]{SeriesV} with
$m_{sr}=3$, $m_{rt}=4$, $m_{st}=\infty$,
$A=\{s,r\}$ and $B=\{r,t\}$. Take $p=s$, $D=B$
and $k=t$ at the equal weight. The earlier value and
the last one both equal one. An incident order
with $L(s)=L(r)>L(t)$ allows the deletion of $t$
from $st$. For $k=rt$ the common prefix is $r$,
so the earlier word in the comparison is $sr$.
In the terminal test one must allow the entire
factor right cell of $k$. Section~\ref{sec:strict}
gives examples where even the full choice does
not permit a deletion.
\end{example}

\begin{proposition}\label{prop:vboth}
Use the same list and translations on both sides.
Take as vertices the two-sided joins in $W_A,W_B$
and identify the vertices containing any common
element of $W_I$. For a word $w$ let $\rho(w)$ be
the vertex containing the parabolic entry of the
data in Theorem~\ref{th:vjoin}. In the second case
use the vertex of the $I$-entry. Join
$\rho(w)$ to $\rho(w^{-1})$ for every $w$.
The two-sided join in $W$ is the inverse image by
$\rho$ of connectivity in this graph.
\end{proposition}
\begin{proof}
By the normal form, $w$ is right related to a
representative $p h$ of its data. For a retained
block,~\eqref{eq:vretained} and~\cite[(4.3)]{SeriesV}
give $p h\sim_L^Y h$ for every $Y$ by the suffix
comparison. An $I$-representative already has
$p=1$. Thus $w$ belongs to the two-sided join
class of its vertex. Inversion preserves each
two-sided cell at a single weight, so every
specified edge lies in one join class. Conversely
$\rho$ is unchanged by any right move, and the
vertex for the inverse is unchanged by any left
move. A path in the join therefore gives a path
in the graph.
\end{proof}

\section{Cells in graph products}\label{sec:free}

For positive integral weights and factors satisfying
P1--P15 with finite degree bounds, the free-product
maximum and the graph-product antichain formula appear
in \cite[round~16, free product closure, \S\S1, 5, and graph
product candidate proof, \S\S1, 4c, 6, 10]{TangNotes}. The latter
argument already uses the earliest maximum. Here we
deduce the formula from \cite[Theorem~4.8]{SeriesV}
and determine the entire right and left cells from
the attaining antichains, including when some syllable
values are zero.

We use the convention of Section~\ref{sub:graphpre}. In a
normal sequence give each occurrence $b\in W_i$ the weight
$\alpha(b)=\ba_{L_i}(b)$. For an antichain $A$ of occurrences
write $\alpha(A)=\sum_{b\in A}\alpha(b)$ and also use $A$
for their product. Put
\begin{equation}\label{eq:maxfree}
                f(w)=\max_{A}\alpha(A)
\end{equation}
over the antichains of the heap of $w$. At a nonnegative
weight the antichains attaining this maximum will be called
maxima. To order them, first discard all occurrences of
zero value and keep the induced partial order on the others,
including comparisons through discarded occurrences. A
maximum in this induced order will be called a positive
maximum. Its occurrences all have positive value.

\begin{lemma}\label{lem:extreme}
For $f(w)>0$ there are a first and a last positive maximum,
ordered by inclusion of their downward closures. The first is contained in every downward closed subset
of value $f(w)$, where the value of a subset is its
maximum antichain weight.
The last satisfies the dual assertion for upward closed
subsets.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:sign} to the positive occurrence
weights and all antichain comparisons in the induced
order. This preserves the set of maximizing antichains
and gives positive integral weights. Replace each point
of weight $j$ by $j$ incomparable copies with the same
comparisons to the other points. A largest antichain
takes either all or none of the copies of each point.
Its downward closure therefore represents exactly the
downward closure of the corresponding weighted maximum.
Apply Dilworth's lattice theorem in
Section~\ref{sub:graphpre}, and its dual. Taking the downward closures in the full
heap gives the same comparisons. A downward closed subset
of full value contains a positive maximum, so it contains
the first. Reverse the order for the last assertion.
\end{proof}

Write a normal sequence as $p A q$ at its first positive
maximum. Take $p$ to consist of precisely the strict
predecessors of $A$. The \emph{right data} are the element
$p$, the vertices of $A$ and the right vertex cell of each
of its syllables. The \emph{left data} use the last positive
maximum, its strict successors $q$ and left vertex cells.

\begin{theorem}[Graph products]\label{th:free}
At a fixed positive integral weight the properties
{\rm(H1)--(H4)} pass from the vertex groups to the graph
product, with the value and cell formulas below.
Suppose the integral hypothesis holds in the vertex groups
at positive weights. Then it holds in their graph product
at positive weights, and for every positive ordered weight
\[
                          \ba_L(w)=f(w).
\]
At positive value two elements are in the same right cell
precisely when they have the same right data. The analogous
assertion holds on the left. If the vertex groups and their
standard parabolics satisfy P1--P15 at positive integral
weights, so does the graph product.

If the integral hypothesis holds in the vertex groups on
all zero sets, it holds on all zero sets in the graph product.
The value and cell rules just stated then hold at all
nonnegative ordered weights. The level zero is the zero
parabolic and is a single cell on each side.
For signed weights use absolute values.
\end{theorem}

\begin{example}\label{ex:gheap}
Take the path $1,2,3,4$ as commutation graph and a syllable
$b_i$ of value $i$ at vertex $i$. In the normal word
$b_1 b_2 b_4 b_3$ the heap has the following covers.
\begin{center}
\begin{tikzpicture}[every node/.style={font=\small}]
\node (a) at (0,0) {$b_1$};
\node (b) at (1.9,0) {$b_2$};
\node (c) at (0,1.2) {$b_3$};
\node (d) at (1.9,1.2) {$b_4$};
\draw (a)--(c) (a)--(d) (b)--(d);
\end{tikzpicture}
\end{center}
The maximal antichains are $\{b_i,b_{i+1}\}$ of value
$2i+1$ for $1\le i\le3$. If all four syllable values
are changed to one, the first maximum
is $\{b_1,b_2\}$ and the last is $\{b_3,b_4\}$. For instance
one may take the vertex groups to be of type $A_2$ and
the $b_i$ to be simple reflections, with the two weight
choices just specified. Both the graph and its complement
are connected, so the graph cannot be obtained from separate
vertices by disjoint unions and complete joins alone.
\end{example}

\subsection{The first antichain}\label{sub:firstanti}

\begin{proof}[Proof of Theorem~\ref{th:free}]
Each 2-spherical subset is contained in a clique
of full vertex groups. On a clique all the required
properties hold by direct products and restriction.
Thus \cite[Theorem~4.8]{SeriesV} applies. In that theorem
we may replace $\mathcal M$ by the full vertex
cliques. Indeed they cover $\mathcal M$, their
values agree by restriction and every smaller
parabolic move lifts to a clique move by the last
part of the proof there.

For the value formula, an antichain can be placed
consecutively and gives a factor in a clique, of
value $\alpha(A)$. Conversely take an occurrence
of a clique factor in a reduced expression. On
passing to normal form each of its nontrivial
vertex parts remains inside a single syllable,
possibly extended on either side with lengths
adding. No two of these syllables become comparable.
To see this, start with the parts consecutive. When
combining consecutive syllables of the same vertex,
the two have identical comparisons with each
outside occurrence at the generating-relation
level, in the order with the two placed together.
Contracting them cannot create a new comparison
between the marked parts. Interchanging adjacent
commuting vertices does not change the order,
and deletion by cancellation is excluded by length
additivity. Thus the marked parts lie in an
antichain of at least the factor value. This proves
\eqref{eq:maxfree} from~\cite[(4.13)]{SeriesV}.

For the right rule at positive value it suffices
first to check invariance of the right data under
the two moves. For a simple extension with lengths
adding, either a new terminal syllable is introduced,
or one terminal syllable is extended on the right.
The previous first positive maximum $A$ is still a
maximum, since its value cannot decrease and the
value of the whole word is unchanged. If the extended
syllable is in $A$, its value is unchanged, so it
stays in its right vertex cell. No new terminal
occurrence outside $A$ can be a predecessor of a
member of $A$. By Lemma~\ref{lem:extreme} the new
first positive maximum lies in the downward closure
of $A$. In that closure no positive weight or
comparison has changed, so the first maximum and
its strict predecessors are unchanged.

For a clique move $p h\leftrightarrow p h'$ there
is no terminal syllable of $p$ at a vertex of the
clique, by minimality. Thus the nontrivial vertex
parts of $h$ are separate terminal syllables, and
similarly for $h'$. Each part varies in one right
vertex cell, including the possibility of a zero
part being inserted or removed. A terminal occurrence
of value zero cannot be a strict predecessor of
a positive occurrence. Thus the right data again
agree.

Conversely $p A q$ is right equivalent to $p A$ by
deleting $q$ at constant value. Each terminal
syllable of $p$ precedes a member of $A$ at a
noncommuting vertex. None is at a vertex of $A$,
since it could then combine with that syllable.
Thus $p$ is shortest for the clique of $A$.
A single clique move now relates the resulting
prefixes for any two words with the same right
data. This proves the assertion, and inversion
gives the left rule. At zero value every simple
letter used has weight zero by the factor bound.
Conversely the zero parabolic has a single cell
of value zero by~\eqref{eq:zero}.
\end{proof}

\begin{corollary}\label{cor:gsel}
In the right cell with first positive maximum $A$
and strict predecessor product $p$, the distinguished
element is $p d_A p^{-1}$, where $d_A$ is the
product of the distinguished elements of the right
vertex cells at $A$. Its sign is the product of
their signs.
\end{corollary}
\begin{proof}
For the distinguished trace at positive integral
parameters compare \cite[round~16, graph products,
\S8, (8.2)]{TangNotes}. We obtain the formula at
the weights of Theorem~\ref{th:free} directly from
the parabolic row data.
Replace $p A q$ by $p A$ and argue by induction on
the number of vertices. For $p=1$ use restriction
to the clique and the direct product formula.
Otherwise choose a terminal syllable of $p$ at
vertex $i$, and a member of $A$ at a nonadjacent
vertex $j$ which it precedes. Apply~\eqref{eq:visual}
with the two groups omitting $i$ and $j$ respectively.
Let $D$ omit $i$ and write $p=p' u$, $p'\in W^D$,
$u\in W_D$. The suffix $u$ consists of whole
syllables, by the normal form and the terminal
syllable test in $D$. We have $p A=p'\cdot (u A)$.
The final block $u A$ in $D$ contains the specified
$j$-occurrence. The earlier prefix
$p'\pi_I(u A)$ omits it, so cannot have full value
by Lemma~\ref{lem:extreme}. Indeed this parabolic
prefix of $u A$ also consists of whole syllables,
now on vertices other than $i,j$. Thus $u A$ gives
the first attainment in~\cite[(4.2)]{SeriesV}. Its first
positive maximum is $A$ with strict predecessors
$u$, since the suffix contains every successor of
each of its occurrences. Apply \cite[Theorem~4.1]{SeriesV}
and the induction hypothesis in $W_D$.
\end{proof}

\begin{example}\label{ex:gtrace}
In Example~\ref{ex:gheap} give all vertex groups the same
positive simple weight one, and take $d_3,d_4$ simple at
the indicated vertices. Put $A=d_3d_4$ and take $q=b_1$
simple. The comparison $b_1<d_3,d_4$ in the first half
of the heap puts the two copies of $b_1$ on opposite
sides of $A$ in $b_1 A b_1$. This word is distinguished
of value two. With $q=b_2$ instead, the clique $d_3 b_2$
is a second maximum in $Aq$. In $b_2 A b_2$ the last
maximum is $\{d_3,b_2\}$, with the final $b_2$. Its
strict successor set is empty and its predecessor set
is nonempty. Indeed the first maximum is
$\{b_2,d_3\}$ with the initial $b_2$ and empty prefix.
Its distinguished word is $b_2d_3$, shorter than
$b_2 A b_2$. Thus $\ba<\Delta$ on the latter word.
\end{example}

\begin{example}\label{ex:gzero}
Let the vertices be $i,j,k,l$ with nonadjacent pairs
$\{i,k\},\{k,l\},\{l,j\}$. Use one involution per vertex,
denoted by the same letter. Give $i,j$ weight one and
$k,l$ weight zero. The word $iklj$ has value one.
The positive occurrences are ordered through $k,l$ even
though $i,j$ commute. In the positive subgroup the two
vertices are represented by $i$ and $kljlk$ and are
nonadjacent. In contrast $ij$ has value two.
\end{example}

In a free product a normal sequence has consecutive
syllables from different factors and its heap is a chain.
Thus $f(w)$ is the largest syllable value. For $e=f(w)>0$
write $w=p b q$ at the first syllable of value $e$, in
$W_i$. Its right cell consists of the normal sequences
\begin{equation}\label{eq:freecell}
                     p\,b'\,q',\qquad
          b'\sim_R^{L_i} b,\qquad f(q')\le e .
\end{equation}
The left rule uses the last such syllable. At positive
integral weights under P1--P15 and finite degree bounds,
this last-syllable description is already implicit in
\cite[round~16, free product closure, (7.1) and \S10]{TangNotes}
via the distinguished element. Inversion recovers
\eqref{eq:freecell}.

\roomfor{8}
\begin{example}\label{ex:twoBs}
Let $W=W(B_n)*W(B_m)$ and choose independently the two
weight pairs. Let $x$ be longest in the first factor
and $q$ any syllable from the second. Then $xq$ and $x$
are in the same right cell exactly when the second value
is at most the first. For $q$ also longest and positive
weights the equation is
\[
            n(n-1)a+nb=m(m-1)a'+mb',
\]
where $b,b'$ denote the end weights.
A comparison between the two factors can therefore give
a wall even inside the product of two finite chambers.
\end{example}

\subsection{Finding the smallest arrangement}\label{sub:cross}

For the next results take the integral hypothesis on all
zero sets in each vertex group. For a statement restricted
to the positive domain it suffices to assume it at positive
weights. For each vertex group take the smallest arrangement
for A{\rm(a)} on the domain in question, as explained
in Section~\ref{sub:prior}. For each of its open positive
chambers $U_i$ write $\mathcal V_i(U_i)$ for the nonzero
linear forms realized by $\ba_{L_i}(x)$ on $U_i$, with
$x\in W_i$. These sets are finite by
\cite[Theorem~6.1]{SeriesIII}. Let
$\mathcal V_i^+=\bigcup_{U_i}\mathcal V_i(U_i)$.

\begin{proposition}\label{prop:cross}
The smallest arrangement for A{\rm(a)} in a graph product
is determined by the graph, the smallest
vertex arrangements and the lists $\mathcal V_i(U_i)$,
by the finite procedure below.

For a free product with at least two nontrivial factors
the complete list consists of the vertex arrangements,
the sign images of the following positive walls and the
walls themselves.
\begin{enumerate}
\item Between distinct factors use all
\begin{equation}\label{eq:cross}
          L_i(\lambda)=L_j(\mu),\qquad
    i\ne j,\quad\lambda\in\mathcal V_i^+,\quad
                         \mu\in\mathcal V_j^+ .
\end{equation}
\item Within one factor use $L_i(\lambda)=L_i(\mu)$ for
distinct $\lambda,\mu\in\mathcal V_i(U_i)$ whenever the
equality meets $U_i$.
\end{enumerate}
For a direct product only the vertex arrangements are
needed. On the positive domain retain just the positive
walls.
\end{proposition}
\begin{proof}
Existence follows from the integral hypothesis for
the graph product and Section~\ref{sub:prior}.
Each necessary vertex wall is still necessary, again by
testing words in that group.

Work on $U=\prod_i U_i$. Use the finite alphabet
$(i,\lambda)$ with $\lambda\in\mathcal V_i(U_i)$.
Each normal sequence of these letters can be realized by
choosing a syllable for each letter, and its heap does
not depend on that choice. The following finite collection of data suffices to
obtain every possible maximum in~\eqref{eq:maxfree}.
For a heap $H$ let $M(H)$ comprise all pairs $(i,j)$ of
vertices for which some occurrence at $i$ is below or
equal to one at $j$. Keep also the vertex sets of its
minimal and maximal occurrences. For each antichain $A$
record the triple
\[
 \left(\sum_{b\in A}\lambda_b,\,
       \operatorname{supp}(\downarrow A),\,
       \operatorname{supp}(\uparrow A)\right),
\]
where support means the set of vertices present in the
indicated closure. Retain the set of these triples,
including $(0,\varnothing,\varnothing)$.

We justify closure of these data under concatenation.
Write $i\,N\,j$ when $i=j$ or the vertices are
nonadjacent. For two heaps $H_1,H_2$, the concatenation
is normal exactly when no maximal vertex of $H_1$ is
minimal in $H_2$. In a normal concatenation the new
relation is
\[
       M_1\cup M_2\cup M_1 N M_2 ,
        \qquad M_j=M(H_j),
\]
where products of relations are read from left to right.
Indeed any chain between the two parts crosses their
boundary once. The old maximal vertices of $H_1$ remain
maximal precisely when they commute with every vertex
in $H_2$. Add all maximal vertices of $H_2$. The rule for
minimal vertices is dual.

Take triples $(\lambda,D,U')$ and $(\mu,E,V)$ in the
two parts. Their antichains combine exactly when no
vertex of $U'$ is $N$-related to one of $E$. The new
weight form is $\lambda+\mu$. Its upward support is
\[
            U'\cup V\cup U' N M_2
\]
using relational image, and its downward support is
$D\cup E\cup E N M_1^{-1}$, where $M_1^{-1}$ reverses
the pairs. These rules follow from the same single
crossing of the boundary. Thus closing the data of the
empty and single-letter heaps under normal concatenation
gives exactly the possibilities for all words. The
closure is finite because an antichain uses each vertex
at most once.

For each resulting set of triples take the maximum of
the first coordinates evaluated at $L\in U$. Subdivide
by all comparisons of these forms and retain the walls
between adjacent open regions giving different linear
forms for the maximum. These are rational linear tests.
Repeat over all $U$, including the vertex walls and the
required sign images. The result is exact by the
minimality argument of Section~\ref{sub:prior}.

In a free product the only nonempty antichains are single
occurrences. For~\eqref{eq:cross} take elements $x,y$
attaining the indicated forms in their respective chambers.
Rescale the first set of weights to make the values equal.
On a relatively open part of the equality hyperplane the
value of $xy$ changes linear form. For a comparison within
one factor choose $x,y$ realizing the two forms on the
same chamber and use $xzy$ with a single outside letter
$z$ of sufficiently small positive weight. Its value
changes linear form at the given equality. These tests
are exhaustive by the maximum formula. For a direct product
use additivity.
\end{proof}

\begin{example}\label{ex:inside}
Take $(W(A_1)\times W(A_1))*W(A_1)$, with generators
$s,t$ in the first factor and $z$ in the second. Write
$a,b,c$ for their positive weights. The first factor
has no positive partition wall. Yet
\[
     \ba(szt)=\max(a,b,c),\qquad
     s\sim_R szt\ \Longleftrightarrow\ a\ge\max(b,c).
\]
Thus $a=b$ is necessary. The full positive list is
$a=b$, $a=c$, $b=c$, $a+b=c$, in agreement with
Theorem~\ref{th:RAessential}.
\end{example}

\begin{example}\label{ex:cross}
For $W(I_2(4))*W(A_1)$ with simple weights $a,b$ and $c$,
the finite dihedral chamber values different from zero
give the forms $a,b,2a-b,2b-a,2a+2b$. Thus the positive
walls are $a=b$ and the five comparisons of $c$ with these
forms. The equation $c=2a-b$ is forced on its part with
$a>b$. In the direct product the only positive wall is
$a=b$.
\end{example}

\subsection{Adding one free simple reflection}
\label{sub:threerankone}

Let $(W,S)$ have finite rank and spherical rank at most
three, with independent variables on the simple conjugacy
classes. Fix a nonnegative ordered weight $X$. We use the
two tests, the row minima and the notation
$\mathcal H_X,\mathcal E_X$ of Section~\ref{sub:prior}.
We prove necessity of the sufficient conditions of
\cite[Proposition~5.16]{SeriesX} after adjoining a generator.
For $z\notin S$ put
\[
       W^+=W*\langle z\mid z^2=1\rangle .
\]
Thus $m_{zs}=\infty$ for every $s\in S$. Give $z$ an
independent variable. Use $X^+$ extending $X$ with
$X^+(z)=0$, or with $0<X^+(z)$ strictly smaller than
every positive simple weight of $W$. In the second case
one may append a last lexicographic coordinate to the
primary group in order to choose this weight.
Use the arrangements of \cite[Corollary~8.31]{SeriesVII}.
Each chamber at $X^+$ restricts to one at $X$, and each
chamber at $X$ occurs this way. Indeed extend any
injective secondary direction by assigning to $z$ its
own final coordinate, leaving the old variables unchanged.

\begin{theorem}\label{th:threerankone}
Let $\mathcal C^+$ be a nonempty family of chambers incident
at $X^+$, and $\mathcal C$ its restrictions to $W$.
The following are equivalent.
\begin{enumerate}
\item The right cells at $X^+$ are generated by those of
$\mathcal C^+$ and the right zero translations.
\item Both finite conditions of
\cite[Proposition~5.16]{SeriesX} hold for
$\mathcal C$ in $W$.
\end{enumerate}
In particular generation by all incident chambers in $W^+$
holds exactly when $\mathcal H_X$ is empty.
The same assertions hold on the left.
\end{theorem}
\begin{proof}
The only new nonempty spherical set is $\{z\}$. Its
intrinsic generation is immediate. Its positive value,
if any, is smaller than any old positive value, by
comparison with simple factors. Thus {\rm(2)} implies the
two finite conditions in $W^+$, proving {\rm(1)}.

Conversely the first finite condition is necessary by
restriction. Suppose the second fails for $D,R$ in
spherical subgroups of $W$, with common primary value
$e>0$. Choose $u\in D$ attaining every minimum on $D$
by \cite[Proposition~5.10]{SeriesX} in its finite group.
Let $B$ be the ambient right $X$-cell of $W$ containing
$R$. By~\cite[(5.9)]{SeriesX} its minimum is $\mu_R$.
Thus for each lift $Y$ of the selected chambers of $W^+$
and all $t\in B$,
\[
            \ba_{|Y|}(z)<\ba_{|Y|}(u)<\ba_{|Y|}(t).
\]
Here the second inequality holds already on taking the
minimum over $B$.

Consider the normal sequences in $W^+$ beginning with
the three syllables $u,z,t$ for some $t\in B$. This set is
a union of right $Y$-cells for each selected chamber.
Indeed the first maximum occurs at $t$ or later. In the
former case the allowed change of $t$ stays inside $B$
by refinement. In the latter all three syllables are fixed.
This is exactly~\eqref{eq:freecell}. The set is also stable
under right zero translations at $X^+$. Appending a zero
letter can change the third syllable only by a right zero
translation within $B$, and cannot remove it since its
primary value is positive. On the other hand at $X^+$
we have $u\sim_R uz t$ by~\eqref{eq:freecell}, with
first maximum at $u$. This contradicts {\rm(1)}.
The final assertions follow from
\cite[Corollary~5.17]{SeriesX} and inversion.
\end{proof}

\begin{corollary}\label{cor:threefiniteopt}
Among nonempty families at either extension weight the least
number of incident chambers needed for right generation with zero translations,
allowing the value infinity for failure, can be found by a
finite test on $W$. It is an upper bound for the corresponding
least number in $W$.
\end{corollary}
\begin{proof}
For nonempty choices take the smallest family on $W$ satisfying
the two finite conditions, or infinity if there is none.
Every member can be lifted once. Conversely repeated
restrictions can be discarded. Apply
Theorem~\ref{th:threerankone} and
\cite[Proposition~5.16]{SeriesX}.
\end{proof}

\begin{corollary}\label{cor:threespacer}
Suppose the comparison~\cite[(5.8)]{SeriesX}
fails for rows $D,R$ of spherical sets $K,K'$ at value
$e$ and a nonempty family $\mathcal C$. If $X(s)<e$
and $m_{sj}=\infty$ for all $j\in K\cup K'$, generation
by $\mathcal C$ and zero translations fails in $W$.

In particular, suppose the comparison fails for the
\emph{full} family of incident chambers. Equivalently,
$S_D,S_R$ are the larger and smaller concentric segments
of \cite[(5.15)]{SeriesX}. Then there are $u\in D$, $v\in R$
such that $x=u$ and $z=usv$ lie in distinct
$\mathcal E_X$-classes and satisfy
\[
  x\in\mathcal T_0(S_D),\qquad z\in\mathcal T(S_R),
       \qquad d_X^R(x)=d_X^R(z).
\]
Thus the witnesses of \cite[(5.6)]{SeriesX} may be taken
with $\ell(x)\le\ell(w_K)$ and
$\ell(z)\le\ell(w_K)+1+\ell(w_{K'})$.
\end{corollary}
\begin{proof}
In the two finite groups choose $u\in D$ and $v\in R$
attaining all minima by \cite[Proposition~5.10]{SeriesX}.
If $S_D$ is nontrivial, choose $u$ with all proper prefixes
of value less than $e$. Put $J=K\cup K'$, $x=u$ and $z=usv$.
In $W_{J\cup\{s\}}=W_J*\langle s\rangle$ the first primary
maximum of $z$ occurs at $u$, so $x\sim_R^X z$
by~\eqref{eq:freecell}. The row of $v$ in $W_J$ has minimum
$\mu_R$ by~\cite[(5.9)]{SeriesX}. Since $X(s)<e$ and
$\mu_D<\mu_R$ in every selected direction, the set of
normal sequences beginning with $u,s$ and a member of this
row separates $z$ from $x$ as in Theorem~\ref{th:threerankone}.
Indeed at a selected lift the first maximum occurs
at the third syllable or later. At that position a
right move remains in the primary row by refinement.
At a later position the first three syllables are fixed.
A right zero translation cannot remove the third syllable
because it lies in a row of positive value. This uses
only $X(s)<e$, even if $X(s)=0$ or the variable of $s$
occurs in $J$. Intrinsic equivalence at $X$ lifts to $W$.
Conversely $\pi_{J\cup\{s\}}$ sends any selected chamber
move to an intrinsic right move and any right zero
translation to a repetition or to a right zero translation
by a conjugate letter, by Section~\ref{sub:visualpre}.
Thus the separation survives in $W$.

For the full family in the second assertion,
$\mu_D(\theta)<\mu_R(\theta)$ in \emph{every} regular
direction. Thus the separation is for $\mathcal E_X$.
The simultaneous choice of $u,v$ and the strict comparison
give
\[
 \lambda_\theta(x)=\mu_D(\theta),\qquad
 \lambda_\theta(z)=\lambda_\theta(v)=\mu_R(\theta).
\]
Here the unique lifted maximum of $usv$ occurs at $v$
by~\eqref{eq:freecell} and the free-product value formula.
For $x$ all proper prefixes have value less than $e$.
The suffixes $\rho_K(x)=u$ and $\rho_{K'}(z)=v$ have
primary value $e$. For the second equality use the
free normal form, since the final $W_J$-syllable is
precisely $v\in W_{K'}$. Parabolic restriction
\cite[Theorem~4.7]{SeriesII} gives these same values
in $W$, so the two membership conditions follow.
Finally $x\sim_R^X z$ gives the equality of the
distinguished elements by \cite[Theorem~3.1]{SeriesII},
and the normal form adds lengths.
\end{proof}

\subsection{A diagram criterion in spherical rank three}
\label{sub:threefreeclass}

Use the natural independent variables of the simple
conjugacy classes. We specify two tests on a finite-rank
diagram of spherical rank at most three.
\begin{enumerate}
\item The positive test finds a $B_3$ with variables $a,b,b$
in the order $4,3$, where $a\ne b$, and a standard
$I_2(4)$ or $A_1\times A_2$ all on $b$.
\item For the zero test choose distinct variables $i,a$.
In \cite[Proposition~5.9]{SeriesX} give $i$ weight
zero, $a$ weight two and every other variable weight one.
For each centre $ka$ or $ma+c$ in the proposition, with
$c$ different from $a,i$, form the set of positive radii
on $i$ and include zero if the corresponding point occurs.
The test finds two distinct radii for some one centre and
choice of $i,a$.
\end{enumerate}
Both tests concern standard parabolics, and a configuration
may use overlapping parabolics. In the second test there
are only finitely many centres with a positive radius,
given by the diagrams in \cite[Proposition~5.9]{SeriesX}.
Equivalently, at the indicated test weights both tests
look for two distinct collinear segments with the same
midpoint, using \cite[Corollary~5.20]{SeriesX}.
For the first test use the constant weight one. For
the second retain only the direction $i$ at the
specified coordinate wall.

Here is a condition on the Coxeter matrix. For any two
nonempty spherical sets $K,K'$ using at least one common
variable require
\begin{equation}\label{eq:threeexterior}
        \text{some }z\in S\text{ satisfies }
           m_{zs}=\infty\quad(s\in K\cup K').
\end{equation}
In a nontrivial free product with independent variables the
two sets lie in a single free factor, so one can take any
letter of another factor. Condition~\eqref{eq:threeexterior}
also allows connected graphs of finite exponents.

\begin{theorem}\label{th:threefreeclass}
Let $W$ have finite rank and spherical rank at most three.
Assume~\eqref{eq:threeexterior}. In particular the theorem
applies to all nontrivial free products in this class.
\begin{enumerate}
\item On the positive domain Conjecture~A holds if and
only if the positive test finds nothing. Equivalently,
one-sided generation holds at the constant weight one.
\item On the whole parameter space Conjecture~A holds
if and only if neither test finds a configuration. Whenever
a test finds one, both one-sided generation assertions
fail for every complete arrangement satisfying A{\rm(a)}
at a weight in the indicated list. When A holds, B also
holds on the same domain.
\end{enumerate}
For an arbitrary finite-rank system of spherical rank
at most three, the same tests characterize validity of
A on the respective domains after taking its free
product with a group of order two.
\end{theorem}

\begin{proof}
If one-sided generation fails at some nonnegative weight,
\cite[Theorem~5.6]{SeriesX} gives the first configuration
or two concentric mixed segments of different radii.
For the latter use \cite[Proposition~5.9]{SeriesX}.
The positive radii use only $X(i)=0$ and positivity
on the variables of the centre. For the point the only
additional inequalities that may be needed are
$X(a)>X(d)>0$ or $X(a)>X(c)>0$ with the other variable
distinct from $a,i$. They all hold at the indicated test
weight. Thus the tests detect every possible obstruction.
This direction does not use~\eqref{eq:threeexterior}.

Conversely suppose either test finds a configuration.
Use the constant weight one for the first test and the
specified weight for the second. The two spherical sets
giving the larger and smaller segment share a variable,
since the common centre is nonzero and uses only variables
of either set.
In the positive case the larger segment is
$[a+3b,5b-a]$ and the point is $\{4b\}$. In the zero case
use the larger positive radius and the smaller radius
found by the test. In either case the finite comparison
\cite[(5.8)]{SeriesX} fails for all incident
chambers by strict interior containment. The common
primary value is at least four. Take a letter as in~\eqref{eq:threeexterior}. Its weight is at most two, and every exponent
to the two spherical sets is infinite.
Corollary~\ref{cor:threespacer} proves failure.
Inversion gives the other side. The result is independent of the arrangement. Every
original incident chamber contains a refined incident
chamber with the same partition.

Sign invariance and \cite[Theorem~8.30]{SeriesVII}
give constancy and refinement. For two-sided generation
use \cite[Theorem~4.1]{SeriesX}, and for B use
\cite[Corollary~6.4]{SeriesIV}.
Finally, adjoining one free generator with its own variable
does not change either diagram test. It belongs to no
spherical set of size two or more, and none of the required
points is the value of a single simple generator.
\end{proof}

\begin{corollary}\label{cor:threefreelog}
Under~\eqref{eq:threeexterior}, for a system with
$n\ge2$ variables, the test for A can be made at
$O(\log n)$ weights, all with values in $\{0,1,2\}$.
The list can be chosen using $n$ alone.
\end{corollary}
\begin{proof}
Include the constant weight one. For $n\ge3$ take a family
of assignments of $0,1,2$ such that each ordered triple of
distinct variables receives $(0,2,1)$ somewhere. This
also gives $(0,2)$ on every ordered pair. In the preceding
proof, after fixing $i,a$, at most one further variable
has to be positive of weight one. Indeed two distinct
positive radii have a single-variable centre, and for
a smaller radius zero the extra condition and the centre
together use at most one further variable, by
\cite[Proposition~5.9]{SeriesX}. Other variables may
receive any of the three weights. The exterior letter
still has weight at most two.

On any list of outstanding ordered triples a uniform
assignment covers on average a fraction $1/27$. Choose
one covering at least this fraction and repeat. After
more than $3\log(n)/\log(27/26)$ choices fewer than one
of the initial triples remain. For two variables just
use the two assignments of $(0,2)$.
\end{proof}

\subsection{Which lists of weights suffice?}\label{sub:threelist}

Call a list of assignments on $n$ variables sufficient if,
for every system in Theorem~\ref{th:threefreeclass}
satisfying~\eqref{eq:threeexterior} with these independent
variables, one-sided generation at all the assignments
implies Conjecture~A on the whole parameter space.
The same list must work for all such labelled diagrams.

\begin{theorem}\label{th:threelist}
Let $n\ge4$. A list with entries in $\{0,1,2\}$ is
sufficient if and only if the following two conditions hold.
\begin{enumerate}
\item Each pair of distinct variables is equal and positive
in some assignment.
\item Each ordered triple of distinct variables receives
$(0,2,1)$ in some assignment.
\end{enumerate}
The minimum number of assignments is $\Theta(\log n)$.
Even with arbitrary ordered weights one needs at least
$\log_2 n$ assignments. All lower bounds already hold
when testing just nontrivial free products.
\end{theorem}
\begin{proof}
Suppose the positive test of Section~\ref{sub:threefreeclass}
finds a configuration with variables $a,b$. Use an
assignment with $X(a)=X(b)>0$. The two spherical rows
have common value $4X(b)\ge4$, and the argument with the
exterior letter again applies. For the zero test apply
the second condition as in Corollary~\ref{cor:threefreelog}.
This proves sufficiency.

We construct diagrams testing necessity. In either construction
start with the disjoint labelled diagrams specified below,
using infinite exponents between them. For each label occurring
more than once, add a generator of that label with exponent
five to each occurrence and infinite exponent to all
remaining generators, including the other added ones.
For each unused variable take a single free generator.
The simple conjugacy classes are exactly the labels by
odd-edge connectivity. Each new spherical pair involving
an added generator is of type $I_2(5)$ on a single label.
No new spherical triple arises, since $2/5+1/m<1$ for
$m\ge2$. There is an unused variable in each construction,
so each resulting group is a nontrivial free product.

For a prescribed pair $a,b$ start with
\[
                      B_3(a,b,b),\qquad I_2(4)(b,b),
\]
where $B_3$ is in the order $4,3$. At the constant weight
one there is failure by Theorem~\ref{th:threefreeclass}.
The only possible positive obstruction requires
$X(a)=X(b)>0$. There is no mixed obstruction. Indeed the
only positive radii in the mixed lists have centres
$2a,3a$ when $b$ vanishes and $2b,6b$ when $a$ vanishes,
with just one radius per centre. On $a$ alone there is
only the single letter. On $b$ alone the possible positive
multiples are $1,3,4,5$, and the diagram contains no
$I_2(4)\times A_1$. This proves the first necessity.

For a prescribed ordered triple $i,a,c$ start with
\[
          I_2(6)(a,i)\times A_1(c),\qquad B_3(a,c,c).
\]
There is no positive configuration, since the letters on
$c$ contain neither $I_2(4)$ nor $A_1\times A_2$.
Apply \cite[Proposition~5.9]{SeriesX}. When one of
$a,i$ vanishes and the other is $x$ of positive weight,
the dihedral factor gives radius two at $3x$ and also
at $3x+c$ if $X(c)>0$. The mixed $B_3$ contributes
only single-variable centres. If both factors contribute
in the same direction, that direction is $a$ and
the dihedral centre involves $i$ whereas the other centre
uses only $c$.
Thus each centre has at most one positive radius in
each direction. The positive multiples on a single
variable are contained in $\{1,5\}$
on $a$, in $\{1\}$ on $i$ and in $\{1,3,5\}$ on $c$.
There is no $I_2(4)\times A_1$ and no $A_2\times A_1$.
Thus by \cite[Proposition~5.9]{SeriesX} the only point that
can occur with a nontrivial segment of the same centre
is $\{3a+c\}$. It coexists with the segment in direction
$i$ precisely when
\begin{equation}\label{eq:threeorderedtest}
                        X(i)=0<X(c)<X(a).
\end{equation}
At $(X(i),X(a),X(c))=(0,2,1)$ and value one on all
other variables, there is indeed failure by
Corollary~\ref{cor:threespacer}. This proves the second
necessity for ternary assignments.

Finally, for arbitrary ordered weights take absolute
values. In every sufficient list, for each ordered pair
$i,a$ some assignment has $X(i)=0<X(a)$, by applying
the last construction with any third variable $c$.
Thus the sets of assignments in which the different
variables vanish are distinct. A list of size $k$ gives
at most $2^k$ such sets. Combine this with
Corollary~\ref{cor:threefreelog}.
\end{proof}

\section{Generation and failure at strictly positive weights}\label{sec:strict}

We first describe the join of any list of right partitions
in a graph product. This gives a test for one-sided
generation at a specified weight. In a free product it becomes
a comparison inside a single factor. This will give
counterexamples even when all the parameters are positive.

\subsection{Joins of right partitions}\label{sub:normaljoin}

We first allow weights which need not be incident.
Let $\mathcal Y$ be a finite list of weights and let
$T\subseteq S$. Write $E=E(\mathcal Y,T)$ for the
equivalence generated by the right cell relations
at the weights in $\mathcal Y$ and the steps
$w\leftrightarrow ws$, $s\in T$. Write $E_i$ for the
same construction in $W_i$ using the restricted
weights and $T\cap S_i$. For now we only need the
formulas of Theorem~\ref{th:free} at the weights in
the list. We use absolute values throughout.
A syllable prefix is a downward closed subset of the
heap, with its labels. A terminal occurrence is a
maximal element of the heap.

Keep each nonterminal syllable as an element of its
vertex group. At a terminal occurrence of vertex $i$
keep only the $E_i$-class of the syllable. In this
labelled heap we allow the following reduction, which
removes one terminal occurrence $b$.
\begin{enumerate}
\item Its class contains $1$.
\item Or, choosing nonidentity representatives for
all the terminal classes, we have for some
$Y\in\mathcal Y$
\begin{equation}\label{eq:erasable}
           f_Y(w)=f_Y(w\setminus b),
\end{equation}
where $w$ is the resulting word and the right side
omits just the indicated occurrence.
\end{enumerate}
Either condition suffices. At each newly terminal
occurrence replace the element by its class. These
rules apply also to a heap with one occurrence.
We refer to the heap left after all possible
reductions as a reduced heap for $E$.

\begin{lemma}\label{lem:idealsums}
For any two downward closed subsets $I,J$ of a
finite weighted poset, with $f$ the maximum weight
of an antichain, we have
\begin{equation}\label{eq:superideal}
          f(I)+f(J)\le f(I\cup J)+f(I\cap J).
\end{equation}
In particular if deleting a terminal occurrence
does not decrease the value, the same holds in
any syllable prefix containing that occurrence.
\end{lemma}
\begin{proof}
Take maximizing antichains in $I$ and $J$.
Their union has no chain of three points.
Take its maximal elements for an antichain in
$I\cup J$. Every remaining point is below a
point in the other antichain, so belongs to both
ideals. These remaining points form an antichain
in $I\cap J$, to which we add a second copy of
each common point of the original two antichains.
Such a point is incomparable with every other
point in the union. The two weights together
give the left side. This proves the inequality,
also for weights in an ordered group. For the last
assertion take $I$ to omit just the terminal
occurrence and $J$ to be the indicated prefix,
and use monotonicity.
\end{proof}

\begin{theorem}[A normal form for a join]\label{th:nfjoin}
The reduced heap for $E$ is unique, up to the
labelled order isomorphism for normal sequences.
Two elements are related by $E$ if and only if
they give the same reduced heap. Its number of
occurrences is the least syllable count in that
class. The restriction of $E$ to $W_i$ is exactly
$E_i$.
\end{theorem}
\begin{proof}
A reduction remains possible in every syllable
prefix containing the occurrence being removed.
Indeed the occurrence is still terminal. For
\eqref{eq:erasable} keep the same choices at the
old terminal occurrences that remain and keep
the original elements at any new terminal ones.
Use Lemma~\ref{lem:idealsums}. In passing to a
prefix no occurrence terminal in the original
heap can become nonterminal.

Thus two distinct possible reductions can be
performed in either order with identical result.
The new terminal labels in both orders are the
classes of the same elements. Since each step
shortens the sequence, Newman's lemma gives
uniqueness.

We next verify that the terminal labels and the
reductions describe exactly the allowed moves.
If $p b$ is normal and $b$ has vertex $i$, the
sequence $p b'$ is normal for every nonidentity
$b'\in W_i$. Write $p1=p$. For
$b\sim_R^{Y_i} b'$ with both nonidentity, the
weighted heap at $Y$ is unchanged. A terminal
syllable cannot be a strict predecessor of the
first positive maximum. Its right vertex cell,
if needed at that maximum, stays the same.
Hence $p b\sim_R^Y p b'$ by
Theorem~\ref{th:free}. If one syllable is $1$,
the other has value zero and may be deleted by
the prefix comparison. The same comparison works
when the whole word has value zero. Every step
by $T\cap S_i$ lifts by multiplication. Thus the
class of a terminal syllable may be used in full,
even if a path to another representative passes
through $1$. These changes may be made in turn
at all terminal occurrences, which commute with
one another. A deletion in~\eqref{eq:erasable}
is again a right equivalence by the prefix
comparison. Consequently words with the same
reduced heap are related by $E$.

Conversely, at a fixed $Y$ every word of positive
value can be shortened to the prefix formed by the
first positive maximum and its strict predecessors.
Delete the other occurrences in reverse order,
using~\eqref{eq:erasable} at each step. At zero
value delete everything. Two right equivalent
words give identical labelled heaps after these
deletions by the right data. Finally multiplication
by $s\in T\cap S_i$ either changes a terminal
$i$-syllable within its class, deletes it, or
adds such a syllable in the class of $1$. All
these operations preserve the reduced heap.
This proves the equivalence. Each reduced heap
can be realized by choosing nonidentity terminal
representatives and every reduction shortens the
sequence, giving the assertion on length. On a
single vertex the rules leave just the $E_i$-class
or the empty heap for the class of $1$.
\end{proof}

\begin{corollary}\label{cor:testjoin}
Let $D=E(\mathcal X,U)$ be another such join, with
the cell formulas also valid for $\mathcal X$.
Then $D\subseteq E$ if and only if
\begin{enumerate}
\item $D_i\subseteq E_i$ for every vertex, and
\item whenever a nonempty normal sequence admits
a reduction for $D$, it admits some reduction for
$E$, possibly at a different occurrence.
\end{enumerate}
\end{corollary}
\begin{proof}
Necessity follows from restriction and minimal
syllable count. For sufficiency all terminal changes
for $D$ are allowed for $E$. We prove by induction on
syllable count that every deletion of an occurrence
$b$ for $D$ preserves the reduced heap for $E$.
Take a possible deletion $c$ for $E$. If $b=c$ we
are done. Otherwise after deleting $b$ one may
still delete $c$ for $E$, and after deleting $c$
one may still delete $b$ for $D$, by the prefix
property in the proof of Theorem~\ref{th:nfjoin}.
Use induction on the latter deletion. This gives
the same reduced heap for $E$ on both sides of
the original deletion. Theorem~\ref{th:nfjoin}
finishes the proof.
\end{proof}

\begin{example}\label{ex:joinmixed}
Take the free product of three groups of order two,
with generators $r,s,t$. For the two weights on this
list of generators take $(3,1,4)$ and $(1,3,2)$.
The word $rst$ reduces to $rs$ only at the second
weight. Then $rs$ reduces to $r$ only at the first.
We obtain $rst\,E\,r$, although the two words are
right equivalent at neither weight. The reduced
heap has one occurrence, labelled by $r$.
\end{example}

\subsection{A test at the terminal syllables}\label{sub:comparison}

Assume the integral hypothesis on all zero sets in the
vertex groups. We take independent parameters on the
different vertices. Use in each group a finite list of
forms supplying all values at positive integral weights,
as in \cite[Theorem~5.1{\rm(3)}]{SeriesIII} and
Section~\ref{sub:prior}. Use all sums of the forms over cliques,
allowing zero, compare all these sums, and add coordinates
and sign images. Include any specified arrangements for
the vertex partitions. Call the resulting arrangement
$\mathcal A$. By Theorem~\ref{th:free} and the full-domain
assertion of Section~\ref{sub:prior}, it gives constant
partitions, refinement and the filtrations of
\cite[Theorem~6.3]{SeriesIV}. On the positive domain
alone use the positive version of Section~\ref{sub:prior}
and only the positive integral hypotheses.

Fix $X\ge0$ and write $X_i$ for the restrictions. By an
incident positive chamber we mean one with positive simple
values whose closure contains $X$. Sign change on zero
coordinates does not affect chamber equivalences. We can
use a lift $Y=(X,Y')$ of an incident chamber point $Y'$
when testing that chamber. Write $f_X,f_Y$ for the
corresponding maxima. A syllable prefix is proper
if it omits an occurrence.

We will perturb weights proportionally at a vertex $i$.
For an arbitrary ordered weight, extend $X_i$ by zero on
the other vertices and use $(X,\pm X_i,\eta)$ in
lexicographic order, with $\eta$ generic and positive on
the zero classes. This changes the second coordinate of
a clique sum by the signed contribution at $i$ and
resolves remaining ties in the last coordinate.
Lemma~\ref{lem:sign} realizes the finitely many comparisons
of $\mathcal A$ in an ordinary incident chamber.

A right step in an incident vertex chamber, applied to a
terminal syllable of positive primary value, gives a right
step in an incident ambient chamber. Indeed extend the
vertex direction and break ties generically. The chamber
value of the syllable is unchanged by the step. The heap
and its first maximum are unchanged, so the right data
are unchanged. The syllable remains nonempty. Right
translations in the vertex zero parabolic lift directly.
We use the analogous assertion on the left for an initial
syllable.

\begin{theorem}[Terminal syllables]\label{th:terminal}
The right generation equality holds in the graph product
at $X$ precisely when it holds in each vertex group at
$X_i$ and the following test succeeds.

Consider each normal sequence $pB$ in which $B$ consists
of all terminal occurrences, every member of $B$ has
positive primary value, and
\begin{equation}\label{eq:terminal}
        f_X(pB)=\alpha_X(B)=e>0,\qquad
        f_X(v)=e\quad\text{for some proper syllable prefix }v .
\end{equation}
It must be possible to replace the syllables of $B$
within their respective right $X_i$-cells to obtain $B'$
and to choose an incident positive chamber $Y$ such that
\begin{equation}\label{eq:terminaltest}
          f_Y(pB')=f_Y(v')\quad\text{for some proper
                                  syllable prefix }v'\text{ of }pB'.
\end{equation}
The same criterion applies on the left by inversion.
\end{theorem}
\begin{proof}
Take $D$ in Corollary~\ref{cor:testjoin} to be the
right relation at $X$ and $E$ to be the join for the
incident positive chambers and the zero translations.
We have $E\subseteq D$ by refinement. The relations
$E_i$ use all incident vertex chambers, by the
extension of directions above. Thus the first test
for $D\subseteq E$ is exactly vertex generation.

Assume it holds. At a terminal occurrence the two
constructions now allow the same replacements. A
terminal syllable of zero primary value can be
deleted for both. Otherwise the primary value is
unchanged by any of these replacements, also on
each subheap with some terminals removed. A
reduction for $D$ is therefore possible exactly
when some proper syllable prefix has full value.
Indeed such a prefix omits a terminal occurrence
whose deletion leaves the value unchanged.

If $\alpha_X(B)<f_X(pB)$, every incident lift has
a maximum missing a terminal occurrence, by
projection, so a reduction for $E$ is automatic.
In the remaining case the second test in
Corollary~\ref{cor:testjoin} is precisely
\eqref{eq:terminaltest} under~\eqref{eq:terminal}.
This proves the assertion.
\end{proof}

One further consequence will be useful. Even without
vertex generation, if~\eqref{eq:terminaltest} fails,
the heap of $pB$ admits no reduction for $E$, since
$E_i$ refines the right relation at $X_i$. In any
extension of this prefix, no occurrence of the prefix
can be the first one of it to be removed, by
Lemma~\ref{lem:idealsums} and the prefix property in
Theorem~\ref{th:nfjoin}. Thus the set of extensions of
$pB$ allowing terminal replacements in the indicated
wall cells separates the word from its shorter
full-value prefix. Indeed this set is closed under
all the moves defining $E$. A terminal change touching
the prefix can affect only $B$, and the preceding
argument applies to any of its allowed replacements.

\begin{corollary}\label{cor:termfinite}
Suppose the answer to the vertex generation test is
given at each vertex. Then the remaining test of
Theorem~\ref{th:terminal} reduces to finite data.
For each vertex take the tuples of values attained by one
nonidentity element at $X_i$ and at one specified restriction
of a lift for each incident positive chamber. Also take the
sets of such tuples realized in individual vertex right
$X_i$-cells of positive value. Given these two lists at each
vertex, the test is finite. In particular it is decidable
for graph products of finite Coxeter groups.
\end{corollary}
\begin{proof}
There are finitely many possible tuples and finitely many
subsets. Use the concatenation rule of
Proposition~\ref{prop:cross} for $p$, adding the tuples
componentwise in place of the linear forms. There are still
only finitely many possible sums. For each possible set of heap data
append a clique of syllables with prescribed tuples and
prescribed sets for their cells. The rule determines
normality and the terminal set. A proper syllable prefix has
full value exactly when deleting one terminal occurrence
leaves the value unchanged. To test this, append each of
the subcliques obtained by omitting one letter to the same
data for $p$. The same procedure with all choices from
the prescribed sets tests~\eqref{eq:terminaltest}. These
choices are independent across vertices. For finite vertex
groups all data come from finite products and sign tests,
including vertex generation.
\end{proof}

\subsection{Comparison with a whole factor cell}\label{sub:freecompare}

\begin{theorem}[Free products]\label{th:freecriterion}
In a free product right generation holds at $X$ if and
only if it holds in each factor at $X_i$ and the following
condition holds for every $i$.

Let $u\in W_i$ and let $D$ be a right $X_i$-cell with
$\ba_{X_i}(u)=\ba_{X_i}(D)=e>0$. If some simple letter
outside $W_i$ has weight strictly less than $e$, then
there exist an incident positive chamber, a weight $Y$
in it and $d\in D$ such that
\begin{equation}\label{eq:freecriterion}
                       \ba_{Y_i}(u)\ge\ba_{Y_i}(d).
\end{equation}
The same criterion gives left generation by inversion.
Whenever the condition fails, right and left generation
fail for every arrangement satisfying part~{\rm(a)}.
\end{theorem}
\begin{proof}
If comparison is impossible, choose an outside letter $z$
of smaller value. In $u z d$ the terminal syllable $d\in D$
is the unique maximum in every incident positive chamber,
even after any allowed replacement. The primary maximum
already occurs at $u$. This violates the terminal test.
The separating set consists of the normal sequences starting
with $u,z,d'$ for some $d'\in D$. Independence of the
arrangement follows by passing to a common refinement. Each original
incident chamber contains a refined incident chamber
with the same partition.

Conversely suppose a normal sequence $p b$ has an earlier
maximum and $b\in W_i$ ties it at $e>0$. If some earlier
maximum belongs to a different factor, use the direction
increasing the weights in that factor proportionally.
More precisely use $(X,\eta,Z)$ where $\eta$ agrees with
$X$ on that factor and is zero elsewhere, and $Z$ breaks
ties generically and is positive. In the first two
coordinates the earlier value is $(e,e)$ and the value
at $b$ is $(e,0)$ by projection and rescaling. Thus the
earlier maximum prevails. Otherwise the syllable just
before $b$ has smaller value, as it comes from another
factor. Every letter in it has weight at most its value
by factor comparison. Use~\eqref{eq:freecriterion} with
$u$ an earlier maximum in $W_i$ and $D$ the right cell
of $b$. After the replacement the maximum is attained
in $p$. This proves the terminal test.
\end{proof}

\smallskip
\noindent\emph{The largest factor value.}
At strictly positive $X$ the extra comparison
\eqref{eq:freecriterion} is automatic when $e=M(X_i)$.
Indeed let $E$ be the factor right cell of $u$.
Use the two fold vectors $\lambda_E,\lambda_D$ of
Section~\ref{sub:prior}. Choose
a generic refinement $Y_i$ with
$Y_i(\lambda_E)\ge Y_i(\lambda_D)$, possible since the
two forms agree at $X_i$. Extend to an incident chamber,
using that refinement after $X_i$ in the indicated factor.
By \cite[Theorem~3.13]{SeriesX} the value at $u$ is at least
the first expression and the distinguished element of
$D$ realizes the second. Thus a positive failure of the
extra comparison must occur below the largest value of
the factor.

\subsection{A parabolic obstruction}\label{sub:prefixobstruction}

There is a useful case in which the comparison with an
entire right cell reduces to one element. If $P$ consists
of positive-weight simple generators, $W_P$ is finite and
$d\sim_R^X w_P$, then $w_P$ is a prefix of $d$. For
positive weights this follows from constancy of left
descents on a right cell. At a zero face use
\eqref{eq:zero}. All the left descents in $P$ are
preserved in the positive subgroup. For $s\in P$, the
sign of the change in ordinary length under left
multiplication by $s$ agrees with the sign of the change
in positive length. In fact an ordinary ascent adds one
letter outside the zero set, and a descent removes one.
Thus $P\subseteq\mathcal L(d)$ in either case.

\begin{corollary}\label{cor:parobs}
In the setting of Section~\ref{sub:comparison}, let
$u,w_P\in W_i$ with $P$ as above. Suppose
\[
   \ba_X(u)=\ba_X(w_P)=e>X(z)
\]
for a simple generator $z\in S_j$, where $j\ne i$ is
nonadjacent to $i$. Suppose also that
in each incident positive chamber, arbitrarily close to
$X$, we have $\ba_Y(u)<\ba_Y(w_P)$. Then
$u\sim_R^X u z w_P$, and the right chamber join with
the prescribed translations separates the pair.
\end{corollary}
\begin{proof}
Every $d$ in the factor right cell of $w_P$ at $X$ has
$\ba_Y(d)\ge\ba_Y(w_P)$ by the prefix comparison. Take
the arrangement of Section~\ref{sub:comparison} so that
all these value comparisons are fixed on each chamber.
Here and below a comparison arbitrarily close to $X$
can equivalently be tested on the lift $(X,Y)$. The
three syllables of $u z w_P$ form a chain because $i$
and $j$ are nonadjacent. Its first positive maximum at
$X$ is $u$. In every incident positive chamber the last
syllable is the unique maximum, even after replacing it
within its vertex right wall cell. The separating set
after Theorem~\ref{th:terminal} thus
contains $u z w_P$ and excludes $u$. This argument uses
no generation hypothesis in the vertex groups.
\end{proof}

\subsection{An obstruction at every positive integral ratio}
\label{sub:peak}

Use $W=W(B_n)*\langle z\rangle$, where $z^2=1$, with
the weights $a,b$ of Section~\ref{sub:dom} and $c=L(z)$.
Write $q_j=\binom{j+1}{2}$ for the triangular numbers and
$H_k=q_{k+1}+1$. In signed permutations below, any final
increasing string is omitted when empty.

\begin{theorem}\label{th:strict}
Let $k\ge1$ and $n\ge k+4$. In the finite factor put
\[
 \begin{aligned}
 u&=[k+1,k,\ldots,1,-(k+2),k+3,\ldots,n],\\
 v_0&=[k+2,k+1,\ldots,1,k+4,k+3,k+5,\ldots,n].
 \end{aligned}
\]
At the weight $X$ with $a>0$, $b=ka$ and $0<c<H_k a$,
the right wall cell of $u$ contains $u z v_0$, but the
right join of the incident chambers separates them for
every arrangement with constant partitions on facets.
The left assertion follows by inversion. In a neighbourhood
of this wall the two values satisfy
\begin{equation}\label{eq:peak}
       \ba_L(u)=H_k a-|b-ka|,\qquad
       \ba_L(v_0)=H_k a .
\end{equation}
The integral filtrations of \cite[Theorem~6.3]{SeriesIV} hold.
\end{theorem}
\begin{proof}
By P12 the first value can be computed in $W(B_{k+2})$.
Inserting the decreasing positive entries adds a horizontal
domino to each of the first $k+1$ rows of the staircase.
The last negative letter adds two boxes below the first
column. For $(k-1)a<b<ka$ use rank $k-1$ and
take $k+4$ beta numbers. The even
ones are $2j+4$ for $1\le j\le k$ together with $2,0$,
and the odd ones are $5,3$.
This gives two-quotient $((1^k),(1,1))$ and ordinary
$C$-label $((2),(k))$. For $ka<b<(k+1)a$ use rank $k$
and take $k+3$ numbers,
the even ones $2k+4,2k+2,\ldots,2$ and the odd one $1$.
The two-quotient is now $((1^{k+2}),\varnothing)$ and
the $C$-label is $(\varnothing,(k+2))$.
For the first character the diagonal terms and the
sorting term of~\eqref{eq:schur}, together with the
two mixed terms from $(2)$, give
$(\binom{k}{2}+2)a+2b$, including $k=1$. Among the
mixed terms from $(k)$ only $ka-b$ is positive.
For the second character the formula gives
$q_{k+1}a+\sum_{j=0}^{k+1}(ja-b)_+$.
Thus below and above $b=ka$ in the adjacent chambers
we obtain $(q_k+2)a+b$ and $(q_{k+1}+k+1)a-b$,
respectively. This proves the first formula in~\eqref{eq:peak} off the
wall. The value on the wall follows by
\cite[Theorem~4.5]{SeriesII}.

The element $v_0$ is longest in the standard parabolic
of type $A_{k+1}\times A_1$ on simple indices
$1,\ldots,k+1,k+3$. Its value is $H_k a$. Apply
Corollary~\ref{cor:parobs}. The arrangements and
filtrations follow from Theorems~\ref{th:free}
and~\cite[Theorem~6.3]{SeriesIV} and the finite list of factor values.
\end{proof}

\begin{proposition}\label{prop:flat}
For $k\ge2$ let $D$ be the right wall cell of $v_0$ in
$W(B_n)$. Then
\begin{equation}\label{eq:flat}
    \ba_L(d)=H_k a\qquad
    (d\in D,\quad (k-1)a<b<(k+1)a).
\end{equation}
\end{proposition}
\begin{proof}
At rank $k-1$ the insertion shape of $v_0$ is obtained
from the staircase $\delta_{k-1}$ by adding two boxes to
each of rows $1,\ldots,k+2$, then two more to each of
rows $1,2$ and $2(n-k-4)$ more to row one. In rows
$i\le k-1$ every row end has coordinate sum congruent
to $k$ modulo two. Below them the last row ends at
$(k+2,2)$, and when $k=2$ the additional end at
$(2,4)$ also has even coordinate sum. There is no
removable variable corner. By Section~\ref{sub:dom}
$D$ is one rank-$(k-1)$ insertion fibre. Its character
is irreducible by the finite filtration from this
side and the off-wall character formula. The filtration
from the other side must then have a single chamber cell
as well. Use $v_0$ on both sides to get~\eqref{eq:flat}.
\end{proof}

\begin{example}\label{ex:fiveslopes}
For the incidence of rank-zero and rank-one domino
tableaux at the equal-parameter wall compare the
molecule calculation in \cite[Theorem~11.5]{ZMolecules}.
Here we need the values on the two sides of that wall.
For $k=1$ and $n=5$ we have $u=[2,1,-3,4,5]$ and
$v_0=[3,2,1,5,4]$. The insertion shapes of $v_0$ at
ranks zero and one are $(4,4,2)$ and $(5,4,2)$, with
$C$-labels $((1,1),(2,1))$ and $((1),(2,2))$.
The first shape has one removable variable corner,
at $(2,4)$. At most one noncore open cycle is available,
so the wall cell contains at most two rank-zero
fibres by \cite[Proposition~3.1]{TangDomino}. The two
different displayed labels both occur, by the finite
filtration, so they give the entire character.
For $a=3$ and $b\in\{2,3,4\}$ the constituent values
in the order of the labels above are $12+(b-3)_+$ and
$12+(3-b)_+$ by~\eqref{eq:schur}. Their minimum stays
at $12$ while $\ba_L(u)=12-|b-3|$.
The two character dimensions are $20,10$, by the
bipartition dimension formula. This gives a wall cell
of size $30$.
\end{example}

\begin{example}\label{ex:peak}
In $W(B_6)*\langle z\rangle$ take $k=2$, $a=c=2$. Here
$u=[3,2,1,-4,5,6]$ and $v_0=[4,3,2,1,6,5]$.
As $b$ runs
from $3$ to $5$, the two finite syllables have the values
in Figure~\ref{fig:peak}. At $b=4$ both are $14$. On
both sides the entire third-syllable cell has value $14$,
and the first syllable has value $13$ at the two displayed
neighbouring integers.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.95cm,y=1.09cm,>=Stealth,font=\small]
\draw[->] (-1.45,-.42) -- (1.62,-.42) node[right] {$b$};
\draw[->] (-1.45,-.42) -- (-1.45,1.56) node[above] {$\ba$};
\foreach \x/\y in {-1/3,0/4,1/5}
  \draw (\x,-.42) -- (\x,-.48) node[below] {$\y$};
\foreach \x/\y in {0/13,1/14}
  \draw (-1.45,\x) -- (-1.50,\x) node[left] {$\y$};
\draw[densely dotted] (0,-.42) -- (0,1.38);
\draw[thick] (-1.25,-.25) -- (0,1) -- (1.25,-.25);
\draw[thick,dashed] (-1.25,1) -- (1.25,1);
\foreach \x/\y in {-1/0,0/1,1/0}
   \fill (\x,\y) circle (1.5pt);
\node[above] at (.84,1.01) {$d\in D$};
\node[right] at (.79,.36) {$u$};
\end{tikzpicture}
\caption{Two finite values at a positive wall. The first
maximum in $u z d$ occurs at $u$ only on the wall.}
\label{fig:peak}
\end{figure}
\end{example}

\subsection{Preservation of two-sided generation}\label{sub:freejoin}

The preceding examples concern one-sided cells. To handle
both actions we use the comparison of the two perturbations
in \cite[\S~3.3]{SeriesX}.

\begin{theorem}\leavevmode\label{th:freejoin}
Under the hypotheses of Section~\ref{sub:comparison},
if two-sided generation holds at $X_i$ in every vertex
group, it holds at $X$ in their graph product. This holds
also on the positive domain with only the positive
hypotheses.
\end{theorem}
\begin{proof}
Write $\equiv$ for the join of the incident two-sided
relations and translations on both sides. In a word whose
syllables form a clique we can move any syllable of
positive primary value within its vertex two-sided wall
cell by $\equiv$. Indeed each such syllable is initial
and terminal, so all the vertex join moves lift as in
Section~\ref{sub:comparison}. We prove that all the
positive maxima of an arbitrary word, viewed as clique
products, are equivalent under $\equiv$.

\smallskip
\noindent\emph{Reduction to two maxima.}
Suppose otherwise, choosing a word $w$ of smallest
syllable count with two inequivalent positive maxima.
Write $A,B$ for the first and last positive maxima.
Every positive maximum is in the upward closure of $A$
and the downward closure of $B$ by
Lemma~\ref{lem:extreme}. Both closures must be the
entire word, since each can be placed as a syllable
suffix or prefix and retains all the positive maxima.
Thus $A$ comprises exactly the initial occurrences and
$B$ exactly the terminal ones. There can be no third
positive maximum $F$. Its downward closure would be a
proper prefix containing $A,F$, and its upward closure
a proper suffix containing $F,B$. Minimality would join
$A$ to $F$ and $F$ to $B$, and similarly for every
other maximum. We conclude that $A,B$ are distinct
and inequivalent. Neither can be extended by a zero
occurrence since each of the two closures above is full.

At every incident positive chamber the possible maximizing
antichains of $w$ are therefore precisely among $A,B$,
by projection. If $A$ attains the chamber maximum,
$w\equiv A$ by the chamber right relation. If $B$
attains it, $w\equiv B$ by the chamber left relation.
Consequently one of the two must prevail strictly in
every incident chamber. The vectors of primary contributions
to $A,B$, with one coordinate per vertex and zeros at
missing vertices, must coincide. Otherwise their sums
are equal but each has a larger coordinate somewhere.
Increasing the corresponding vertex weights proportionally
in a secondary direction and breaking ties makes either
one prevail.

\smallskip
\noindent\emph{Varying one vertex.}
The two cliques now have the same vertices and the same
positive values there. We may vary the syllables at both
ends within those prescribed primary values. The heap
and the two possible maxima remain the same. At a shared
occurrence make just one change. To connect the two
original clique products it suffices to prove the following
for each vertex $i$ occurring at distinct positions in
$A,B$. Fix arbitrary identical choices at the two ends
for every other vertex. Vary the $i$-syllables at the
two ends independently, denoting them by $u,v$, of
common primary vertex value $e$. We show that all the
resulting clique products are joined. One may then change
the original clique product one vertex at a time.

The join class of such a clique product depends only on
the vertex two-sided wall cell of its $i$-syllable.
Suppose $C,D$ are two such cells with different classes.
For $u\in C,v\in D$ the comparison
\begin{equation}\label{eq:bothorders}
               \ba_{Y_i}(u)\quad\text{versus}\quad\ba_{Y_i}(v)
\end{equation}
must be strict in a fixed direction throughout all incident
positive chambers. Otherwise the word with these two ends
joins the two clique products. The other contributions
cancel, and every vertex chamber direction extends to an
ambient one. For fixed $v$ the direction is unchanged
along every vertex left join move on $u$, since that
move lifts at the initial syllable of the word. A reversal
would again join the two clique products. It is also
unchanged along a vertex right join move, by inversion
of $u$, which preserves its values and its two-sided
cell and interchanges the moves. Use the vertex two-sided
generation hypothesis. The vertex two-sided join is
generated by the two one-sided joins by {\rm(H1)}.
Thus the direction is fixed throughout $C$ for fixed $v$.
Using the terminal syllable gives the analogous conclusion
for $D$.

\smallskip
\noindent\emph{Incomparability.}
Partially order the vertex two-sided cells at $e$ by
strict domination, requiring the same strict comparison
for all representatives and all incident positive chamber
weights. Incomparable cells give equivalent clique
products by the preceding paragraph. Their incomparability
graph is connected. Otherwise the components are totally
ordered. Indeed a cell outside a component compares with
every member of it, and the direction cannot change across
an incomparability edge. There are finitely many components
since already one chamber weight has only finitely many
values. Let $I$ be the union of the cells of the highest
component and $J$ the union of the others.

Choose a generic direction $\eta$ for the vertex group.
The weights $(X_i,\eta)$ and $(X_i,-\eta)$ lie in incident
chambers. Sign changes on the coordinates vanishing at
$X_i$ put both in positive chambers without changing any
value. Therefore $I$ has strictly larger values than $J$
in both orders. In the common secondary lattice these are
precisely the two inequalities~\cite[(3.3)]{SeriesX}.
\cite[Theorem~3.8]{SeriesX} excludes them. This proves
connectivity and joins all the clique products in question,
a contradiction to the choice of $w$.

Finally any word of positive primary value is joined to
a positive maximum. Choose a chamber maximum, place it
consecutively, and delete the suffix and prefix by the
chamber right and left relations. Its zero-primary
syllables can be removed by translations. Thus the word
is joined to all its positive maxima by what we have
proved. Words in the same wall right cell have first
positive maxima with corresponding syllables in the same
vertex right cells, so these words are joined. Use the
last positive maxima for the left cells. These two
relations generate the wall two-sided cells. At value
zero use translations. The other inclusion is refinement.
\end{proof}

\begin{corollary}\label{cor:closure}
Start with finite factors, systems satisfying
\eqref{eq:smallpar}, and systems of spherical rank at
most three. In every system obtained by finitely many graph
products of these, A{\rm(a)}, refinement, two-sided
generation and the integral filtrations hold.
\end{corollary}
\begin{proof}
For the starting systems use Section~\ref{sub:affinput},
Theorem~\ref{th:RA}, \cite[Theorem~8.30 and
Corollary~8.31]{SeriesVII} and \cite[Theorem~4.1]{SeriesX}.
These cover in particular the earlier cases of
\cite[Theorems~4.1 and~7.3]{SeriesVI} and
\cite[Corollary~4.1]{SeriesIX}. Apply
Theorems~\ref{th:free} and~\ref{th:freejoin},
Proposition~\ref{prop:cross} and \cite[Theorem~6.3]{SeriesIV}
at each step.
\end{proof}

\section{Free products of finite Coxeter groups}\label{sec:finitefree}

We now classify both versions of generation for a free
product of two or more nontrivial finite Coxeter groups.
A factor $W_i$ can itself be reducible. An irreducible
component in this section refers to such a factor's
ordinary direct product decomposition.

\begin{theorem}\label{th:finitefree}
Consider a free product of finitely many finite Coxeter
groups with at least two nontrivial factors. Use independent
variables on its conjugacy classes of simple reflections.
Then the following hold.
\begin{enumerate}
\item There is a finite complete arrangement with constant
partitions, refinement and two-sided generation at every
weight. The integral filtrations of \cite[Theorem~6.3]{SeriesIV}
hold for any complete arrangement with constant partitions.
\item On the strictly positive domain the two one-sided
generation formulas hold everywhere if and only if no
component has type $B_n$ with $n\ge5$.
\item On the full parameter space Conjecture~A holds if
and only if there is no component of type $F_4$ or of
type $B_n$ with $n\ge4$. In these cases B holds for the
essential arrangement.
\end{enumerate}
\end{theorem}

\subsection{Reduction to one component}\label{sub:reducecomp}

The arrangement and refinement follow from the free
product formula and the finite list of values in the
factors. \cite[Theorem~6.3]{SeriesIV} gives the module statement
for any complete arrangement with constant partitions.

For the one-sided criterion compare $u,D$ as in
Theorem~\ref{th:freecriterion}. In a product of finite
components both values are sums of the component values.
If the component values differ anywhere, increase the
weights proportionally in a component where $u$ has larger
value. A generic tie-breaking perturbation then gives
the required strict inequality. If the values match in
every component, it suffices to achieve the comparison
in each component separately. The directions can be
chosen independently, with a final generic choice on the
whole space. A tie within a component's comparison chamber
is an identity of linear forms there. At component value
zero the right cell is the zero parabolic, so its identity
is an admissible representative of lifted value zero.
Conversely, a failure in one component gives failure in
the whole free product. Use the identity in the rest of
that factor, give its other components positive weights
and choose a positive simple weight in another free factor
below the common positive value $e$. If necessary pass to
a lexicographic extension, using $(0,1)<(e,0)$. This is
where the second nontrivial factor is used.

For a one-class component the comparison is immediate.
In an open positive chamber of a two-class component, two
linear forms tied at $X$ can be kept tied or ordered in
either prescribed direction, unless identical, when the
comparison is automatic. This leaves critical rays and axes.
In dihedral type the factor formulas or
\cite[Theorem~6.1]{SeriesVI} applied to
$I_2(2k)*A_1$ give the criterion since the obstruction cannot
occur in this diagram. On the $a=0$ axis of $B_n$ every
right cell at a fixed value contains the same set of
asymptotic shapes by Section~\ref{sub:syminput}, so the
comparison always holds.

\subsection{Derivatives on a critical ray}\label{sub:derivative}

Write a positive ray as $b=ka$ and hold $a$ fixed, using
$b=ka+\epsilon$ on the two sides. If a right wall cell $D$
has value $ha$, write
\begin{equation}\label{eq:UV}
 U_D=\max_{w\in D}\partial^- \ba(w),\qquad
 V_D=\min_{w\in D}\partial^+ \ba(w).
\end{equation}
The derivatives are the coefficients of $\epsilon$ in
$ha+\epsilon\,\partial^\pm\ba(w)$ for $\epsilon<0$
and $\epsilon>0$, respectively. On $b=0$ use just $V_D$.
They can be read from the wall constituents by
Section~\ref{sub:syminput}, using~\eqref{eq:bslopes}
in type $B$. These tests work for ordered
weights as well since comparisons at the ray and inside each
of the two adjacent comparison chambers use just the signs
of finitely many linear forms.

If~\eqref{eq:freecriterion} fails at a positive ray for
$u$ in a right cell $E$ and target cell $D$, then
\begin{equation}\label{eq:nesting}
                         U_E>U_D,\qquad V_E<V_D .
\end{equation}
Indeed on the lower side $\epsilon$ is negative and on the
upper side positive. At the axis failure is equivalent to
the existence of distinct minima $V_E,V_D$ at the same
value, since one may take $u$ attaining the lesser minimum.
We will use the inequality
\begin{equation}\label{eq:straddle}
                            U_D\ge V_D .
\end{equation}
We prove it for $B_n$ and $F_4$ below. It implies that
\eqref{eq:nesting} requires $U_E>V_E$.

\subsection{The classical factors}\label{sub:rowslope}

For the symbol in~\eqref{eq:rows} put
\[
             j(P,Q)=\#\{(x,y)\in P\times Q:x<y\}
                                 -\binom{N}{2}.
\]
By the pair-minimum formula the right derivative of that
label is $j(P,Q)$ and for $k>0$ its left derivative is
$j(P,Q)-d$. In fact on the positive side a mixed minimum
contributes one if $x<y$, on the negative side also if
$x=y$. The subtraction for the empty bipartition removes
$N$ equal pairs on the negative side. Within-row contributions
cancel.

In a wall character the spread of $j$ is at least $d$.
For the right derivative we use the count of larger entries
in \cite[\S2.7 and the proof of Lemma~8.4]{ZFinite}.
For the multiset $Z=P\sqcup Q$ the mixed count equals
\[
             \sum_{x\in P}\#\{z\in Z:z>x\}
                                     -\binom{N+k}{2}.
\]
Putting the smaller member of each pair in $P$ instead
of the larger raises the sum by at least one per pair.
This gives~\eqref{eq:straddle}.

\subsection{The exact rank at a prescribed positive ray}\label{sub:threshold}

\begin{proposition}\label{prop:threshold}
Fix $k\ge1$. In $W(B_n)*W(A_1)$ there exists a strictly
positive counterexample to one-sided generation on $b=ka$
if and only if $n\ge k+4$. More generally, in a finite
component $B_n$ with $n\le k+3$ the comparison with a
right cell in~\eqref{eq:freecriterion} always succeeds
on this ray.
\end{proposition}
\begin{proof}
Theorem~\ref{th:strict} proves existence. For the converse
we exclude~\eqref{eq:nesting}. In the notation of
Section~\ref{sub:syminput} take $N$ large. Record a multiset
of entries of the symbol in increasing order of its distinct
entries by a string of letters $S$ and $D$ for singles and
doubles. Also record the number of unused integers before
each distinct entry, starting at zero. We call each unused
integer in these positions a gap. A suffix beginning after
a gap has size $p$ when it contains $p$ entries counted
with multiplicity.

The least rank with $k+2d$ singles is $d(k+d)$. Indeed
put the $N-d$ doubles first and take consecutive integers
starting at zero. Subtract from their sum with multiplicities
the sums for the two empty rows in~\eqref{eq:rows}.
Each interchange $DS\mapsto SD$ raises the rank by one
and each gap by the size of its suffix. Hence $d\le1$
for $n\le k+3$. We will also use the corresponding changes
of height $h$, where the value is $ha$. The two changes
are respectively $1+p$ for $p$ entries \emph{after} the
interchanged pair and $\binom p2$ for a gap with suffix
size $p$. In fact the height is a sum of pairwise minima
with a fixed subtraction. The interchange moves one entry
up one unit with $1+p$ entries at or above its new position,
and the gap moves a whole suffix up one unit.

For $d=1$ the starting string is $D^{N-1}S^{k+2}$,
of rank $k+1$ and height $q_k$. For the latter assertion,
relative to the empty rows one copy of $N-1$ is moved to
$N+k$. Its minima with the $k$ larger entries increase
by $1,\ldots,k$. Write $i$ for the position of the single
in the shorter row $Q$, numbering singles from $0$.
If $m$ is the number of pairs $S$ before $D$ in the
string, and $t_i$ the number of doubles after that single,
then
\[
                         j_i=i+m-2t_i.
\]
Indeed the doubles in $Q$ contribute
$\binom{N-1}{2}+m-t_i$ to the mixed count and the single
contributes $N-1-t_i+i$. The only possible pairing in
a cell with its chosen two singles pairs consecutive
singles, so its extrema are
\[
                    (U_D,V_D)=(j_{i+1}-1,j_i).
\]
Thus a strict inequality $U_D>V_D$ requires an intervening
double.

The excess rank above $k+1$ is at most two. For $m=0$
there is no strict interval and gaps increase the height by at
most one. For $m=1$ the string ends in $SDS^{k+1}$. The sole
intervening double gives the strict interval $(-1,1)$ at height
$q_{k+1}+1$, and the only optional gap has suffix size one.
For $m=2$ the two interchanges give endings $S^2DS^k$ and
$SD^2S^{k+1}$ at heights $q_{k+2}$ and $q_{k+2}+3$.
The formula for $j_i$ gives the open intervals $(1,3)$
and $(-2,2)$ respectively. No gap is possible. In each case
only one pair of consecutive singles straddles any doubles.
The other pairs have equal extrema outside the interval, since
the $j_i$ are strictly increasing. These three heights are
distinct, so no second $d=1$ cell gives a nested target.

For $d=0$ the initial string $D^N S^k$ has rank and height zero
and the unique slope is $j=m\ge0$. The possible target integers
in the three intervals are therefore $0$, then $2$, then $0,1$.
At $j=0$ the suffix sizes are $1,\ldots,k$ and $k+2,k+4,\ldots$
up to the symbol size. No size $k+3$ occurs. Concentrating at
most $k+3$ units in parts of size at most $k+2$ gives height
at most $\binom{k+2}{2}=q_{k+1}$, since a part of size $p$
contributes $\binom p2$. For $j=1$ the interchange adds $k$
and at most $k+2$ units remain, giving the bound
$k+q_{k+1}=q_{k+2}-2$. For $j=2$ the second interchange adds
$k-1$ or $k+2$ and at most $k+1$ units remain, giving
$2k+2+q_k=q_{k+2}-1$. None reaches the required height. This excludes~\eqref{eq:nesting}.
\end{proof}

\begin{example}\label{ex:threshold}
On $b=3a$ the source heights in the proof of Proposition~\ref{prop:threshold} are
$11,15,18$. In $B_6$ a target of slope zero has height
at most $10$. In $B_7$ the longest element in
$A_4\times A_1$ has height $11$ and constant value $11a$
as $b$ varies. It supplies the target for
Theorem~\ref{th:strict}.
\end{example}

\subsection{The coordinate wall in type \texorpdfstring{$B$}{B}}
\label{sub:Baxis}

On the axis $b=0$ for $n=3$ each height specifies
a unique unordered bipartition. Indeed a bipartition of
three has either an empty part or sizes two and one.
By~\eqref{eq:schur} the first case gives heights $0,2,6$
and the second $1,3$, without repetition up to exchange.
Both orders occur in the induced cell. Thus the minimum
$V_D$ of~\eqref{eq:UV} depends only on the height. It is
$-1$ at height two, $-2$ at height six and zero otherwise.

For $n\ge4$ take instead
\[
                       u=s_1s_0s_1,\qquad v_0=s_1s_3 .
\]
At $b=0<a$ they have value $2a$. Indeed at $0<b<a$
the dihedral formula and P12 give $2a-b$ for $u$, while
$v_0$ is longest in $A_1\times A_1$ and has value $2a$.
Project to the axis. Corollary~\ref{cor:parobs} now gives
failure whenever there is a simple generator of weight
less than $2a$ in another free factor and the other
components are assigned positive weights. For a reducible
factor we take the identity in its remaining components.

\subsection{The exceptional factor}\label{sub:exceptional}

For $F_4$ write $a,a,b,b$ along the diagram. Up to reversal
the positive critical rays are $b=a$ and $b=2a$.
For each cell character use the smallest slope above the
ray and the largest below it as in~\eqref{eq:UV}.
At equality diagram reversal $\theta$ gives
$U_D=h-V_{\theta D}$ by homogeneity. For example the
five supports at height four in Section~\ref{sub:syminput}
have upper-side minima $3,-1,2,3,1$ in that order.
Reversal interchanges the first two by their mixed linear
characters. It fixes the third, the only one containing $4_1$
of leading Schur coefficient eight among the four-dimensional
labels here. It interchanges the last two by their common
labels with the first two.
The only intervals of positive length at this height
are $[-1,1]$ and $[3,5]$, and the point intervals are
at $1,2,3$. At the remaining heights on both rays all
intervals are points except at height thirteen on
$b=a$ and height fifteen on $b=2a$. In each exception
the nondegenerate intervals are $[2,6]$ and $[7,11]$
or $[3,5]$ and $[7,11]$, respectively. The only
additional point at these heights is $6$ on $b=2a$.
To reproduce the comparison, use the label slopes from
\cite[Table~1]{Giso} on the supports of Section~\ref{sub:syminput}.
For instance at height fifteen on $b=2a$ the successive slopes
below and above the wall for $1_2,2_2,8_4,9_4$ are
$(11,12),(2,3),(6,7),(5,6)$. Taking the maximum below and
minimum above on each pair gives the asserted intervals.

For $b=a$ one also needs the reversal on the two-dimensional
labels at height one. For $b>2a$, $2_3$ has value $a$, so its
cell lies in the first $A_2$ by the factor bound in {\rm(H1)}.
The last two canonical generators act by zero on it, since their
outputs have left descents of weight $b$. In the dagger convention
this label is inflated from the first $A_2$ quotient. Its reversal
is different and must be $2_1$, the other two-dimensional label
at height one. Sign twists give the corresponding exchange at
height thirteen. At heights three and nine the two longest
elements of the end parabolics of types $A_2$ and $B_3$ give
the exchanges directly. Their values are $3a,3b$ and
$6a+3b,3a+6b$ respectively, and each lies in a cell with a
single constituent at equality. This gives~\eqref{eq:straddle}
and excludes~\eqref{eq:nesting} on either ray.

On the axis take $a=0<b$ by symmetry.
To see one-sided failure directly, number the generators
$1,2,3,4$ in order and write strings of indices for words.
Take
\[
                        u=321323,\qquad v_0=343 .
\]
Their values for $b>2a>0$ are $3b-3a$ and $3b$,
respectively. The second is a parabolic longest-element
value. For the first, in the $B_3$ parabolic with simple
indices $3,2,1$ starting at the exceptional end, $u$ is
the signed permutation $[-3,-2,-1]$. It is the element
$a_3$ in \cite[Proposition~2.5 and Corollary~2.6]{BonnafeAsym}.
We may use $2a<b<3a$ since the chamber continues
throughout $b>2a$. At rank two the three decreasing
absolute values add vertical dominoes successively to
the first three columns. The shape $(3,3,2,1)$ has
beta numbers $7,6,4,2,0$, hence two-quotient
$(\varnothing,(3))$ and $C$-label $((1,1,1),\varnothing)$.
Formula~\eqref{eq:asymB} gives $3b-3a$.
Parabolic restriction and projection to $a=0$ give the
common value $3b$, and
Corollary~\ref{cor:parobs} applies with an outside generator
of weight less than $3b$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:finitefree}]
Two-sided generation follows from Theorem~\ref{th:freejoin}
and the finite case. For $B_n$ the smallest possible positive
ratio with an obstruction is $b/a=1$. By
Proposition~\ref{prop:threshold} the first rank with such
a failure is five. The coordinate example in
Section~\ref{sub:Baxis} lowers the threshold to four on
the full space. For $F_4$ only the coordinate walls can
obstruct generation. Together with the reduction to
components and Theorem~\ref{th:freecriterion} these prove
the two exact classifications. \cite[Corollary~6.4]{SeriesIV}
gives B for the essential arrangement whenever A holds.
\end{proof}

\begin{example}\label{ex:threefree}
In the free product $W(B_3)*W(B_3)$, A holds on the
whole space. For $W(B_4)*W(A_2)$ and $W(F_4)*W(A_1)$
it holds on the positive domain and fails on a coordinate
wall. In $W(B_5)*W(A_1)$ it already fails at positive
weights. All four groups have the full two-sided join and
the integral filtrations for every incident chamber of
the comparison arrangement.
\end{example}

\section{Classification for graph products}\label{sec:trees}

The comparison in Theorem~\ref{th:freecriterion} can be
used repeatedly, including when some of the original
factors are infinite. We first separate it from the
condition on the outside generator.

\subsection{A comparison at one weight}\label{sub:compweight}

Under the hypotheses of Section~\ref{sub:comparison} for
a single group $W$, let $\mathcal Q(W,X)$ mean the
following. For each $e>0$, each $u$ of value $e$ and
each right $X$-cell $D$ of value $e$ there exist $d\in D$
and an incident positive chamber with
\begin{equation}\label{eq:Q}
                        \ba_Y(u)\ge\ba_Y(d)
\end{equation}
at the lift $Y=(X,Y')$ of a point $Y'$ of that chamber.
Here $X$ is nonnegative. We may and do compare all value
forms as in Section~\ref{sub:comparison}. Refining this
arrangement does not affect the condition. A strict
comparison persists and equality of the compared forms
on an open chamber is an identity. Write $\mathcal Q(W)$
for the assertion at all weights in the domain under
consideration, either nonnegative or positive.

\begin{proposition}\label{prop:Qprod}
In a graph product, $\mathcal Q(W,X)$ holds if and only
if $\mathcal Q(W_i,X_i)$ holds for every vertex group.
In a free product the equivalence also holds separately
at each $e>0$.
\end{proposition}
\begin{proof}
If comparison fails in one group, use the same $u$ in
the product and the ambient right $X$-cell through a
member of the given vertex cell $D$. Its first positive
maximum is a single initial syllable from $D$, by
Theorem~\ref{th:free}. Thus its members at any finer
weight have value at least that of some member of $D$.
The value of $u$ is unchanged on passage to the product.
This proves necessity.

For sufficiency let $A$ be any positive maximum of $u$.
For the target right cell choose a representative $pB$
ending at its first positive maximum, retaining just the
strict predecessors and $B$. This is possible by
Theorem~\ref{th:free}. The only maximizing antichain
of $pB$ at $X$ is $B$. Indeed the downward closure
of another positive maximum would have to contain
$B$, hence all of $pB$, and no additional zero occurrence
is incomparable with $B$. Consequently every incident
lift still measures $pB$ by $B$ alone. This remains true
after changing its syllables within their vertex right
cells.

The primary contributions at the individual vertices of
$A,B$ sum to the same number. If the two vectors differ,
increase the weights proportionally in a vertex where
$A$ contributes more and break ties generically. This
makes $A$ strictly larger than $B$. If the contributions
agree, use $\mathcal Q(W_i,X_i)$ at each occupied vertex
to choose a replacement in the vertex right cell of $B$
and a direction giving the desired comparison. Use the
directions independently and break remaining ties
generically. The comparisons persist since equality
within an open comparison chamber is an identity.
The resulting clique $B'$ gives a member $pB'$ of the
target cell and $\ba_Y(u)\ge\alpha_Y(A)\ge\alpha_Y(B')$.
In a free product all occupied vertices in the second
case have value $e$, giving the final assertion.
\end{proof}

\begin{corollary}\label{cor:Qfree}
On the full or strictly positive domain a graph product
satisfies A if and only if every vertex group satisfies
A and every vertex $i$ with some distinct nonadjacent
vertex satisfies $\mathcal Q(W_i)$.
\end{corollary}
\begin{proof}
Suppose the product satisfies A. Vertex generation is
necessary by Theorem~\ref{th:terminal}, and constancy by
Proposition~\ref{prop:cross}. If comparison fails in
$W_i$, take the corresponding $u,D$ of value $e>0$
and a simple letter $z$ at a distinct nonadjacent
vertex. Its value can be chosen positive and below $e$,
if necessary in a further infinitesimal coordinate.
In the word $u z d$ for $d\in D$ the heap is a chain.
The same obstruction as in Theorem~\ref{th:freecriterion}
violates the terminal test, regardless of the remaining
weights.

For sufficiency take a word $pB$ as in~\eqref{eq:terminal}
and choose a positive maximum $A$ in a proper prefix.
If the contributions by vertex differ, the proportional
perturbation just used makes $A$ strictly larger than $B$.
The chamber maximum then omits a terminal occurrence.
Otherwise the vertices and contributions agree.
Keep common occurrences fixed. Where the occurrences
differ, normality forces a distinct nonadjacent vertex
between the two copies. Thus $\mathcal Q(W_i)$ applies
there. Replace the corresponding syllables of $B$ as
in Proposition~\ref{prop:Qprod} to obtain
$\alpha_Y(A)\ge\alpha_Y(B')$. Here $A$ itself has
remained unchanged. If $B'$ is a chamber maximum, $A$
is one too. If not, a chamber maximum necessarily
omits a terminal occurrence. This proves the test in
both cases. Inversion and Theorem~\ref{th:freejoin}
complete the proof.
\end{proof}

\begin{example}\label{ex:graphfive}
Use again the path $1,2,3,4$ as commutation graph. Take
$W_2=W(B_5)$ and the other three groups of type $A_1$.
At the equal positive type $B$ wall of
Example~\ref{ex:fiveslopes}, take the weight of the
fourth vertex $z$ below the common wall value there.
For the two elements $u,v_0$ in that example the prefix
$u z v_0$ violates the test. Every extension of the
prefix with $v_0$ replaced in its vertex right cell
stays in the separating set of
Theorem~\ref{th:terminal}. This works for arbitrary
positive weights on the first and third vertices.
If instead the second vertex is joined to every
other vertex, it is a direct factor. In that case
the full graph product satisfies A by the finite
and right-angled results.
\end{example}

\subsection{A test using the factors of a reduced word}\label{sub:Qshort}

\begin{proposition}\label{prop:Qshort}
Suppose every spherical subset has size at most three.
Then $\mathcal Q(W,X)$ holds if and only if
$\mathcal H_X=\varnothing$. In particular the pointwise
test is finite, and the two diagram tests in
Section~\ref{sub:threefreeclass} characterize $\mathcal Q(W)$
on their respective domains without requiring
\eqref{eq:threeexterior}.

If every spherical subset has size at most two, failure
at $X$ is equivalent to the configuration
\[
  X(i)=0<X(s),\qquad \bar s=\bar p=\bar q,\qquad
  m_{si}=2k,\qquad m_{pq}=k,\qquad k\ge2
\]
of \cite[(6.1)]{SeriesVI}. In this case $s$ may coincide
with $p$ or $q$. In particular $\mathcal Q$ holds
throughout the positive domain in dimension two.
\end{proposition}
\begin{proof}
Take two right $X$-cells $D,R$ of the same positive value.
For the comparison from $u\in D$ to the target $R$,
Section~\ref{sub:prior} shows that the condition
\[
       \mu_R(\theta)\le\mu_D(\theta)
                  \quad\text{for some regular }\theta
\]
is sufficient for every $u$. Indeed a minimizer in $R$
has second coordinate at most that of $u$. It is also
necessary. Apply~\eqref{eq:Q} to a single $u$ attaining
$\mu_D$ in every direction, as provided by
\cite[Proposition~5.10]{SeriesX}. We may take a common
refinement of the two comparison arrangements, since the
compared value forms are ordered on each open chamber.
Changing signs on zero coordinates does not alter the
absolute lifted weights. Thus the test with all incident
chambers agrees with the positive-chamber test.

Every ambient row has the minimum function of a row in
a spherical parabolic \cite[Theorem~5.4]{SeriesX}.
Conversely each such intrinsic row gives the same
minimum on its containing ambient row by
\cite[(5.9)]{SeriesX}. The displayed comparisons are
therefore exactly the second finite test of
Section~\ref{sub:prior}, proving the equivalence by
\cite[Corollary~5.17]{SeriesX}. For the assertion over
a whole domain, the proof of
Theorem~\ref{th:threefreeclass} identifies the possible
proper containments and the weights realizing them
before using the exterior letter.

In dimension two only a mixed $I_2(2k)$ can give a
nontrivial segment. Its centre is $k\bar s$ and its
radius is $k-1$ in direction $\bar i$. On this line
with this centre the only smaller possibility is the
point $\{k\bar s\}$. By the dihedral formula of
Section~\ref{sub:affinput} such a point requires
a longest word of exponent $k$ on two letters of
variable $\bar s$, including $k=2$ for a commuting pair.
Indeed a simple value or a coatom form
$j\bar t-(j-1)\bar r$ has coefficient sum one. For a
mixed pair the nonsingleton segment already accounts
for its largest primary value, and its other positive
minimum is a simple value. Conversely the indicated
longest element supplies the point. Explicitly take
$u=[s,i]_{2k-1}$ and the row of $w_{\{p,q\}}$. They
have primary value $kX(s)$ by parabolic restriction
and specialization. At a positive lift the first
value is $kY(s)-(k-1)Y(i)$ while every member of the
target row has value at least $kY(s)$ by
Section~\ref{sub:prefixobstruction}.
\end{proof}

The criterion for $\mathcal Q(W,X)$ is sufficient for
one-sided generation in this rank range, by the two
finite tests of Section~\ref{sub:prior}. It need not be
necessary for generation in $W$ itself, as
Example~\ref{ex:G2free} shows.

For systems of spherical rank at most three this also
gives a version of Corollary~\ref{cor:Qfree} using only
finite comparisons at the vertices with a nonneighbour.
On the domain in question each such vertex must pass
the corresponding diagram tests. Conversely, passing
them implies vertex generation by
\cite[Proposition~5.16 and Corollary~5.17]{SeriesX}.
Two-sided generation is supplied by
\cite[Theorem~4.1]{SeriesX}. A vertex adjacent to
every other vertex is a direct factor, for which one
still needs generation in that factor itself.

\begin{example}\label{ex:G2free}
In $\widetilde G_2$ take $m_{st}=3$, $m_{sr}=6$,
$m_{rt}=2$ and $X(r)=0$, $X(s)=X(t)=1$.
Conjecture~A holds by \cite[Corollary~4.1]{SeriesIX},
but $\mathcal Q$ fails. In the free product with
$\langle z\rangle$ take $X(z)=1$. The wall right cell
contains both $srsrs$ and $srsrs\,z\,sts$, which the
join separates. Thus the affine exception in
\cite[(4.1)]{SeriesIX} disappears on adjoining just
one free generator.
\end{example}

\subsection{Classification by the original factors}\label{sub:treeclass}

Consider a finite expression built by graph products, with
nontrivial vertex groups. Call the initial groups the leaves.
Equivalently, this is a single graph product on the leaves.
At a substitution connect every vertex of one substituted
graph to every vertex of another exactly when their parent
vertices are adjacent. This gives the same Coxeter matrix.
Two different leaves are said to commute if every cross
exponent between them is two.

\begin{theorem}\label{th:tree}
Take as leaves any of the following groups.
\begin{enumerate}
\item Irreducible finite groups.
\item Systems satisfying~\eqref{eq:smallpar}.
\item Infinite systems in which every finite standard
parabolic has rank at most two.
\end{enumerate}
Use independent parameters on the simple conjugacy classes of
the resulting graph product, as in Section~\ref{sub:comparison}. In particular no parameters of distinct leaves are identified.
Every finite expression as above satisfies A{\rm(a)},
refinement, two-sided generation and the integral filtration
assertion for every incident chamber.

On the strictly positive domain A holds if and only if
each leaf $B_n$ with $n\ge5$ commutes with all the other
leaves.

On the full domain A holds if and only if both of the
following conditions hold.
\begin{enumerate}
\item Every leaf satisfies A. Equivalently, a leaf in
{\rm(3)} either admits no configuration~\cite[(6.1)]{SeriesVI}
for any union of zero classes or is of type $\widetilde G_2$.
\item Every leaf of type $B_n$ with $n\ge4$, $F_4$ or
$\widetilde G_2$ commutes with all the other leaves.
\end{enumerate}
Whenever A holds, B holds for the essential arrangement.
\end{theorem}
\begin{proof}
The uniform assertions are Corollary~\ref{cor:closure}.
Apply Corollary~\ref{cor:Qfree} on the graph of leaves.
Besides A for all leaves, one needs precisely $\mathcal Q$
for each leaf having a distinct nonadjacent vertex.
Both the proportional perturbations at different vertices and
the choice of an outside letter of smaller weight in that
corollary use the independence of the leaf parameters.

For a finite leaf the test for $\mathcal Q$ is given by
Theorem~\ref{th:finitefree} applied to its free product
with $A_1$. A leaf satisfying~\eqref{eq:smallpar} passes the
test since its free product with $A_1$ still satisfies
\eqref{eq:smallpar}, so Theorem~\ref{th:RA} applies.
For {\rm(3)}, \cite[Theorems~4.1 and~7.3]{SeriesVI}
give the assertions common to all leaves. By
\cite[Corollary~7.7]{SeriesVI}, a leaf in this family
satisfying A can have an obstruction only in type
$\widetilde G_2$. By Proposition~\ref{prop:Qshort} it
then fails $\mathcal Q$ on a coordinate face, as in
Example~\ref{ex:G2free}. Every other leaf in {\rm(3)}
satisfying A passes the comparison at every weight.
All leaves in {\rm(3)} pass it at positive weights.
For a reducible finite vertex, split it into its
irreducible components, connecting them to each other
and to all the former neighbours. Each component has
a nonneighbour exactly when the original vertex did.
This gives the graph-product assertion of
Theorem~\ref{xi:overview}. Finally use \cite[Corollary~6.4]{SeriesIV}.
\end{proof}

\noindent
The classification concerns graph products, whose cross
exponents are all two or all infinite for each pair of
different leaves. It does not assert a one-sided classification
for visual trees with overlapping vertex parabolics, or for
graph products in which distinct leaf parameters are identified.
For the two-sided assertion under identifications, see
Theorems~\ref{th:visfin} and~\ref{th:visgraph}, with their
respective hypotheses.

\roomfor{9}
\begin{example}\label{ex:trees}
Consider the two expressions
\[
 W(B_5)\times\big(W(A_1)*W(\widetilde C_2)\big),\qquad
 \big(W(B_5)\times W(A_1)\big)*W(\widetilde C_2).
\]
The first satisfies A on the full space. In the second
the $B_5$ comparison is tested at the last operation,
and one-sided generation fails even on the positive
domain. In both cases the two-sided formula and the
filtrations hold at all weights.
\end{example}

\subsection{Finite factors and paths inside a cell}\label{sub:graphconnect}

We return to the finite-factor assertion {\rm(C1)} and
the connectedness assertion {\rm(C2)} in
Section~\ref{sub:vconnect}. We use the same definitions
for nonnegative ordered weights. Thus {\rm(C1)} means
$\ba_L(w)=m_L(w)$ in~\eqref{eq:Gmax}, with the values
of the factors taken in their finite parabolics.
By inversion we may use right cells and simple right
steps in {\rm(C2)}.

\begin{theorem}\label{th:graphconnect}
In a graph product at any weight for which
Theorem~\ref{th:free} applies, each assertion holds
if and only if it holds in every vertex group.
\end{theorem}
\begin{proof}
For every finite parabolic factor $d$ of $w$,
\[
              \ba_{L|_K}(d)\le\ba_L(d)\le\ba_L(w)
\]
by inclusion of products and the factor comparison.
If $w\in W_i$, each such factor lies in $W_i$, by
the word property. In a finite standard parabolic
the occupied vertices form a clique, so the parabolic
splits as a direct product of the finite parabolics
in those vertices. Its value at $d\in W_i$ is therefore
just the value in the corresponding factor at $i$.
This proves necessity for {\rm(C1)}. Conversely, place
a maximizing antichain consecutively. In each of its
syllables choose a finite parabolic factor attaining
the syllable value. The syllables commute across
vertices, so the chosen factors can be brought
together, with the initial parts to the left and the
final parts to the right. Their product in the finite
direct product parabolic attains the required sum.

For {\rm(C2)} the zero cell is always connected by
its simple steps. At positive value, if the vertex
cells are connected, remove the suffix following the
first positive maximum and its strict predecessors,
one simple letter at a time. The whole path has
constant value. Between two such prefixes with the
same right data change one terminal maximum syllable
at a time, using a path inside its right vertex cell.
The syllable stays nonempty and may be placed last.
The right data are unchanged along each path.

For necessity start in a positive right vertex cell
in $W_i$. Every element of the ambient right cell
has an initial $i$-syllable in that vertex cell,
by its right data. Project a path to this syllable.
A simple right step leaves it unchanged unless the
syllable is also terminal and the step acts in $W_i$.
In that case it induces a simple right step on the
projection. Deletion of this positive initial syllable
is impossible in the given cell. This gives the
required path in the vertex group.

\end{proof}

The following more quantitative statement requires
no connectedness hypothesis. Write $\omega$ for the
maximum size of a clique in the graph on the initial
groups. In the next proposition take a graph product of
finite groups and two further kinds of vertices. At a
vertex of the first kind assume a uniform bound $b_i$ such
that every word has a prefix of length at most $b_i$ in
its right vertex cell. At a vertex of the second kind
each right cell has a shortest member which is a prefix
of all its members. In particular, we may
include any two-dimensional Coxeter system by
\cite[Corollary~7.2]{SeriesVI}. Put $b_i=\ell(w_{S_i})$
in a finite group and $b_i=0$ at vertices of
the second kind.

\begin{proposition}\label{prop:jumpbound}
At each weight covered by Theorem~\ref{th:free}, any
two right equivalent elements can be joined inside
their cell by simple right steps and at most $\omega$
additional steps. Each additional step replaces a
suffix in one vertex $i$ of length at most $b_i$
by another such suffix. The step stays inside a
single right vertex cell on these suffixes. All
elements along the path can be taken to have length
at most the larger of the two original lengths.
\end{proposition}
\begin{proof}
Use the same deletions to the two prefixes as in
Theorem~\ref{th:graphconnect}. At each finite or
bounded-prefix vertex in the common first maximum shorten
the two syllables, if necessary, by truncating to
the prefixes supplied by the stipulated bound. These prefixes still have positive
value and belong to the given right vertex cell.
At every other vertex truncate both syllables to
the common shortest member. All truncations use
only simple steps at constant value and can be
made with the chosen syllable last. The shortened
prefixes differ only in an antichain of at most
$\omega$ syllables, now of the stated bounded
lengths. Replace the longer by the shorter first
at all vertices where the change decreases length,
then perform the remaining changes. Reverse the
truncations and deletions at the second endpoint.
This order of the changes gives the length bound.
At zero go through the identity.
\end{proof}

\begin{corollary}\label{cor:stepcomparison}
Suppose the formulas of Theorem~\ref{th:free} hold
at $X,Y$. The right partition at $X$ refines that
at $Y$ in the product if and only if this holds at
each vertex and for every $s\in S$ and $w\in W$
\begin{equation}\label{eq:stepcomparison}
  \ba_X(w)=\ba_X(ws)
      \quad\Longrightarrow\quad \ba_Y(w)=\ba_Y(ws).
\end{equation}
If {\rm(C2)} holds at $X$ the step test alone suffices.
\end{corollary}
\begin{proof}
A simple step of equal value is a right equivalence,
by the prefix comparison. This proves necessity,
including the vertex condition by restriction.
Every right equivalence at $X$ is a product of
such steps and changes of a terminal syllable
within a right vertex cell at $X_i$, by the right
data. The latter lift at $Y$ by the vertex
condition and the proof of Theorem~\ref{th:nfjoin}.
This gives sufficiency. Under {\rm(C2)} simple steps
already suffice.
\end{proof}

\begin{example}\label{ex:firstchange}
In the free product of two groups of order two take
$X(r)=X(s)=1$. The step $r\to rs$ has equal values.
It fails the test for any $Y$ with $Y(s)>Y(r)>0$.
With the opposite inequality use $s\to sr$. Thus
neither open half of the positive parameter plane
alone generates the wall on the right. The two
together do, since in any alternating word of
length at least two the last letter can be removed
at constant value in a chamber favouring the first.
\end{example}

\begin{example}\label{ex:ordersfree}
Consider the free product of $r\ge2$ groups of order
two at the common positive weight. The incident
chambers are the strict orders of the $r$ weights.
A subcollection suffices for one-sided generation
exactly when every pair occurs in both orders.
For necessity use the two-letter words $st$ and
$ts$ in Corollary~\ref{cor:testjoin}. For sufficiency
any word of length at least two admits a deletion
in an order favouring the penultimate letter over
the last. At least two chambers are needed. For
two to suffice their orders must be opposite, so
there are $r!/2$ such unordered pairs. For three
letters the three cyclic orders also give an
inclusion-minimal family.
\end{example}

\section{Right cells on vertex cosets}\label{sec:vtjoin}

Let $T$ be as in Section~\ref{sub:vtpre}, with every
$I_e$ spherical. We first take finite vertex groups $W_{D_v}$.
The same argument allows direct products of finite and affine
factors, provided their one-sided partitions are finite and
there are effective finite tests for these partitions and
the comparisons of their values. The intersection of two
consecutive vertex cosets is then still finite. The
two-sided theorem in Section~\ref{sec:visfin} will require
finite vertex groups. We record how the values and
right equivalences on an incoming edge determine
the right partition of the next vertex coset.

For each vertex group the integral hypothesis holds
on every zero set by Section~\ref{sub:affinput}.
Apply \cite[Theorem~4.1]{SeriesV} by induction on the
number of vertices, also on either side of any cut
of $T$. Thus we can use~\cite[(4.1)]{SeriesV}
and~\cite[(4.2)]{SeriesV} at every cut, taking absolute
weights after sign changes.

There is an effective finite list $\mathcal L_0$ of
integral weights representing all the possibilities
needed here. Indeed, take common sign tests for the
vertex partitions and for all comparisons of values
on their cells, including between different vertices.
Use Lemma~\ref{lem:sign} and the finite detectors on
representatives for the latter tests. For a subtree
the values are selected from the same lists, since
the initial intersection term in~\cite[(4.1)]{SeriesV}
is dominated by the first block when one exists.
Parabolic restriction supplies the intersection cells
and values. Thus the same tests fix the partitions
on $W$ by induction and~\cite[(4.2)]{SeriesV}. They give
a complete arrangement after adding the coordinates
and taking all sign images.

Root $\mathscr T$ at $W_{D_o}$ for some vertex $o$.
Call a vertex coset $V$ of type $v$ a child of $Y$
when the path from the root to $V$ ends in the edge
from $Y$ to $V$. For such an edge let $I=I_e$ and
take $B$ to be the side of the cut of $T$ containing
$v$. Write the edge coset as $pW_I$, $p\in W^I$.
Then
\begin{equation}\label{eq:vtshort}
                V=pW_{D_v},\qquad p\in W^B .
\end{equation}
Indeed the component of $\mathscr T$ containing $V$
after this edge is removed covers $pW_B$. To see this,
use the copies of the $v$-side of $T$ at the elements
$ph$, $h\in W_B$. Copies for consecutive elements
of a path in $pW_B$ by right simple steps share a
vertex carrying the letter of that step. Hence through
these copies one can reach a vertex containing any
$ph$ without using the removed edge. A reduced path
of simple steps from $1$ to $ph$ must therefore visit
$pW_I$ by Section~\ref{sub:vtpre}. Thus no $ph$ is
shorter than $p$, proving~\eqref{eq:vtshort}.

Put $D=D_v$. At $V$ use the local coordinate $h$
for $ph$, $h\in W_D$. The root uses $p=1$.
For each $X\in\mathcal L_0$, omit $X$ in the formulas
and record the values and right equivalences at an incoming edge
\begin{equation}\label{eq:vtedge}
  \big(\ba(pc)\big)_{c\in W_I},
       \qquad \big(pc\sim_R pc'\big)_{c,c'\in W_I}.
\end{equation}

\begin{lemma}\label{lem:vtlocal}
For $c=\pi_I(h)$ the value at a nonroot vertex is
\begin{equation}\label{eq:vtlevel}
             \ba(ph)=\max\{\ba(pc),\ba_D(h)\}.
\end{equation}
If $\ba_D(h)\le\ba(pc)$ use the right class of $pc$
in~\eqref{eq:vtedge}. In the strict reverse case use
the right class of $h$ in $W_D$, keeping the two
lists of classes disjoint. This gives exactly the
right partition restricted to $V$. At the root use
the intrinsic values and right classes.

Moreover $\sim_R$ on $W$ is generated by its
restrictions to the vertex cosets of $\mathscr T$.
\end{lemma}
\begin{proof}
Apply~\cite[(4.3)]{SeriesV} to $p\in W^B$ and $h\in W_B$,
and restrict from $W_B$ to $W_D$. In the first case
$pc$ is a prefix of $ph$ of equal value. In the
second case $h\notin W_I$ and the first maximum
has data $(p,B,[h]_{R,B})$. These data never occur
on $pW_I$. Indeed a nonempty normal form of $p$
ends in a representative on the opposite side,
and the initial $I$-term has its own type. The
right partition of $W_B$ restricts to that of $W_D$.

For generation apply \cite[Theorem~4.8]{SeriesV}. Every
$2$-spherical subset lies in some $D_v$ by
Section~\ref{sub:vtpre}. Thus each move in that
theorem lies in a vertex coset, including the
simple steps.
\end{proof}

For later use assign to $w\in W$ a finite label
$\lambda_X(w)$ at each $X$. At the root, and in
the strict reverse case in Lemma~\ref{lem:vtlocal},
use $(v,[h]_{LR,D})$. Otherwise copy $\lambda_X(pc)$
from the parent. On the edge itself the rule
always copies the previous label, so the result
is independent of the vertex containing $w$.
The lemma gives by induction, then by generation,
\begin{equation}\label{eq:vtcolour}
 w\sim_R^X w'\ \Longrightarrow\
 \lambda_X(w)=\lambda_X(w')\ \Longrightarrow\
 w\sim_{LR}^X w'.
\end{equation}
For the second implication, a new label is assigned
only when $ph\sim_L^X h$ by equality of values,
and copying retains two-sided equivalence.

\section{Two-sided generation on trees of finite parabolics}
\label{sec:visfin}

Consider a tree as in Section~\ref{sub:vtpre} with
all its vertex groups finite. An edge group need not
be a direct factor on either side. Parabolic induction
counts the elements whose path in the Bass--Serre tree
has two prescribed end cells and strictly smaller
intermediate values. A trace identity prevents all
comparisons on this set from having the same strict
direction. We shall see that a failure of two-sided
generation would force just such a direction.

\begin{theorem}\label{th:visfin}
For a finite visual tree as in Section~\ref{sub:vtpre},
with each vertex parabolic finite, two-sided generation
holds at every ordered weight. One may impose arbitrary
identifications among the simple weight variables, taking
incident chambers relative to the identified parameter
subspace and including translations by all zero-weight
simple generators on both sides.
In particular this applies to~\eqref{eq:visual}
with $W_A,W_B$ finite and any intersection.
\end{theorem}

We may take the primary weight $X$ nonnegative integral,
using sign changes first. Indeed the finite arrangement
of Section~\ref{sec:vtjoin} fixes the vertex partitions
and all comparisons of their values. Restrict it to the
specified variables and discard forms vanishing
identically there. Its facets have integral representatives
by Lemma~\ref{lem:sign}. For $Y$ we use the lifts $(X,\eta)$
with $\eta$ generic integral in those variables. These
supply all incident chambers. Use the absolute values
of the lifts on simple classes in computing partitions
and values. In each finite group the resulting one-sided
joins, with translations by the zero letters on that
side, give the one-sided $X$-partitions.
To see this, take one irreducible component at a time.
If its two classes use different variables, both sides of
each positive wall are available. If they use the same
variable and it is positive, there is no change. At
a single zero parameter use the coordinate case of
finite generation. If the component has identically
zero weight the translations alone suffice. Moves in one
component lift with all the others fixed by the direct
product rule.
We use here the finite results of
Section~\ref{sub:affinput}. The positive integral inputs
in arbitrary finite type include \cite[Theorem~4.1]{TangP}
in type $B$. For its unequal-parameter cell descriptions
we also use \cite{TangDomino}, as specified in
Section~\ref{sub:dom}. Zero parameters and general ordered
weights are treated by the crossed product and finite sign
transfer recalled above. All vertex groups in this
argument are finite as an additional vertex hypothesis.
The argument below concerns two-sided generation only.

We use ordinary character labels for the finite groups in
the $C$ convention of Section~\ref{sub:affinput}, and write
$\ba_X(\rho)$ for the value of the two-sided cell containing
the label $\rho$. A label belongs to a cell if it occurs
in its character. In particular, all constituents of a
one-sided cell have the value of that cell. For generic
parameters use the same labels by deformation. Write
$d_\rho=\rho(1)$ for the dimension.

\subsection{The finite labels on coordinate axes}\label{sub:visaxis}

For an irreducible finite factor with just one of its
two parameters positive, the positive system of
Section~\ref{sub:zero} has equal parameters. We call
the value divided by the positive parameter the height.
The ordinary character of a left cell $G\widetilde L$
is induced from that of $\widetilde L$ in the positive
system by \cite[Corollaries~2.13--2.14]{BonSemi} and
\eqref{eq:zero}. The same holds on the right. Every irreducible constituent of the restriction
of a label to the positive subgroup therefore has the
same height as the label. A twist by a linear character
trivial on the positive subgroup preserves the label
set of each two-sided cell and the multiplicities in
a one-sided cell.

\begin{lemma}\label{lem:visaxis}
In the following cases each height is a single two-sided
cell. If $h'$ denotes the height after twisting a label
of height $h$ by sign, $h-h'$ is strictly increasing in
$h$.
\begin{enumerate}
\item In $B_n$ at $a=0<b$ the heights are $0,\ldots,n$
and $h'=n-h$.
\item In $I_2(2m)$, $m\ge2$, with exactly one parameter positive
the heights are $0,1,m$ and $h'=m,1,0$, respectively.
\item In $F_4$ with exactly one parameter positive the
heights are $0,1,2,3,6,7,12$ and $h'$ lists them in
reverse order.
\end{enumerate}
\end{lemma}
\begin{proof}
The first positive group is a product of $n$ copies
of type $A_1$ permuted by the symmetric group. The
second is $I_2(m)$ with the two letters exchanged by
the zero letter. These give the first two assertions
by~\eqref{eq:zero}, using the two extreme linear
characters for the dihedral assertion. For $m=2$
use the exchange of the two middle singletons.

In $F_4$ take $b=0<a$ by reversal. The positive system
is $D_4$ with central letter $1$ and outer letters
$2,323,43234$ permuted by the group on $34$. Its
labels, up to the split of an equal pair, are the
unordered bipartitions of four in the dagger convention of~\eqref{eq:rows}. For the unordered pair $\{\lambda,\mu\}$ use
$\binom{4}{|\lambda|}f^\lambda f^\mu$ for the dimension,
taking two constituents of half this dimension if
$\lambda=\mu$. A computer calculation with the symbol formula
of Section~\ref{sub:syminput} at $k=0$ gives heights
$0,1,2,3,6,7,12$. The outer two pairs of heights have one
label each, of dimensions one at $0,12$ and four at $1,7$.
At $2,6$ there are three labels of dimension three, and at
$3$ the pairs $\{\varnothing,(2,2)\}$, $\{(1,1),(2)\}$ and
$\{(1),(2,1)\}$ have dimensions $2,6,8$ respectively. Sign transposes both
partitions up to order, by restriction from signed
permutations \cite[Ch.~5]{GP}. This reverses the
heights. At height three the two
pairings of the four single entries give cell characters
of dimensions $2+8$ and $6+8$. Thus this is a single
family. Explicitly the singles are $4,5,6,7$ for $N=6$
in~\eqref{eq:rows}, and one identifies the row exchanges
upon restriction from $B_4$.

For clarity the $F_4$-labels at a height can be read
from the column $b>2a$ in \cite[Table~1]{Giso} by
reversing the diagram and taking the coefficient of the
larger weight. This uses the finite filtration and
specialization of values to the axis. At heights two
and six the dimensions are $9,9$. On $D_4$ the two
unordered labels at height two are
$\{\varnothing,(3,1)\}$ and $\{(2),(2)\}$, the second
splitting into two. They therefore give three characters
of dimension three. Transposing gives the same dimensions
at height six. The restriction of
an irreducible representation to a normal subgroup is
supported on one orbit of labels with equal multiplicities,
since the group permutes the isotypic spaces transitively.
Each multiplicity here is at most two. Indeed the
dimension of the endomorphism algebra of an induced
irreducible is at most the index six by reciprocity and
restriction back to the normal subgroup. Thus each
nine-dimensional label restricts to the three distinct
labels of degree three. This proves transitivity at
both heights and finishes the proof by~\eqref{eq:zero}.
\end{proof}

\subsection{Central projections at a primary weight}
\label{sub:viscent}

Use independent units $z_j$ for the specified variables
and parameters $v^{X(j)}z_j$. Put $r=v^{-1}$.
For a finite parabolic $D$, denote its Schur elements
by $s_{D,\rho}$ and write $P_{D,\alpha}$ for the central
idempotent of the generic split algebra for the sum of the
labels in a two-sided $X$-cell $\alpha$. Write $P_{D,<e}$
for the sum of these idempotents at values less than $e$.
Use the splitting field $k$ of Section~\ref{sub:spchar}.
The characters take values over its real subfield generated
by the cosines there.

We give the degree argument also for zero parameters.
On setting all $z_j=1$, write $s_{X,\rho}$ for the
specialized Schur element. Then
\begin{equation}\label{eq:visschur}
   \deg_v s_{X,\rho}=2\ba_X(\rho),
   \qquad [v^{2\ba_X(\rho)}]s_{X,\rho}>0 .
\end{equation}
For positive parameters use Section~\ref{sub:affinput}
and trace orthogonality. With zero parameters write the
finite group under consideration as $\widetilde W\rtimes G$
as in Section~\ref{sub:zero}. In the crossed product
the sum of the diagonal entries of left multiplication
by $b$ on the free right $\widetilde{\HH}$-module in
the basis $T_g$, $g\in G$, is an element $t(b)$ of
$\widetilde{\HH}$. Its standard trace equals $|G|\tau(b)$.
Indeed a term of $b$ outside the identity group component
contributes nothing to the diagonal, and one in that
component contributes its conjugates. For a character
$\lambda$ of the positive algebra, $\lambda(t(b))$ is
the trace of $b$ on the induced module. Hence
\[
 \frac{1}{s_{X,\rho}}
    =\frac{1}{|G|}\sum_\lambda
         \frac{[\operatorname{Res}\rho:\lambda]}
              {\widetilde s_{X,\lambda}} .
\]
The multiplicities agree with those at augmentation
by deformation. Each label in this sum with nonzero
multiplicity has value $\ba_X(\rho)$ by~\eqref{eq:zero}
and induction of the cell characters. Thus the leading
terms add with positive coefficients, proving
\eqref{eq:visschur}.

The highest primary degree of $s_{D,\rho}$ before
setting $z_j=1$ is the same. Indeed choose a generic
integral direction $\eta$ positive on zero coordinates.
After $z_j=u^{\eta(j)}$ no distinct primary maximizing
monomials combine. Setting $v=u^M$ for sufficiently
large $M$ computes the degree at $MX+\eta$. The
positive character formula and finite filtration give
the leading term in $M$ as $2M\ba_X(\rho)$, by
specialization of values. For the corresponding limit of
character $\ba$-values see also \cite[(5.1)]{ZOrder}.
The coefficient of $M$
is also the highest primary degree of $s_{D,\rho}$.
Consequently the highest primary part evaluates to
a positive number at $z_j=1$ by~\eqref{eq:visschur}.

\begin{lemma}\label{lem:viscent}
All standard coefficients of $P_{D,\alpha}$ belong to
$k[z_j^{\pm1}:j]((r))$, the ring of formal Laurent
series in $r$ with coefficients Laurent polynomials in
the $z_j$.
\end{lemma}
\begin{proof}
First set every $z_j$ equal to $1$. We show that all the
projections are then defined over $\Z((r))$. Work down
the finite list of primary values. In the quotient by the
higher ideals the lattice on the vectors $r^e C_w$ with
$\ba_X(w)=e$ over $\Z[[r]]$ is an algebra with reduction
$J_X[e]$. In that reduction the identity on each two-sided
summand is the sum of the signed selectors in the summand.
Lift these idempotents by iterating $x\mapsto3x^2-2x^3$.
The new error is divisible by $(x^2-x)^2$, so the iterates
converge in the complete ring to an idempotent with the
same residue. Each lift $p$ is central
in the lattice $U$. Indeed in the unitization,
$pU(1-p)$ vanishes modulo $r$, hence is contained in
$rpU(1-p)$ by applying both projections once more.
Iteration gives zero. The other off-diagonal space
vanishes as well. The lifts are orthogonal since an
idempotent in $rU$ is zero. Their sum acts as identity
by the same reduction argument. The lift for one cell
can be performed within the span of that cell, which is
a summand algebra by the equal-value comparison.
After inverting $r$ each lift is also central in the
whole quotient. Indeed the level algebra is an ideal, so
$hp=php=ph$ for every $h$ in the quotient. Splitting
off its identity realizes the next quotient inside the
original algebra. Over the splitting field these summands
have exactly the indicated labels by the regular-module
cell filtration and Section~\ref{sub:syminput}.

Next lift in the variables $z_j-1$ over
$\Z((r))[[z_j-1:j]]$. The same iteration and off-diagonal
argument apply with the augmentation ideal of these
variables in place of $(r)$. The result is the indicated
generic central projection. Indeed the splitting maps
of Section~\ref{sub:spchar} are still isomorphisms at
$z_j=1$ after extending to $k((r))$. In each matrix
algebra a central idempotent has constant scalar $0$ or
$1$, determined by that specialization.

It suffices to prove the lemma for one irreducible finite
group in its own variables. Tensor the projections and
then identify variables, using the same splitting maps.
For one variable the assertion follows from homogeneity
if it is positive, and is trivial at zero.
For two variables write $a,b$ for their primary weights.
If the primary weight is identically zero on the factor
the sole projection is the identity. For the axes of
Lemma~\ref{lem:visaxis} one can separate the cells by
the central full twist $F=T_{w_0}^2$, where $w_0$
is longest in the factor. Indeed $T_{w_0}$ conjugates
the simple generators by the diagram involution of
$w_0$, by length additivity after deleting one letter.
The scalar $\gamma_\rho$ of $F$ on a label is a
Laurent monomial, since its matrix and that of its
inverse are defined over the Laurent ring by
Section~\ref{sub:spchar}. The identity there gives
\[
       s_{D,\rho}=\gamma_\rho s_{D,\rho\otimes\mathrm{sgn}}
\]
in the Laurent ring, since positive integral specializations
separate any finite set of distinct parameter monomials.
Setting all $z_j=1$ preserves the primary degree of the
monomial $\gamma_\rho$. Thus~\eqref{eq:visschur} identifies
that degree, also on the axes, with
\[
             2\bigl(\ba_X(\rho)
              -\ba_X(\rho\otimes\mathrm{sgn})\bigr).
\]

By Lemma~\ref{lem:visaxis}, scalars for different
cells have different primary degrees. The difference
of two such monomials is a unit in
$k[z_j^{\pm1}:j]((r))$. The monic products of
$U-\gamma_\rho$ for the labels in the selected cell
and for all other labels are therefore comaximal
over this ring. Evaluating at $F$ a polynomial equal
to one modulo the first product and zero modulo the
second gives the required projection.

A coefficient of a primitive central idempotent is
$\rho(T_{w^{-1}})/s_{D,\rho}$ by trace duality. The
character entries are Laurent polynomials by
Section~\ref{sub:spchar}. Whenever the highest primary
part of $s_{D,\rho}$ is a single monomial, the assertion
follows by expansion at $r=0$. In particular this applies
in the positive domain off the walls in Section~\ref{sub:affinput}.
Indeed the half-degree is linear near such a weight,
by the finite cell character formula and the fixed
character lists there. Two distinct maximizing exponents
would contradict that linearity by a small generic
perturbation.

On a type $B$ wall $b=ja$, $a>0$ and $j\ge0$, write $u=z_b z_a^{-j}$.
The formula of \cite[Theorem~3.2]{CJ}, as in
Section~\ref{sub:dom}, shows that the only possible
nonmonomial factors in the highest primary parts are
$1+u^2$, up to units. The same assertion holds for
$F_4$ at $b=2a$ and at $b=a$, except possibly for
the family of value $4a$ at equality. Use diagram
reversal for $a=2b$. Indeed by \cite[Tables~1--2]{Giso}
and the reversal in Section~\ref{sub:exceptional},
outside that one family the right slope minus the left
slope is zero or one for each label. In the latter case
both adjacent leading Schur coefficients are one and
the wall coefficient is two. After removing a monomial,
the primary part has degree two in $u$, both extreme
coefficients one and value two at $u=1$. Hence it is
$1+u^2$. The possible exceptional projection is obtained
by subtracting all the others from the identity.

It remains to exclude poles at the zeros of $1+u^2$.
After a common monomial change put $z_a=1$, $z_b=u$.
This suffices since the coefficient at each power of
$r$ is homogeneous in the primary grading on the
$z$-variables, by substitution in the original rational
function. The expansions at $r=0$ of the coefficients
of a cell projection are Laurent series with rational
functions in $u$ whose denominators, apart from
monomials, divide powers of $1+u^2$. Their Taylor
series at $u=1$ have integer coefficients by the second
lifting above. The expansions commute here, since
the leading denominator in $r$ is nonzero at $u=1$.
In detail one may first clear a power of $r$ and then
invert the remaining denominator in
$k[[r,u-1]]$. The coefficients are rational over
$\Q$ by Galois invariance of their Taylor series.
No power of $1+u^2$ can remain in a reduced
denominator. Otherwise clear constant denominators,
multiply by a monomial, and write the numerator as
$(1+u^2)^j$ times an integral Taylor series, $j>0$.
Truncating at arbitrary order $n$ and evaluating at
$u=\sqrt{-1}$ shows the numerator there is divisible
by $(\sqrt{-1}-1)^n$ in $\Z[\sqrt{-1}]$ for every $n$.
It is zero, contradicting coprimality.

Finally, at equality in an even dihedral group the
only cells apart from the middle family are the two
singletons of the identity and the longest word.
Their linear characters send each simple $T_s$ to
its positive parameter or to the negative inverse,
respectively, in one order or the other. Both Schur
elements have monomial highest primary part by
\eqref{eq:spcharacter}. Use the complement for the
middle family. This completes the proof.
\end{proof}

\subsection{Paths with prescribed end cells}
\label{sub:vispath}

Fix initial and terminal vertex types in $T$. Given
$w\in W$, use the unique path in $\mathscr T$ from
the vertex of the initial type containing $1$ to the
vertex of the terminal type containing $w$. Write
$v_1,\ldots,v_m$ for its successive types, and put
$D_i=D_{v_i}$, $e_i=v_i v_{i+1}$, $I_i=I_{e_i}$.
We allow $m=1$. Two consecutive traversals of an edge
in opposite directions are possible in the list of
types. Set $I_0=I_m=\varnothing$.

\begin{lemma}\leavevmode\label{lem:vispath}
For any such list the elements giving that path of
types correspond bijectively to the expressions
\begin{equation}\label{eq:vistreenormal}
 \begin{gathered}
 w=x_1\cdots x_{m-1}k_m,\qquad
 x_i\in W_{D_i}\cap W^{I_i},\qquad
 k_m\in W_{D_m},\\
 x_i\ne1\text{ if }1<i<m\text{ and }e_{i-1}=e_i .
 \end{gathered}
\end{equation}
With $p_i=x_1\cdots x_{i-1}$ put
\begin{equation}\label{eq:vtreerec}
           k_i=x_i\pi_{I_i}(k_{i+1})\qquad(i<m).
\end{equation}
Then $w=p_i\cdot k_i\cdot q_i$ with $p_i,q_i^{-1}\in W^{D_i}$,
and inversion reverses the path and inverts the entries
$k_i$. At every weight under consideration,
\begin{equation}\label{eq:vtreeheight}
                    \ba(w)=\max_{1\le i\le m}\ba_{D_i}(k_i).
\end{equation}
\end{lemma}
\begin{proof}
Root $\mathscr T$ at its vertex $W_{D_1}$ of type $v_1$.
At $p_iW_{D_i}$ the next edge has coset $p_ix_iW_{I_i}$
with a unique choice of $x_i$ as above. Its shortest
element $p_{i+1}=p_ix_i$ is shortest also in the next
vertex by~\eqref{eq:vtshort}. This proves the assertion
about $p_i$ inductively. The incoming edge has coset
$p_iW_{I_{i-1}}$, so the exclusion at a reversal is
precisely the prohibition on retracing that edge.
These facts give a geodesic with the specified ends in
both constructions and prove
uniqueness and length additivity.

Read the same path in reverse after translating by
$w^{-1}$. Let $q_i^{-1}$ be the shortest element of
$w^{-1}p_iW_{D_i}$, so $q_m=1$. The reversed edge
between $i+1$ and $i$ has coset
$w^{-1}p_{i+1}W_{I_i}$. Its shortest element is
$q_i^{-1}$ by~\eqref{eq:vtshort}. If
$w=p_{i+1}\cdot k_{i+1}\cdot q_{i+1}$, taking that
shortest element therefore gives
\[
       q_i=\pi_{I_i}(k_{i+1})^{-1} k_{i+1}q_{i+1}.
\]
Induction gives exactly~\eqref{eq:vtreerec} and the
stated decompositions, also proving the assertion
about inversion. Finally apply~\eqref{eq:vtlevel} to
$p_i k_i$ from $i=m$ down to $2$, using
$p_i\pi_{I_{i-1}}(k_i)=p_{i-1}k_{i-1}$. This gives
\eqref{eq:vtreeheight}.
\end{proof}

Fix a list of types with $m\ge 2$ and two-sided $X$-cells
$\alpha\subset W_{D_1}$ and $\beta\subset W_{D_m}$
of the same positive value $e$. Suppose $\alpha,\beta$
are in different classes of the incident two-sided join
in $W$, including the zero translations. We consider
the set $\mathcal P$ of elements of~\eqref{eq:vistreenormal}
with
\begin{equation}\label{eq:vispath}
          k_1\in\alpha,\qquad k_m\in\beta,\qquad
          \ba_{D_i,X}(k_i)<e\qquad(1<i<m).
\end{equation}
Let $N_{D,J}$ be the matrix of branching multiplicities
from $W_D$ to $W_J$, with rows indexed by labels in
$W_D$ and columns by labels in $W_J$. Denote by $E_D$
the diagonal matrix selecting labels with primary value
strictly below $e$. For $1<i<m$ put
\begin{equation}\label{eq:vismatrix}
 \begin{gathered}
  B_i=N_{D_i,I_{i-1}}^{\rm tr}E_{D_i} N_{D_i,I_i}
                            -\Delta_i,\\
  M=N_{D_1,I_1} B_2\cdots B_{m-1} N_{D_m,I_{m-1}}^{\rm tr}.
 \end{gathered}
\end{equation}
Here $\Delta_i=E_{I_i}$ for $e_{i-1}=e_i$ and is
the zero matrix of the required size otherwise. All entries are
nonnegative integers. For the diagonal subtraction,
a label of $W_{I_i}$ below $e$ occurs under some label
of $W_{D_i}$ below $e$. Indeed take a right $I_i$-cell
containing that label. Its ambient right cell at the
same primary value restricts with the original cell as
a subquotient, by the restriction argument below at
$x=1$.

\begin{lemma}\label{lem:viscount}
For a chamber lift $Y$ and two values $a,b$ at that
weight, the number of elements in $\mathcal P$ with end
values $a,b$ at $Y$ is
\begin{equation}\label{eq:viscount}
  \sum_{\substack{\rho\in\alpha,\ \ba_Y(\rho)=a\\
                  \sigma\in\beta,\ \ba_Y(\sigma)=b}}
                      d_\rho M_{\rho\sigma} d_\sigma .
\end{equation}
We write $\rho\in\alpha$ for membership in the list
of labels of that cell.
\end{lemma}
\begin{proof}
Index the rows of $U_J$ by the right $Y$-cells of $W_J$.
Write $U_J(q,\lambda)$ for the multiplicity of the label
$\lambda$ in the character of the cell $q$. For two
subsets $H,J$ of $D$ and a union $F$ of two-sided
$Y$-cells of $W_D$ let $A_F$ be the diagonal indicator
of its labels. Take right cells $q$ of $H$ and $r$ of $J$.
Put
\[
 K_F(q,r)=\#\{x\in W_D\cap W^J:
            x c\in F,\ \pi_H(x c)\in q\},\qquad c\in r.
\]
This is independent of the chosen $c$ by parabolic
lifting and projection. We claim
\begin{equation}\label{eq:visKU}
       K_F U_J=U_H N_{D,H}^{\rm tr} A_F N_{D,J} .
\end{equation}

For a right $Y$-cell $s$ of $W_D$, filter its restriction
to the right parabolic algebra $\HH_J$ by the length of
$x$ in $x c$, $c\in W_J$. In the full algebra the change
between $C_{x c}$ and $T_x C_c$ has identity diagonal
blocks and lowers representative length, by
Section~\ref{sub:parind}. Thus the diagonal action in
each block is the parabolic right action. Passing to
the cell subquotient keeps on that diagonal exactly
the indices $c$ with $x c\in s$. They are a union of
right $J$-cells by lifting. Filtering the remaining
parabolic comparisons gives their cell characters,
each counted once for this $x$. Now sum over $s\subseteq F$
with $\pi_H(s)\subseteq q$. This is the left side
of~\eqref{eq:visKU}. On the other hand the cells with
$\pi_H(s)\subseteq q$ are the cells in the right
induction from $q$, by Section~\ref{sub:parind}.
Selecting $F$ and restricting to $J$ gives the right
side. The branching matrices are the ordinary ones,
either by augmentation of these filtrations or by
deformation of the split finite algebras.

Apply~\eqref{eq:visKU} with $D=D_i$, $H=I_{i-1}$,
$J=I_i$. For $1<i<m$ let $F$ be the cut below primary
$e$. It is a union of chamber cells with label cut
$E_{D_i}$ by finite transfer. In case of a reversal
exclude $x=1$ by subtracting the diagonal selector
for the $I_i$-cells below $e$. Thus the resulting
matrix $K_i$ satisfies
$K_iU_{I_i}=U_{I_{i-1}} B_i$.
At the ends use~\eqref{eq:visKU} without exclusions
and with the respective primary cells and prescribed
chamber values. Multiplying the $K_i$ counts the
elements by~\eqref{eq:vistreenormal}--\eqref{eq:vtreerec},
starting with the empty suffix. Both outside groups
are trivial. Their $U$-matrices are $(1)$ and
$N_{D,\varnothing}$ is the column of dimensions. This
gives~\eqref{eq:viscount}.
\end{proof}

\begin{lemma}\label{lem:visratio}
If $\mathcal P\ne\varnothing$, it is impossible that
the first entry have strictly larger $Y$-value than
the last on \emph{every} word of $\mathcal P$ at
\emph{every} incident chamber. The reverse strict
inequality is also impossible.
\end{lemma}
\begin{proof}
For $b\in\HH_D$ use $\operatorname{tr}_{D/I}(b)$
for the sum of the diagonal entries of left multiplication
by $b$ on the free right $\HH_I$-module $\HH_D$, using
the basis of shortest representatives. This is an
element of $\HH_I$, and for its character evaluations
we have
\[
 \lambda(\operatorname{tr}_{D/I}(b))
        =\sum_\rho (N_{D,I})_{\rho\lambda}\rho(b).
\]
Indeed the left side is the ordinary matrix trace on
the induced representation of $\lambda$.
By Lemma~\ref{lem:viscount} choose $\sigma\in\beta$
whose column in $M$ has a nonzero entry in $\alpha$.
Use the parameters of Section~\ref{sub:viscent}.
For the primitive central idempotent $p_\sigma$ in
the last group, $s_{D_m,\sigma}p_\sigma$ has Laurent
coefficients by trace duality. Start with
\[
 b_{m-1}=\operatorname{tr}_{D_m/I_{m-1}}
                       (s_{D_m,\sigma}p_\sigma).
\]
For $i=m-1,\ldots,2$, form
\[
 b_{i-1}=\operatorname{tr}_{D_i/I_{i-1}}(P_{D_i,<e}\,b_i)
        -\begin{cases}
           P_{I_i,<e}\,b_i&\text{if }e_{i-1}=e_i,\\
           0&\text{otherwise}.
         \end{cases}
\]
On the column of evaluations by the $I_i$-characters
this applies precisely the matrix $B_i$. Finally
take the standard trace in the first vertex group.
The result is
\begin{equation}\label{eq:visratio}
 \tau^{\rm std}_{D_1}(P_{D_1,\alpha}b_1)=
       \sum_{\rho\in\alpha}
           M_{\rho\sigma} d_\sigma\,
                     \frac{s_{D_m,\sigma}}{s_{D_1,\rho}} .
\end{equation}
By Lemma~\ref{lem:viscent} the coefficient at primary
degree zero is a Laurent polynomial in the $z_j$.
On the right it is the sum of the same ratios of
highest primary parts, since both degrees are $2e$.
This polynomial is nonzero. Indeed at $z_j=1$ all
leading Schur coefficients are positive and at least
one summand is present by Lemma~\ref{lem:viscount}.

Choose a generic integral direction $\eta$, separating
the finitely many exponents in this polynomial and in
the highest primary parts of the Schur elements.
Substitute $z_j=u^{\eta(j)}$. When a zero variable at
$X$ takes negative sign in the direction considered,
invert the corresponding parameter and replace $T_s$
by $-T_s$ for all letters of that class. This gives
a trace-preserving isomorphism and twists the labels
by the corresponding linear sign character at
augmentation. The primary label lists are preserved,
since this character is trivial on the positive
subgroup. The twists agree on every inclusion, so
branching, the cuts and the matrix in~\eqref{eq:vismatrix}
are equivariant under this relabeling. Thus the same
count applies after taking absolute values. If the stated
strict inequality held, every nonzero summand would tend to
zero as $u\to+\infty$ by Lemma~\ref{lem:viscount}
applied to $(X,\eta)$. The highest degrees of the
primary parts after substitution are twice the
secondary values. The same argument for $(X,-\eta)$
gives decay as $u\to0^+$. A nonzero Laurent polynomial
cannot do both. Reverse the list and use inversion
for the opposite direction.
\end{proof}

\subsection{Averages on the end cells}\label{sub:visaverage}

Let $\eta$ be generic in the independent weight variables.
For a group element $h$ put
\begin{equation}\label{eq:visjump}
 j_\eta(h)=
  \operatorname{pr}_2\ba_{(X,\eta)}(h)
    +\operatorname{pr}_2\ba_{(X,-\eta)}(h),
\end{equation}
where $\operatorname{pr}_2$ takes the second coordinate
of the lexicographic value. In particular the two terms
sum to zero in a region of linearity. At $b=k a>0$
the sum is the difference of the right and left derivatives
in $b$, multiplied by $|\eta_b-k\eta_a|$. The formula
also gives zero if the variables are identified and
the wall is forced. For a finite group define $j_\eta(\rho)$ by the
same sum on a character label, using the absolute
simple weights of each lift. In the sums over a cell one may instead twist
the labels for the changed zero coordinates. This
permutes constituents of each primary cell with
multiplicities by the induction argument of
Section~\ref{sub:visaxis}. If $L$
is a left $X$-cell with multiplicities $m_{L,\rho}$,
Section~\ref{sub:syminput} gives
\begin{equation}\label{eq:vismean}
 \sum_{h\in L} j_\eta(h)
     =\sum_\rho m_{L,\rho} d_\rho j_\eta(\rho).
\end{equation}
Indeed each of the two chamber filtrations gives the
identity for the corresponding summand.

\begin{lemma}\label{lem:vismean}
Let $D$ be spherical and $\alpha$ a two-sided $X$-cell
in $W_D$. There are two nonnegative functions $q^+,q^-$
on $\alpha$, constant on each right $X$-cell, and a real
number $b_\eta(\alpha)$ with the following property.
Each function is positive somewhere on every left
$X$-cell $L\subseteq\alpha$, and
\begin{equation}\label{eq:visweight}
 \frac{\sum_{h\in L}q^+(h)j_\eta(h)}{\sum_{h\in L}q^+(h)}
   \ \le\ b_\eta(\alpha)\ \le\
 \frac{\sum_{h\in L}q^-(h)j_\eta(h)}{\sum_{h\in L}q^-(h)} .
\end{equation}
\end{lemma}
\begin{proof}
We first give two sufficient conditions. If the ordinary
average on $L$ is independent of $L$, use $q^+=q^-=1$.
This holds in particular if the cell characters agree
or if the jumps of all labels in $\alpha$ agree,
by~\eqref{eq:vismean}.

The second condition is that any two left cells of
$\alpha$ share a constituent. Write $L_1,\ldots,L_n$
for the left cells, and put
\[
 U_{ij}=L_i\cap L_j^{-1},\qquad
 N_{ij}=|U_{ij}|,\qquad
 B_{ij}=\sum_{h\in U_{ij}}j_\eta(h).
\]
Both matrices are symmetric by inversion. For the cell
characters $\chi_i$ we have $N_{ij}=\langle\chi_i,\chi_j\rangle$.
See \cite[\S12.15]{LusztigCharacters} in equal parameters,
\cite[arXiv~v2, \S3, Corollary~3.9]{Gindicator} for nonnegative
integral weights, \cite[Proposition~1.7]{BonGeck} for
positive ordered weights and
\cite[Proposition~6.1]{ZOrder} for the general ordered
case. Thus the common constituent hypothesis makes
every $N_{ij}$ strictly positive.

For $x,y$ in the probability simplex $\Delta$ put
\[
               f(x,y)=\frac{x^{\rm tr}By}{x^{\rm tr}Ny}.
\]
The denominator is strictly positive. Thus $f$ is
continuous, and in each variable its sublevel and
superlevel sets are intersections of $\Delta$ with
half-spaces. By \cite[Theorem~3.4]{Sion} choose
$u^+,u^-\in\Delta$ with
\[
 \max_{x\in\Delta}f(x,u^+)
      =\min_{y\in\Delta}f(u^-,y)=b .
\]
At each vertex $e_i$, symmetry gives
$(Bu^+)_i/(Nu^+)_i\le b\le (Bu^-)_i/(Nu^-)_i$.
Taking $q^\pm(h)=u_j^\pm$ for $h\in L_j^{-1}$ proves
\eqref{eq:visweight} with $b_\eta(\alpha)=b$.
The sums of the weights on $L_i$ are $(Nu^\pm)_i>0$.

It suffices to verify one of these conditions in each
irreducible component. Indeed take products of the
functions and add the bounds, using the direct product
rule. A region of linearity gives zero jump. At an
identically zero primary weight there is just one left
cell. In even dihedral type at positive equality, reversal
exchanges the two left cells in the middle family and
preserves the jump. At a single zero parameter the
two middle left cells of the positive system give
equal induced characters since they are interchanged
by the zero generator.

For type $B$ use the simultaneous sign twist of the
characters and their constituent labels in
Section~\ref{sub:syminput}. This leaves~\eqref{eq:vismean}
unchanged. On a positive critical ray all label jumps
on $\alpha$ are $d|\eta_b-k\eta_a|$, with the same $d$
by Sections~\ref{sub:syminput} and~\ref{sub:rowslope}.
Indeed the multiset in~\eqref{eq:rows} is constant
within a cell character and along chains of shared
labels. At $a=0<b$ the characters at each height
are equal by transitivity in Lemma~\ref{lem:visaxis}.
At $b=0<a$ the element jump is twice $|\eta_b|$ times
the right derivative in $b$. The label multiplicities
are unchanged by row exchange since the character is
induced from $D_n$. For $k=0$ the formula in
Section~\ref{sub:rowslope} gives
\[
             j(P,Q)+j(Q,P)=N-|P\cap Q|=d .
\]
Equal rows are included. Thus the average in
\eqref{eq:vismean} is $d|\eta_b|$, independent of $L$
by the same multiset argument.

Finally in $F_4$ at $b=2a>0$, the slope difference
is one on each of the two four-label families and zero
elsewhere by \cite[Tables~1--2]{Giso}. Use reversal
for $a=2b>0$. At equality all left cells in any one
family share a constituent by Section~\ref{sub:syminput}.
In particular the five columns at height four all
contain $12_1$. At a single zero parameter the irreducible
labels in the positive subgroup at each height except
three form a single orbit by Lemma~\ref{lem:visaxis}.
Their inductions are isomorphic, so every induced cell
character at that height contains a common constituent.
At height three both
characters in the positive group contain the same
degree-eight label, so all the induced characters
share a constituent. This establishes the lemma.
\end{proof}

\subsection{The two orientations}\label{sub:visorient}

\begin{proof}[Proof of Theorem~\ref{th:visfin}]
Write $\equiv$ for the two-sided join at the incident
chambers with the zero translations on both sides.
In each vertex group every two-sided $X$-cell is
contained in a class of $\equiv$ by finite generation.
Consider $\mathcal P$ in~\eqref{eq:vispath}. At each
incident chamber a word in this set has maximum at
one or both ends by projection of the values in
\eqref{eq:vtreeheight}. An attaining entry is two-sided
equivalent to the word at that chamber by length
additivity in Lemma~\ref{lem:vispath} and comparison
at equal value. Consequently only one end can attain
the maximum and it must be the same end at every
incident chamber, since $\alpha,\beta$ lie in different
$\equiv$-classes. Call these two possibilities the
two orientations.

Write $w=p_m k$ with $k=k_m$ and keep $p_m$ fixed,
varying $k$ in its whole right $X$-cell. The path
of vertex cosets stays fixed, since its last vertex
is unchanged. Every earlier entry stays in a fixed
right $X$-cell in its vertex group by successive
projection and lifting in~\eqref{eq:vtreerec}. Hence
the word stays in $\mathcal P$. Each change of $k$
is available in the right incident join in its vertex
group and lifts at fixed $p_m$ by parabolic induction
for chamber steps and directly for translations.
Thus the $\equiv$-class and the orientation are
unchanged. By inversion the same holds for $w=h q_1$,
$h=k_1$, varying $h$ in its left $X$-cell at fixed
$q_1$.

Suppose that the orientation with the first end larger
occurs. Take all words of this orientation and give
each word the weight
\[
             q_\alpha^+(h)\,q_\beta^-(k^{-1})
\]
from Lemma~\ref{lem:vismean}. When $k$ varies as
above the first factor is unchanged since $h$ remains
in one right $X$-cell. Dually the second is unchanged
when $h$ varies. The total weight is positive. Indeed
from any word of this orientation one may first vary
$h$ to make the first factor positive, then $k$ to
make the second positive.

Let $\mathbb E$ denote the average with these weights.
Partitioning into full left-cell fibres at fixed $q_1$
gives $\mathbb E[j_\eta(h)]\le b_\eta(\alpha)$ by
\eqref{eq:visweight}, since the weight from the other
end is constant on each fibre. Partitioning into full
right-cell fibres at fixed $p_m$ gives
$\mathbb E[j_\eta(k)]\ge b_\eta(\beta)$ by inversion.
But $j_\eta(h)>j_\eta(k)$ on every word of this
orientation by testing $(X,\eta)$ and $(X,-\eta)$.
Consequently $b_\eta(\alpha)>b_\eta(\beta)$.
The opposite orientation, with $q_\alpha^-$ and
$q_\beta^+$, gives the reverse strict inequality.
Hence at most one orientation occurs, and
Lemma~\ref{lem:visratio} implies $\mathcal P=\varnothing$.

At value zero every word uses only zero letters by
the factor bound and is joined to the identity by
translations. At positive value take any path in
Lemma~\ref{lem:vispath} with two consecutive maximizing
entries $i<j$ at $X$. The word $x_i\cdots x_{j-1}k_j$
has the path of types $v_i,\ldots,v_j$ when we fix
those two end types, by~\eqref{eq:vistreenormal}.
It has exactly the same entries from $i$ through $j$
by~\eqref{eq:vtreerec}. If their end classes were
different it would belong to a forbidden $\mathcal P$.
Thus all maximizing entries are joined. At any one
incident chamber an attaining entry is a primary
maximizer, so the word itself is joined to every
primary maximizing entry.

Finally use the fixed root and the labels
$\lambda_X(w)$ of~\eqref{eq:vtcolour}. Take a path
from that root to a vertex coset containing $w$.
By the recursion in Lemma~\ref{lem:vtlocal}, the
label is the vertex type and intrinsic two-sided
cell of a maximizing entry, with earlier entries
taking precedence in ties. Indeed the preceding
word in the recursion is $p_{i-1}k_{i-1}$ as in
Lemma~\ref{lem:vispath}. Thus right equivalent words
at $X$ belong to the same class of $\equiv$ by
\eqref{eq:vtcolour} and finite generation in the
vertex groups. Inversion gives the assertion for left
equivalence. Refinement gives the reverse inclusion,
proving the theorem. This also proves the assertion on
trees in Theorem~\ref{xi:overview}.
\end{proof}

\subsection{Graph products with identified weight variables}
\label{sub:visgraph}

A consequence of the central projections is that the
opposite-direction comparison holds separately on each
finite two-sided cell. For a primary weight $X$ and a
secondary direction $\eta$ write
$k_\eta(w)=\operatorname{pr}_2\ba_{(X,\eta)}(w)$,
again taking absolute values on simple classes.

\begin{proposition}\label{prop:visopp}
In a finite group let $\alpha$ be a two-sided $X$-cell.
For a generic direction in the specified variables,
\[
 \min_{h\in\alpha}k_\eta(h)+\min_{h\in\alpha}k_{-\eta}(h)
 \ \le\ 0\ \le\
 \max_{h\in\alpha}k_\eta(h)+\max_{h\in\alpha}k_{-\eta}(h).
\]
Consequently, for two such cells $\alpha,\beta$ at
the same primary value, the comparison
$\ba_Y(h)>\ba_Y(k)$ cannot hold for every $h\in\alpha$,
$k\in\beta$ at both $Y=(X,\eta)$ and $Y=(X,-\eta)$.
The groups of the two cells can be different, with
arbitrary identifications of their simple weight variables.
\end{proposition}
\begin{proof}
Use integral $X\ge0$ as before. At value $e$ take
the coefficient of $r^{2e}$ in
\[
             \tau(P_{D,\alpha})=\sum_{\rho\in\alpha}
                                  d_\rho/s_{D,\rho}.
\]
It is a nonzero Laurent polynomial by
Lemma~\ref{lem:viscent} and~\eqref{eq:visschur}.
Under $z_j=u^{\eta(j)}$ its largest exponent is
$-2\min_{\alpha}k_\eta$ and its smallest is
$2\min_{\alpha}k_{-\eta}$. Indeed only the highest
primary parts of the denominators occur. Their extreme
coefficients after substitution are positive by the
finite character formula on the corresponding lifts,
with the sign relabeling of Lemma~\ref{lem:visratio}.
There is no cancellation in the sum. The values of
the refined cells and their labels give the same extrema
by finite transfer. Comparing the two exponents proves
the first inequality. For the second, take the highest
primary part of a single $s_{D,\rho}$ with
$\rho\in\alpha$. Each of its two opposite maximal
degrees after substitution is bounded by twice the
respective maximum on $\alpha$, and their sum is
nonnegative. Compare the first inequality for $\alpha$
with the second for $\beta$ to obtain the last assertion.
\end{proof}

Consider now the graph product of Section~\ref{sub:comparison},
allowing identifications of the simple weight variables
both within and across vertex groups. Use the restricted
arrangements, dropping identically vanishing forms.
Each resulting facet is contained in a facet of the
original arrangement, so constancy and refinement
still hold.
A vertex will be called shared in this proof if at
least one of its variables occurs at another vertex.
All variables at the remaining vertices can be varied
independently from one vertex to another.

\begin{theorem}\label{th:visgraph}
Assume the vertex integral hypotheses of
Section~\ref{sub:comparison} before restriction. Impose
the indicated identifications of variables within and
between vertices. Suppose that two-sided generation
holds at $X_i$ in each restricted vertex space. At each shared vertex suppose also
that each two-sided $X_i$-cell of positive value meets
a finite standard parabolic. Then two-sided generation
holds at $X$ for the graph product with all the given
identifications. The positive version requires only
the positive hypotheses. In particular graph products
of the trees in Theorem~\ref{th:visfin} have two-sided
generation at every weight with arbitrary identifications.
\end{theorem}
\begin{proof}
We use the reduction to two maxima in the proof of
Theorem~\ref{th:freejoin}, up to the comparison of
the vectors of primary contributions. All steps up to
that comparison apply here. In particular each incident
vertex chamber admits an ambient incident lift. In its
open cone of directions choose a point off the finitely
many additional proper comparison hyperplanes supported
on those variables. Fixing these coordinates, extend
generically in the remaining variables. Here all forms
are restricted to the identified parameter space, and
identically zero comparisons are discarded. Thus a minimal
counterexample has exactly two positive maxima $A,B$,
the initial and terminal occurrences, neither extendible
by a zero occurrence. The two clique products lie in
distinct classes of the incident two-sided join
$\equiv$. At each chamber one of $A,B$ must attain
the maximum. For each fixed word it must be the same
one at all incident chambers.

Call the vertices which are not shared independent.
At each independent vertex the contributions to $A$
and $B$ are equal. Otherwise perturb proportionally to
$X_i$ there in both directions, keeping the other
primary weights fixed, and then break ties generically.
This would make each of $A,B$ prevail in one direction.
Keep fixed all occurrences common to both maxima. Their
contributions cancel from all comparisons. Every other
independent vertex occurring at the ends now has two
distinct occurrences of a common positive primary value
$e_i$.

In the remaining positions the end syllables may vary
independently within their prescribed primary values.
These changes preserve the heap and all primary maxima.
At shared vertices keep the primary two-sided cells of
the original end syllables fixed, allowing any elements
of those cells. At the independent vertices just described
prescribe arbitrary tuples $C=(C_i)$ and $D=(D_i)$ of
two-sided cells at $e_i$ on the initial and terminal
sides, respectively. The clique classes $P_C,Q_D$ in
$\equiv$ are well-defined by the vertex generation
hypothesis and lifting at an initial or terminal
occurrence in a clique.

If $P_C\ne Q_D$, one end must be strictly larger in
every comparison for all these choices. Indeed, for
fixed representatives an orientation change over the
incident chambers or a tie would join the two clique
classes. An initial left join move or terminal right
join move lifts to the entire word as in
Section~\ref{sub:comparison}, so it preserves the
orientation. Inverting an individual syllable preserves
all its values and its two-sided cell. This also gives
invariance under the opposite one-sided moves, and the
vertex hypothesis proves uniformity over representatives.

Suppose the initial end is larger. At each independent
vertex this implies
\[
          \ba_{Y_i}(u)\ge\ba_{Y_i}(v)
       \qquad(u\in C_i,\ v\in D_i)
\]
for all incident generic lifts. It suffices to use real
secondary directions by finite sign realization. A strict
violation could be magnified arbitrarily by scaling the
direction at this independent vertex. We claim that at some independent vertex
the inequality is strict for every such choice. Otherwise
choose equality simultaneously at each independent
vertex. Such equalities persist under small generic
changes inside the vertex comparison chambers. Indeed
a comparison vanishing at a generic point vanishes
identically there. Keep these equality directions fixed
while giving the shared variables either of two opposite
generic directions. At zero primary coordinates take
absolute values after choosing the direction.
We would then have uniform strict domination just for
the sums on the remaining shared
vertices. Both sums have the same primary value.
If neither has a term this is impossible. Otherwise
choose a finite parabolic witness in each prescribed
cell on those vertices, and use the finite two-sided
cell of the witness inside that parabolic. Each such
cell lies in the prescribed vertex cell. Form the two
direct products of the finite parabolics over the
respective ends, with their indicated product cells.
Parabolic restriction gives the same values there.
Proposition~\ref{prop:visopp} applied to their opposite
lifts contradicts strict domination. The opposite
orientation gives the reverse strict dominance at some
independent vertex.

At each independent vertex, use the strict-domination
order on two-sided cells at $e_i$ in the proof of
Theorem~\ref{th:freejoin}. Its incomparability graph
is connected by that proof using
\cite[Theorem~3.8]{SeriesX}, which applies also with
the internal identifications. Thus $P_C=Q_C$ for every
tuple, and $P_C=Q_D$ whenever the tuples differ at just
one coordinate along an incomparability edge. Changing
one coordinate at a time joins every pair of the clique
classes. With no independent coordinates the empty
tuple already gives the contradiction. This proves the
claim about positive maxima. The last paragraph of
the proof of Theorem~\ref{th:freejoin} finishes the
generation argument. For the final assertion use
Lemma~\ref{lem:vispath} to supply the finite witnesses
at the vertices.
\end{proof}

\begin{example}\label{ex:visgraph}
Take a five-cycle with consecutive vertices commuting.
At the first vertex use the visual amalgam of $F_4$
on $1234$ with $B_4$ on $0123$ along $123$. The
exponents along $01234$ are $3,3,4,3$, with
$m_{04}=\infty$ and other nonconsecutive pairs commuting.
Give $0,1,2$ weight $a$ and $3,4$ weight $b$.
At the third vertex use $I_2(4)$ on $s,t$ with the
same variables $a,b$ in that order. At the remaining
vertices take copies of $A_1$. Theorem~\ref{th:visgraph}
applies, including at $b=a>0$.

For instance take the two syllables $u=323$ and $v=t$.
At the wall both have value $a$. The dihedral formulas
give
\[
       \ba(u)=\max\{a,2b-a\},\qquad \ba(v)=b.
\]
Thus $u$ has the larger value on both sides in $uv$.
In the first vertex $u$ and $u'=3$ lie in the same
left wall cell already in the dihedral group on $23$,
since both end in $3$. The initial left moves joining
$u$ and $u'$ lift with $v$ fixed, and in $u'v$ the
two syllables tie on both sides. Consequently the two
original syllables are joined even though the two vertex
parameters cannot be separately rescaled.
\end{example}

\end{document}